\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.18in,right=1.18in,top=1.06in,bottom=1.05in,
            headheight=16pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs,graphicx,xcolor}
\definecolor{Ink}{HTML}{172F41}
\definecolor{Sea}{HTML}{00675F}
\definecolor{Slate}{HTML}{446173}
\definecolor{Pale}{HTML}{BED0D4}
\usepackage[colorlinks,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,unicode=true]{hyperref}
\hypersetup{pdfauthor={Silas Hokanson}}
\makeatletter
\let\journal@bib\thebibliography
\renewcommand{\thebibliography}[1]{%
  \journal@bib{#1}%
  \small\setlength{\itemsep}{3.2pt plus 1pt minus 1pt}%
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -1ex \@minus -.2ex}{1.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -1ex \@minus -.2ex}{.85ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex \@plus -.5ex}{.65ex}%
  {\normalfont\normalsize\bfseries\color{Ink}\raggedright}}
\def\ps@journal{%
 \def\@oddhead{\vbox{\hbox to \textwidth{\color{Slate}\sffamily\footnotesize
  \ShortTitle\hfil\thepage}\vskip4pt\hbox to \textwidth{\color{Pale}\rule{\textwidth}{.45pt}}}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\itshape}{}{\color{Ink}\bfseries}{.}{.5em}{}
\newtheoremstyle{exampletext}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\normalfont}{}{\color{Ink}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{exampletext}

\providecommand{\TypesetTitle}{\PaperTitle}
\newcommand{\PaperFront}{%
 \thispagestyle{empty}
 \noindent{\color{Sea}\rule{.145\linewidth}{2.5pt}}\par
 \vspace{1.25em}
 {\color{Ink}\raggedright\fontsize{23}{26.4}\selectfont\bfseries\noindent\TypesetTitle\par}
 \vspace{1em}
 {\noindent\large\PaperAuthor\par}
 \vspace{1.2em}
 \begingroup
 \setlength{\leftskip}{.04\linewidth}
 \setlength{\rightskip}{.04\linewidth}
 \noindent{\color{Sea}\sffamily\bfseries\small Abstract}\par
 \vspace{.32em}
 \noindent\PaperAbstract\par
 \endgroup
 \vspace{.65em}
 \noindent{\color{Pale}\rule{\linewidth}{.5pt}}\par
 \vspace{.42em}}
\newcommand{\PaperTitle}{Purely absolutely continuous spectrum for weak Bernoulli disorder in three dimensions}
\newcommand{\ShortTitle}{Weak Bernoulli disorder in three dimensions}
\newcommand{\PaperAbstract}{We consider the nearest-neighbor Anderson operator on the cubic lattice with independent equiprobable signs. Given a compact interval inside the open free band, we prove that at each sufficiently small fixed positive disorder the spectrum on a neighborhood of that interval is almost surely purely absolutely continuous and has weight in every open subinterval. We realize the potential by successive binary observations and maintain finite-volume Green function estimates on a changing set of damped sites. An adaptive construction on energy intervals controls the exceptional sites simultaneously across energies. A trace estimate for compressed resolvents then excludes singular mass supported on sample-dependent null sets.}
\renewcommand{\TypesetTitle}{Purely absolutely continuous\\spectrum for weak Bernoulli\\disorder in three dimensions}
\newcommand{\PaperAuthor}{Silas Hokanson {\normalsize\color{Slate}(ORCID \href{https://orcid.org/0009-0003-1817-1684}{0009-0003-1817-1684})}\\[3pt]{\normalsize with GPT~6.3 Astra, Gemini Neon and Claude}}

\hypersetup{pdftitle={\PaperTitle}}
\begin{document}
\pagestyle{journal}
\PaperFront
\section{The spectral statement}\label{anderson:intro}

On $\ell^2(\mathbb Z^3)$ let
\[
 (H_\sigma f)(x)=-\sum_{|h|_1=1}f(x+h)+\sigma X_x f(x),
 \qquad
 \mathbb P(X_x=1)=\mathbb P(X_x=-1)=\tfrac12,
\]
with the $X_x$ independent. Write $\mathbf 1_D(H_\sigma)$ for the spectral
projection of $H_\sigma$ on a Borel set $D$. The dispersion relation of the
free operator is $-2\sum_{j=1}^3\cos k_j$.

\begin{theorem}\label{anderson:main}
For every compact interval $J\subset(-6,6)$ there are a deterministic
open interval $I$ with $J\subset I\subset\overline I\subset(-6,6)$ and
a number $\sigma_0(J)>0$ such that for each fixed $0<\sigma<\sigma_0(J)$,
almost surely
\[
 I\subset\operatorname{spec}H_\sigma,\qquad
 \mathbf 1_I(H_\sigma)\ell^2(\mathbb Z^3)
          \subset\mathcal H_{\mathrm{ac}}(H_\sigma).
\]
Here $\mathcal H_{\mathrm{ac}}$ is the subspace of vectors with spectral
measure absolutely continuous with respect to Lebesgue measure.
In particular every nonempty open subinterval of $I$ has nonzero
spectral projection.
\end{theorem}

The choice of $J$ may include $0$ and the critical values $\pm2$ of the
dispersion relation. The threshold can depend on the distance to the two
band edges. For each fixed disorder in the stated range, the outcome
excludes mass on every Lebesgue null subset of $I$ simultaneously.
The event of full probability can depend on the disorder.
Our support assertion concerns spectral projections and
imposes no pointwise lower bound on individual spectral densities.

\subsection{Related work and proof strategy}

Several recent manuscripts, none of them refereed yet, treat absolutely
continuous spectrum at weak disorder for other laws. For independent uniform potentials,
\cite[Theorem 1.1]{anderson:uniform} gives pure absolute continuity in
each fixed dimension at least three on a particular open interval near the
lower free edge. A Lean 4 formalization of the uniform-law theorem is
available \cite{anderson:xulean}. Lean 4 code is also public for the theorem of
\cite{anderson:henriksson} on bounded densities of compact support, described
below. For uniform potentials, Pei \cite[Theorem 1.1]{anderson:pei} transfers
the theorem of \cite{anderson:uniform} to finite-range hopping whose symbol has
a unique nondegenerate minimum. For Gaussian potentials, Theorem A of
Barez and Long \cite{anderson:gaussian} gives pure absolute continuity on any
prescribed compact subset of the open free band in three dimensions. A research
draft of Yang and Yin \cite[Corollary 2.3]{anderson:yangyin} presents a proposed
proof for compact bulk intervals in dimensions at least three; its authors state
that they have not yet verified every step. Henriksson
\cite[Theorem 1]{anderson:henriksson} treats independent potentials with a common
bounded, compactly supported density in dimensions at least three, on a
particular open interval near the lower free edge. For small disorder the same
preprint proves that the second moment of a wave packet started at the origin
tends to infinity, that both ends of the spectrum are localized, which gives two
transport mobility edges, and that the regular electrical response at positive
temperature has a positive lower bound \cite[Theorems 7 and 8]{anderson:henriksson}. Goel
\cite[Theorem 1.1]{anderson:goel} treats doubling laws on compact uniformly perfect
sets, including laws on Cantor sets, on any compact interval in the open free band
in dimensions at least three. The laws in
that work may be singular, but atomic laws are excluded.

For two-point laws, Liu, Shi and Zhang \cite[Theorem 1.1]{anderson:binary}
obtain a nonzero absolutely continuous component in sufficiently high
dimension at large disorder, for the equiprobable law written there with one
value at zero. In a different regime, a scaling limit in which the disorder
tends to zero, Erd\H{o}s, Salmhofer and Yau \cite[Theorem 2.1]{anderson:esy} prove
that the averaged Wigner distribution converges to the solution of a heat equation.
Fair signs satisfy their moment hypotheses. That theorem does not concern
the spectral type at fixed disorder.

Here the law has two atoms, the dimension is three, the disorder is weak but
fixed, and we exclude all singular spectrum on the indicated interval. To our
knowledge, this is the first purely absolutely continuous result at fixed
weak disorder on $\mathbb Z^3$ for a Bernoulli law. The works
\cite{anderson:yangyin,anderson:goel,anderson:henriksson,anderson:xulean,anderson:esy,anderson:pei}
are cited for context and comparison. None of their results is used in the
proof.

We use the finite-volume strategy of \cite{anderson:uniform}, especially
its split coordinates, Schur comparisons and preparation of groups of
sites by exterior observations. For the entrywise square $K$ defined
in Section~\ref{anderson:design}, the contraction of $(I+K)/2$ and
its propagation by Schur complements follow the approach of
Barez and Long \cite[Proposition 33 and Section 7]{anderson:gaussian}.
Our argument tracks the additional changes of phase caused by switching
from physical to substitute observations. We use the binary observation
coordinates of Liu, Shi and Zhang \cite[Section 3, especially Lemma 3.3]{anderson:binary}.
In their fixed-energy experiment \cite[Section 4.1]{anderson:binary}
the marks form an independent set in a graph whose vertices are pairs
of a site and a time.
We use independent sign-change coins and keep the same realization
throughout the energy interval. We prove the estimates needed here
independently of the spectral conclusions of those works.

A fixed-energy estimate that fails with small probability can miss all
of a sample's singular mass. The uniform model admits conditional
spectral averaging over a single site \cite[Section 9]{anderson:uniform}.
The two-point law gives no such Lebesgue average. We will instead
integrate a finite-volume bound over energy for each sample. Put
$\mathbb T_L=(\mathbb Z/L\mathbb Z)^3$ and let $H_{\sigma,L}$ denote the
same operator there with periodic hopping. A forward path has increments in
\[
 \mathcal V=\{e_1,2e_1,e_1+e_2,e_1-e_2,e_1+e_3,e_1-e_3\}.
\]
Here $e_j$ denote coordinate unit vectors and $\delta_x$ will denote a site
basis vector.

\begin{proposition}\label{anderson:endpoint}
Fix $I$ as above. For each sufficiently small fixed positive $\sigma$
there are deterministic $t_m\downarrow0$, dyadic $L_m\ge t_m^{-20}$,
and events of probability $1-o_m(1)$ on extensions of the finite sample
spaces with the following properties. On the extension the signs have
their original product law before any conditioning. On each such event,
at every $E\in I$ outside a deterministic finite set depending on $m$,
there is a set of sites $A=A(E)$ and a diagonal $V=V(E)$ supported
on $A$ for which
\begin{equation}\label{anderson:mask}
 \begin{aligned}
 &\|V\|\le C t_m,\qquad \Im V|_A\ge c t_m I_A,\\
 &U=(H_{\sigma,L_m}-E-V)^{-1}\ \text{exists},\qquad
          \sup_{i\in A}\Im U_{ii}\le C .
 \end{aligned}
\end{equation}
The constants $c,C$ are uniform in $m$, the sample and $E$. For every
$x$ and positive integer $n$ there is one event $Y_{m,n}(x)$ for the
whole interval, containing the failure of the preceding event, with
\[
 \lim_{n\to\infty}\limsup_{m\to\infty}
           \max_{x\in\mathbb T_{L_m}}\mathbb P(Y_{m,n}(x))=0.
\]
At each such energy the same pair $A(E),V(E)$ works simultaneously
for all $x,n$. Whenever $Y_{m,n}(x)$ does not occur, every forward
path of $n$ steps from $x$, including its endpoints, meets $A(E)$.
\end{proposition}

Section~\ref{anderson:spectrum} deduces Theorem~\ref{anderson:main}
from this proposition. The essential estimate bounds the mass of large
Poisson diagonals by the mass on sites admitting an exceptional forward
path, with a constant independent of $n$. The integrated cost of each
such site is at most $\pi$ since we have a single exceptional event over
the whole interval.

The construction of Proposition~\ref{anderson:endpoint} occupies the
intervening sections. We interpolate between zero and the true binary
potential by martingales with a deterministic schedule of variances.
A complex correction supplies damping on the sites still being updated.
A late change of sign can be large compared to the remaining standard
deviation. We install the true values in a neighborhood of such a change,
removing the sites from the damped set. If estimates fail in a tile we keep
the information, revert the numerical changes and use substitute updates.
We subsequently prepare small groups of outstanding sites for exact
installation. The two local calculations are
Propositions~\ref{anderson:matrix-result} and~\ref{anderson:heat-result}.
Their inputs at a possible first failure, including uniformity in the
torus volume, are justified in Sections~\ref{anderson:sweep}
and~\ref{anderson:commit}. Section~\ref{anderson:replay} constructs the
common probability estimates over energy. The continuous calculation
and the piecewise constant data used for decisions have different roles
throughout the proof.

\section{Finite experiment and induction bounds}\label{anderson:design}

We use natural logarithms, counting measure on lattices and the Euclidean
operator norm unless a different norm is indicated. The notation
$\lesssim$ allows a fixed multiplicative constant and $\asymp$ denotes
two-sided comparison. All constants will be uniform in the horizon and
in $E\in I$. We take $I$ with closure in the free band and work with
bounds uniform up to that closure. A superscript $\circ 2$ indicates the
entrywise square. Real and imaginary parts of square matrices are the
Hermitian parts $(M+M^*)/2$ and $(M-M^*)/(2i)$, respectively. On complex
symmetric matrices these agree with entrywise real and imaginary parts.
We write $\operatorname{dist}$ for the periodic nearest-neighbor distance
and round spatial radii up to lattice units. Cube enlargements are
concentric. Bounds called negligible below are $O_D(t^D)$ for every
fixed $D>0$ at the clock $t$ in use.

\subsection{Parameters and reports}

Use the following fixed positive exponents.
\begin{equation}\label{anderson:params}
 \begin{gathered}
 \delta=.01,\quad\eta=10^{-7},\quad\beta=10^{-5},\quad
 a=.0001,\quad\chi=.001,\\
 \nu=10^{-16},\quad u=10^{-20},\quad e=.0035,\quad e_h=.0036,\\
 s=10^{-28},\qquad a_*=s/100,\qquad k=a_*/1000 .
 \end{gathered}
\end{equation}
Take $K_0=12$, $\alpha_0=\nu/(30K_0)$ and fix
\[
 A_{\rm tail}>100K_0/\alpha_0,\qquad
 P>(4A_{\rm tail}+10K_0)/\alpha_0 .
\]
Choose an integer $B\ge100$ with
$(1-2a-3\chi)(B+1)>P+1$. This bounds the number of changes of sign in
the spatial tests. Choose the fixed broad coordinate and spatial bounds
with slack as in Section~\ref{anderson:start}. The grid below uses a
fixed number $N_c$ of colors. Choose
\[
 0<d<\min(10^{-27},\eta/(100N_c)).
\]
Then fix $0<w<1/4$ sufficiently small for the weighted row estimate in
Section~\ref{anderson:matrix}, put $q=1-w$, and take the disorder
threshold sufficiently small after these choices. For a large positive
integer horizon $m$ put
\begin{equation}\label{anderson:schedule}
 \lambda=\frac{\sigma}{\sqrt{1-q^m}},\qquad
 t_j=\lambda^2q^j,\qquad z_j=\log(1/t_j),\quad 0\le j\le m .
\end{equation}
Take $m$ large enough that $\lambda\le2\sigma$ and let $L=L_m$ be the
least power of two at least $t_m^{-20}$. The variance of a remaining
observation through the horizon at clock $t_j$ is $t_j-t_m$. We keep
the offset $t_m$ in numerical diagonals. A step at clock $t$ is called
late if $\lambda>t^a$. An ordinary sweep uses its starting clock and
clearing uses its ending clock.

At each site start the report at zero. The first nonzero report has
a fair sign, and the sign changes between reports $j$ and $j+1$ with
probability
\[
 p^{\rm flip}_j=\tfrac12\left(1-
              \sqrt{(1-q^j)/(1-q^{j+1})}\right),\qquad 1\le j<m .
\]
Use independent coins across times and sites. The modulus at $j$ is
$\sqrt{\lambda^2-t_j}$. Multiplying by the conditional mean of the
next sign shows that the reports form a martingale. Their deterministic
squares imply that the variance of a one-step increment is $wt_j$.
The last reports have precisely the true law $\sigma X_x$. A request for
the true value reads through the remaining steps at its site. Its
conditional mean given the current report is that report. We use one
realization of all these variables, and of the additional random orders
and signs described below, for all energies. The information used at one
energy will be specified in Section~\ref{anderson:replay}.

\subsection{The damped inverse}

A terminal is a site installed at its true real value. All other sites
are active. Use the full torus inverse and its restriction to active
rows and columns,
\[
 R_y=(-\operatorname{Adj}+\operatorname{diag}y-E)^{-1},
 \qquad G=(R_y)_{\rm active,active}.
\]
The active diagonal at $i$ has the form $y_i=a_i-t_i r_i$ with
$a_i$ real and $\Im r_i\asymp1$. At a stage boundary $t_i=t$ on
all actives. During the sweep from $t$ to $qt$, $t_i$ is $t$ before
updating the site and $qt$ afterwards. On a coupled site $a_i$ is its
report with $a_i^2+t_i=\lambda^2$. An auxiliary site uses substitute
real increments at a fixed positive scale $\ell_i$.
Set
\begin{equation}\label{anderson:coordinates}
 \begin{array}{c|ccc}
  & A_i & W_{ii} & U_i\\ \hline
 \text{coupled}&1+2a_i r_i-t_i r_i^2&A_iG_{ii}-r_i&W_{ii}\\
 \text{auxiliary}&\ell_i&\ell_iG_{ii}&W_{ii}-r_i/\ell_i .
 \end{array}
\end{equation}
Use the square roots near one and set
\[
 \begin{aligned}
 W_{ij}&=\sqrt{A_i}\,G_{ij}\sqrt{A_j}\quad (i\ne j),
       &p_i&=\Im r_i/|A_i|,\\
 h&=\sqrt t\,W,\qquad F=|h|^{\circ2},
       &K&=h^{\circ2},\\
 S_i&=\sum_{j\ne i}F_{ij}|U_j|^2,
       &H_i&=\sum_{j\ne i}F_{ij}^2,\qquad H=t^{1+\delta}.
 \end{aligned}
\]
Write $F^\circ$ for the physical $F$ with its diagonal set to zero.
Thus $U_i$ measures the discrepancy in a diagonal equation and $S_i$
controls its weighted second moment off the diagonal. In the
clearing calculation we will use $h$ locally for $\sqrt t\,G$ in
physical units. The conductance Laplacian and its inverse on charges $z$
of total sum zero are denoted by $D,X$, with forms
\[
 D(f)=\tfrac12\sum_{ij}p_i p_j F_{ij}|f_i-f_j|^2,\qquad
 X(z)=\langle z,D^+ z\rangle .
\]
We require $D$ to have only constants in its kernel. Write
$\Lambda^+(z)$ for the inverse nearest-neighbor lattice Laplacian form
on the full torus, padding absent coordinates by zero. Inverse forms
annihilate the constant mode.

There are two sets of numerical parameters. The exact parameters, also
called the shadow, are computed on the full system at the actual energy.
The stored parameters $\widehat r$ used for decisions are piecewise
constant in energy and local. The real reports and scales are shared.
Terminal values and site labels coincide in the two calculations. At
each stage boundary the induction bounds are
\begin{equation}\label{anderson:stage}
 \begin{aligned}
 &U=0,\qquad \|\widehat r-r\|_\infty\le t^{5000},\\
 &\|(I+K)/2\|\le .9,\qquad H_i\le .75H,\\
 &|W_{ij}|\le C(1+\operatorname{dist}(i,j))^{-\beta}
                          \qquad(i\ne j),\\
 &X(z)\asymp\|z\|_2^2+t_0t\,\Lambda^+(z),\\
 &X(z)\le(1+t^k)\sum_i p_i^{-2}|z_i|^2+C't\Lambda^+(z).
 \end{aligned}
\end{equation}
We keep $r_i$ in a fixed compact subset of the upper half-plane,
$\kappa_i=a_i+1/r_i$ for coupled sites in a compact subset of the
lower half-plane, $|a_i|\le C_w\lambda$ and $|A_i-1|\le C\lambda$.
Sites with compromised information or a substitute diagonal that must
later be installed are marked pending. This designation is separate from
the numerical type in \eqref{anderson:coordinates}.

\subsection{One sweep}

Use a dyadic grid of tiles of side the least power of two at least
$t^{-6}$, with a common independent uniform translation. Color by
the three tile residues modulo a fixed sufficiently large power of two.
Process colors in order, starting at zero. The rows tested for a tile
are in its $t^{-5}$ enlargement. Take a cube $Q_0$ of twice the tile side
and $Q_1=4Q_0$, padding the latter by $8t^{-4}$ and by the zero distance
classes of Section~\ref{anderson:geometry} for the cut inverse.
With this coloring all padded boxes in a color are disjoint and
separated by at least $10t^{-5}$. Their order within the color will
be immaterial.

Pending sites inherited from a previous stage or marked by a failed
trial in this sweep are called hard pending. At entry to a tile, set
$R=\lceil t^{-u}\rceil$. Schedule as auxiliary all active slots in that
tile within $10BR$ of the hard pending set, including that set itself.
Convert scheduled coupled sites simultaneously before choosing the
order of the slots. Use
\[
 \ell_i=|\widehat A_i|,\qquad
 \widehat r_i^{\,a}=\ell_i^2\Re(\widehat r_i/\widehat A_i)+\mathrm i\Im\widehat r_i,
 \qquad a_i^a=\Re\widehat y_i+t_i\Re\widehat r_i^{\,a}.
\]
In the shadow take $r_i^a=(a_i^a-y_i)/t_i$. The physical diagonal in
each calculation is unchanged, so the error in $r_i$ is unchanged.
Since
\[
 \Im(r_i/A_i)=(1+t_i|r_i|^2)\Im r_i/|A_i|^2
\]
before conversion, the new $U_i$ equals $(\ell_i/A_i)U_i+O(t)$.
The off-diagonal factors on $W$ are $\sqrt{\ell_i/A_i}$ at converted
endpoints. Their moduli and the ratios of new to old $p_i$ are
$1+O(t^{5000})$. Sites newly scheduled only because of their distance
to hard pending sites are provisional. They do not extend the guard
further. Keep their unused physical report and conditional law.

Visit the tile slots in a fresh uniform random permutation, skipping
departed sites. An ordinary auxiliary update adds an independent
$\pm\ell_i\sqrt{wt}$ with equal probabilities to $a_i$ with $r_i$
fixed. A coupled update reads a one-step increment $\Delta$, adds it to
$a_i$ and sends
\[
                  r_i\longmapsto r_i/(1-\Delta r_i).
\]
Both updates set $t_i=qt$. The coupled rule preserves $\kappa_i$ and
$p_i$, since $2a_i\Delta+\Delta^2=wt$ gives
$A_i'=A_i/(1-\Delta r_i)^2$. The stored update follows the same
formula. All these operations are on two still-present coordinates
over a site, described below.

A late sign reversal at a coupled slot replaces this update by an
exploration. Count its site as a center and read through to its true
value, even if the sign changes back. At each center read the true
values of all active sites within $R$ still unqueried in the
exploration. Add those reversing from their current or saved report
to the list of centers. Provisional sites can be reached even after
a substitute update, and use the saved report. Stop with a count
alarm before acting if there would be more than $B$ centers in this
exploration. Otherwise install the entire queried set simultaneously
as terminals. It lies within $3BR$ of the root and cannot reach hard
pending sites. Keep a second count of all centers in this trial in
each ball of radius $10t^{-\chi}$. Exceeding $B$ in such a ball also
gives a count alarm. We allow the prospective numerical update at this
second crossing in estimates. Count alarms take priority over
simultaneous numerical failures.

On failure undo all numerical changes of this tile, including
conversions, and retain the information already read. Mark every
surviving active site of the tile and its $3BR$ enlargement hard
pending. Use the first entirely auxiliary order and choice of signs
passing the tests in a fixed finite enumeration from this restored
state, with its newly required conversions. Section~\ref{anderson:sweep}
proves existence. No physical reply is drawn in the search. At the
end of the sweep mark surviving provisional sites pending. A processed
coupled site made pending by a later failure may keep its coupled
diagonal until installation or conversion. No centered request uses
its compromised law.

\subsection{Records and tests}\label{anderson:records}

For a sweep split each active index into two coordinates, called ports,
of masses $w,q$ respectively. An update deletes the first port, leaving
the reserve of mass $q$. Installation deletes all remaining ports of
the site. The total mass over $i$ is $t_i/t$. With $b_v$ the mass at
port $v$ over site $i(v)$ use
\[
 T_{vz}=b_v^{1/4}b_z^{1/4} h_{i(v),i(z)},\qquad P_v=\sqrt{b_v}\,p_{i(v)} .
\]
In port formulas $K=T^{\circ2}$, $F=|T|^{\circ2}$ and $D$ has weights
$P_vP_z F_{vz}$, with $X$ its inverse form as before. The physical row
statistics $S_i,H_i$ always refer to sites. For a matrix $M$ and a
set $V$ to be deleted let
\[
 \operatorname{Schur}_V M=M_{R,R}-M_{R,V}M_{V,V}^{-1}M_{V,R},
 \qquad R=V^c .
\]
At each deletion record on survivors, with primes denoting the new
state,
\begin{equation}\label{anderson:jl}
 J=\operatorname{Schur}_V(I-K)-(I-K'),\qquad
 L_1=D'-\operatorname{Schur}_V D .
\end{equation}
Extend by zero on lost coordinates. We measure the sum of $J$ on the
fixed starting ports in $Q_0$ in operator norm, and the sum of $L_1$ in
the fixed local potential norm of Section~\ref{anderson:forms}, using
all incident edges on the extension. All records within one trial are
taken after its initial conversions. At color $l$ put
$r=\delta/2+\eta/4-ld$ in exponents, distinct from the site variables
$r_i$. Require at every prefix the following bounds with the stored
cut data at the representative energy.
\begin{equation}\label{anderson:tests}
 \begin{array}{lc}
  \toprule
  \text{Quantity}&\text{Upper bound}\\ \midrule
  |\Delta U_i|,\ (1+\operatorname{dist}(i,j))^\beta|\Delta W_{ij}|,
                      \ i\ne j & t^s\\
  \text{Accumulated upper estimate for the increase of } H_i
                      &H t^{k/4}\\
  S_i &t^{r-d}/2\\
  \text{Norm of each sum in \eqref{anderson:jl}} &t^{a_*/2}\\
  \|(I+G^0_{SS}D_S)^{-1}\| & t^{-100}\\ \bottomrule
 \end{array}
\end{equation}
Here $\Delta$ refers to net change from just after conversion on each
surviving pair in the tested region. Freeze a record upon loss of a
tested endpoint. The fourth-sum upper estimate retains contributions
of removed columns as detailed in Section~\ref{anderson:matrix}. The
last line uses the entering inverse, the set $S$ of sites physically
edited in the prefix and their net diagonal change $D_S$.
The inner bounds used in probability estimates are one quarter of
the displayed bounds on the first, second and fourth lines,
$t^{r-d/2}$ on the third and $t^{-80}$ on the last. For propagation
we can use twice the displayed bounds. The tests use only the data
along the executed path.

\subsection{Resets, clearing and cutoff}

At the new clock $qt$ restore $U=0$ with real reports and scales fixed,
using the exact and stored operations of Section~\ref{anderson:reset}.
For a stage ending at $t_j$ with $z_j\le z_m/2$ we next try to clear
pending sites. With $t$ now denoting this ending clock, connect pending
sites at distances at most $t^{-8}$. Each component of at most $t^{-\nu}$
sites is a core. Take all these components from one snapshot. Read
the true core values, with no centering requirement on the core.
The trial in Section~\ref{anderson:heat} queries exterior sites, each
such query and installation being called a heat. On success install
the group of exterior sites and core at the true values. On failure
retain all replies, revert the changes and mark all contacts pending.
Larger components remain pending. Restore $U=0$ once more on survivors.
After the last scheduled clearing discard a realization if any site
is pending at any admissible energy, or on any later failure anywhere
in energy. No more clearings occur and only the first reset is then
used. We explain the simultaneous meaning of these operations in
Section~\ref{anderson:replay}.

\subsection{A concentration estimate}

\begin{lemma}\label{anderson:freedman}
Suppose $X_j$ are Hermitian $D$-dimensional martingale differences
at finitely many steps, $\|X_j\|\le b$ and
$\mathbb E_{j-1} X_j^2\preceq v_j I$ with predictable $v_j\ge0$
and $\sum_j v_j\le V$. Then
\[
 \mathbb P\left(\max_n\left\|\sum_{j\le n}X_j\right\|>x\right)
    \le 2D \exp[-c\min(x^2/V,x/b)]\qquad (x>0).
\]
For rectangular increments use the Hermitian matrix with the increment
and its adjoint in the two off-diagonal blocks.
\end{lemma}

\begin{proof}
For positive matrices $X,Y$ and $p=2^j$, $j\ge1$, triangularize
$XY$ by a unitary. The sum of the $p$th powers of the absolute diagonal
entries is bounded by the sum of the $p$th powers of the column norms.
By convexity on the diagonal in a spectral decomposition the latter
is at most the first trace on the right in
\[
 |\operatorname{tr}((XY)^p)|
 \le \operatorname{tr}\big(((XY)^*XY)^{p/2}\big)
 =\operatorname{tr}\big((X^2Y^2)^{p/2}\big),
\]
where the equality follows by cyclicity. Iterate this inequality with $X=\exp(A/p)$ and $Y=\exp(B/p)$,
$A,B$ Hermitian. Since $XY=I+(A+B)/p+O(p^{-2})$, passage to the limit
gives $\operatorname{tr}\exp(A+B)\le\operatorname{tr}(\exp A\exp B)$.

For $0<\theta\le1/b$ the scalar exponential bound on $[-1,1]$ and
functional calculus give
$\mathbb E_{j-1}\exp(\theta X_j)\preceq \exp(C\theta^2 v_j)I$.
The trace inequality makes
\[
 \operatorname{tr}\exp\left(\theta\sum_{j\le n}X_j
                  -C\theta^2\sum_{j\le n}v_j I\right)
\]
a nonnegative supermartingale starting at $D$. Stop at a largest
eigenvalue crossing of $x$, apply also to $-X_j$, and choose a small
constant multiple of $\min(x/V,1/b)$ for $\theta$. The zero variance
or zero increment case is immediate.
\end{proof}

\section{Geometry and localization of active inverses}\label{anderson:geometry}
\subsection{Distances at intermediate steps}

Give edges incident to terminals length zero and all other edges length one.
Write $d_T$ for the path distance, taking the value infinity across components
in a disconnected cut.

\begin{lemma}\label{anderson:metric}
Through every sweep and clearing, including a prospective first numerical
crossing, the terminal set satisfies
\begin{equation}\label{anderson:metric-bound}
 d_T(i,j)\ge\tfrac12\operatorname{dist}(i,j)-t^{-1.03},
 \qquad |\{\text{active sites}\}|\ge L^3/2 .
\end{equation}
For a local clearing the distance bound holds with a fixed multiple of
the error term inside its cut up to the allowed number of edits.
For arbitrary subcollections of the families below with nominal group
size at most $c_* n$, the additive term may be replaced by $n/4$, for
a sufficiently small fixed $c_*>0$.
\end{lemma}

\begin{proof}
Consider adding groups of at most \(M\) new terminals separated from each
other by ordinary distance \(D\), when the current lower bound is
\(a\,\mathrm{dist}-b\). If \(aD-b>2M\), the new lower bound may use
\(a-2M/(aD-b)\) for \(a\le1\) and \(b+2M\). On a shortest simple path in the
new metric, each group can remove at most \(2M\) old length, by counting
incident edges. Between consecutive visits to different groups, the old
length was at least \(aD-b\). Thus on a path of old length \(l\) at most
\(1+l/(aD-b)\) groups are encountered. Substitute \(l\ge
a\,\mathrm{dist}-b\). Indeed the new length is at least
$l(1-2M/(aD-b))-2M$. This estimate is deterministic and uniform in
the locations.

In a sweep at clock \(t\) each center lies within \(O_B(R)\), \(R=\lceil
t^{-u}\rceil\), of its tile. A ball of radius \(t^{-\chi}\), \(\chi=.001\),
meets centers from a bounded number of tiles since sides are comparable to
\(t^{-6}\). An accepted trial or a crossing trial contributes at most
\(2B+1\) centers to such a ball. This includes the whole new block at a
count crossing. A queue with more than \(B\) centers is interrupted before
it acts. The all-auxiliary retry adds no terminals. Consequently there is a
constant \(C_B\) bounding the number of centers in any such ball. Join
centers within \(t^{-\chi}/(2C_B)\). Every component has size at most
\(C_B\), since otherwise a connected subset of size \(C_B+1\) would fit in
one of the balls of radius \(t^{-\chi}\). The corresponding unions of
reversal balls have \(M\le C'_B t^{-3u}\) and separation at least \(c_B
t^{-\chi}\).

At a clearing at clock \(t\), eligible pending cores are separated by
\(>t^{-8}\). In each one, the core plus the sites removed has \(M\le C
t^{-1-e_h}\) by the cap \(N=\lfloor t^{-1-e_h}\rfloor\) on individual heats
and \(|\mathcal C|\le t^{-\nu}\) for the core \(\mathcal C\).
If all the removed sites are within \(t^{-4}\)
of that core, separation is at least \(t^{-8}/2\). This includes prospective
additions inside a queue and the entire core at completion.

For a prefix sort all the additions in order of increasing nominal bounds
\(M\), independently of the actual chronology. The metric depends only on
the terminal union. Within each of the two types of operation the nominal
bounds grow geometrically, so the sum of preceding bounds is \(O_w(M)\).
Assume \(a\ge1/2\) before a new class. Then \(aD-b\ge D/3\) by the larger
exponent of separation. Here $a$ is the slope in the metric lower bound,
local to this proof. The total loss in \(a\) is bounded by
\(C_{B,w}\sum_j(t_j^{\chi-3u}+t_j^{8-1-e_h})\), smaller than \(1/4\) for
small \(t_0\), closing the induction. The accumulated \(b\) is at most
\(C_{B,w}(t^{-3u}+t^{-1-e_h})\). Packing one point per group gives terminal
fraction at most \(C_{B,w}\sum_j(t_j^{3\chi-3u}+t_j^{24-1-e_h})\), since
\(L\asymp t_m^{-20}\). All estimates apply to provisional additions in place
of an accepted trial, omitting earlier rolled-back attempts. They require no
probabilistic input.

When the maximum nominal size is $c_*n$ the same geometric sum of
additive losses is at most $n/4$. For the location of contacts in a
clearing, first restrict the incoming metric to its cut. Cutting removes
paths, so the bound persists. In this one box the allowed number of edits
plus the core reduces any simple path length by at most $2M$ regardless
of location. Section~\ref{anderson:heat} uses only this preliminary bound
to confine the next primary pivot to within $t^{-4}/2$ of the core and
the entire queue to within $t^{-4}$. Thus the required separation is
available for global installations.
\end{proof}

\subsection{Full inverses and comparisons with cuts}

\begin{lemma}\label{anderson:ct}
On the torus or a cut whose crossing edges have active endpoints,
with real terminals and $-\Im y_i\ge ct$ on active sites $A$, suppose
the metric bound above holds. Then $R=R_y$ exists for every real $E$.
For $G=R_{A,A}$ and $x$ any source in the same component as the rows
being estimated, one has
\[
 \begin{aligned}
  \Im G&=G^*\operatorname{diag}(-\Im y_i)_{i\in A}G,
                     & \|G\|&\le C/t ,\\
  \|e^{c'td_T(x,\cdot)}R_{A,x}\|_2&\le2\|R_{A,x}\|_2,
                     & |G_{ij}|&\le Ct^{-1}e^{-c'td_T(i,j)}.
 \end{aligned}
\]
\end{lemma}

\begin{proof}
A kernel vector vanishes on the active set by taking imaginary parts.
If nonzero at a terminal $x$, the equation at $x+e_1$ forces another
nonzero entry at a successor $x+h$ with $h\in\mathcal V$.
Indeed $x+e_1$ is in the domain and missing neighbors contribute zero.
The two nonzero sites are terminal, so this move costs zero in $d_T$.
The first coordinate increases strictly along successive such moves.
Before wraparound the displacement must exceed the largest allowed
diameter of a zero class. This proves invertibility even at a principal
pole of the isolated terminal matrix.

The inverse difference identity with the adjoint gives the first formula
and hence the norm bound. Conjugation of the matrix being inverted by
$\exp(c'td_T(x,\cdot))$ changes only active-active edges, with perturbation
norm $O(c't)$ by bounded degree. The active part of the conjugated column
at $x$ differs from its old value by $G$ applied to this perturbation
times the new active part, up to sign. Absorb for small $c'$. Taking
active sources gives the last estimate.
\end{proof}

Take a neighborhood of a test set and enlarge it to include all
zero-distance classes meeting it. These classes have ordinary diameter
\(O(t^{-1.03})\). All boundary edges cut in this manner are active-active,
since an incident terminal would join the class. For ordinary tiles start
with a large cube containing the test cube and pad by \(8t^{-4}\). For heat
use radius \(8t^{-4}\) from the core. Rounding up to lattice units is
understood. All edits remain strictly inside and the same cut works after
them. For the cut inverse \(\widehat R\) take all real terminal entries
unchanged and allow differences bounded by \(\epsilon\) on active diagonals.
Keep the same active and terminal indices inside the cut and require
damping at least \(ct\) on active sites in both inverses, decreasing
\(c>0\) if necessary.
For a row \(i\) in the inner region, all active columns, and zero extension
from the cut box, the resolvent identity gives
\begin{equation}\label{anderson:cutcompare}
  \|R_{i,A}-\widehat R_{i,A}\|_2
      \le C t^{-1}(\epsilon+e^{-c''t d})\|\widehat R_{i,A}\|_2,
\end{equation}
where the ordinary distance \(d\) from \(i\) to the cut is at least
\(t^{-4}/4\). Use the identity for the extended cut row times \(R^{-1}\),
with residuals from active diagonal changes and boundary hopping into
exterior active indices. Lemma~\ref{anderson:ct} bounds the boundary
leakage, since \(d/2-O(t^{-1.03})\ge d/3\). The same bound with the uncut
row on the right follows by restricting that row to the box, using the
global exterior values on crossing edges, and bounding the omitted exterior
tail by Lemma~\ref{anderson:ct}.

For active rows the error at \(\epsilon=O(t^{5000})\) is \(O(t^{4998})\),
which transfers complete near-row norms even with far active columns. The
same estimate with \(\epsilon=0\) gives localization of the exterior change
between two global states differing by edits in a group \(\Gamma\). Use the
complement of the \(t^{-4}/2\) neighborhood of \(\Gamma\) enlarged on the
deleted side by all zero classes touching the neighborhood. The classes at
this boundary coincide for both states, since a class meeting an edit cannot
reach the boundary. The two exterior cut matrices coincide. Thus a common
active endpoint at distance \(d\ge t^{-4}\) from \(\Gamma\) has row change
on common actives at most \(Ct^{-2}e^{-c t d}\). The removed columns obey
the same tail bound in the earlier inverse.

\subsection{Summation of negligible errors}\label{anderson:tails}

Write $d(i,j)=\operatorname{dist}(i,j)$ here.
At a fixed stage, any polynomial loss per tile, group, pivot or row is
harmless when multiplying the preceding exponential tails. More explicitly,
if a two-endpoint error attached to an anchor \(x\) is bounded by a
polynomial times
\(\exp[-ct\max(d(i,x),d(j,x))]\) beyond distance \(ct^{-4}\), sum first over anchors. With at most polynomial multiplicity per anchor, this yields a bound
\[
              C t^{-C'}e^{-c_0 t^{-3}}e^{-c_0t\,d(i,j)}
\]
by shell counting and the triangle inequality. This works also for groups
with many edit sites by summing over them. For extended sets of edits use,
in addition, decay at pair distances \(>t^{-3}\) from the two active
inverses separately. Splitting the maximum of the two exponents equally
between a row-to-set distance and a pair distance suffices. A missing pair
decay estimate for distances \(\le t^{-3}\) costs only polynomial factors on
that range. The corresponding Euclidean matrix norm is negligible by row and
column sums. For a form given by edge weights, use the translation estimate
of Section~\ref{anderson:forms} summed against these bounds. The form norm
is negligible, with the comparison energy in place of the Euclidean norm. An
edge change is always truncated together with its diagonal Laplacian terms.
Truncating just the off-diagonal could leave a nonneutral error with no such
estimate.

These arguments apply also inside a larger cut box. In particular disjoint
heat cores with separation \(>t^{-8}\) have disjoint \(8t^{-4}\)-boxes after
zero-class padding. A box for a later heat has exactly its snapshot
diagonals despite earlier successful cores installed globally. Compare the
current global inverse directly with that same cut matrix.

\section{Initialization in the open free band}\label{anderson:start}

Set $t=t_0$, with all sites active and coupled, $a_i=0$.
Let $\langle\cdot\rangle_L$ denote normalized averaging over the
periodic Fourier grid in $[-\pi,\pi)^3$. Put
\[
 d(k)=-2\sum_{\ell=1}^3\cos k_\ell,\quad
 z=E+tr,\quad v=\Im z,\quad R(k)=(d(k)-z)^{-1},\quad A=1-tr^2.
\]

\begin{proposition}\label{anderson:initial}
For some $r$ in a fixed compact rectangle of the upper half-plane we have
\begin{equation}\label{anderson:free}
                  r=A\langle R\rangle_L .
\end{equation}
Taking all $r_i=r$ gives \eqref{anderson:stage}, with strict slack
in the shifted matrix and fourth-power bounds and with piecewise
constant stored data on polynomially many intervals in $1/t$.
\end{proposition}

\begin{proof}
For an integer $m$ define
\[
 b_m(\tau)=\int_{-\pi}^{\pi}
        e^{imk+2i\tau\cos k}\,\frac{dk}{2\pi}.
\]
We need $|b_0(\tau)|\lesssim(1+\tau)^{-1/2}$ and
$\sup_m|b_m(\tau)|\lesssim(1+\tau)^{-1/3}$ for $\tau\ge0$.
On an interval with monotone phase derivative of modulus at least $b$,
integration by parts costs at most $4/b$. If the second derivative
has modulus at least $a$, remove the interval where the first derivative
has modulus at most $\sqrt a$, of length at most $2/\sqrt a$. This
gives the second derivative bound $O(a^{-1/2})$. Likewise for a third
derivative of modulus at least $a$ remove the interval where the second
derivative has modulus at most $a^{2/3}$ and obtain $O(a^{-1/3})$.
Splitting into finitely many arcs on which either sine or cosine is
bounded away from zero, using also monotonicity of the first derivative
on subarcs for $m=0$, proves both estimates.

The continuous Fourier mean is
\[
       g(z)=i\int_0^\infty e^{i\tau z}b_0(\tau)^3\,d\tau .
\]
It is bounded and continuous up to the real axis, and
$t|g'(z)|\lesssim\sqrt t$ when $v\asymp t$. For $u$ in a slightly
larger compact subinterval of $(-6,6)$ than $\overline I$, the layer
$|d(k)-u|\le v$ contains a patch of volume at least $cv$ with all
three sines bounded away from zero and with any prescribed signs.
Indeed start with all cosines $-u/6$, vary the first two angles in
small fixed intervals and choose the third to impose the layer condition.
This patch contains at least $cvL^3$ grid points for $v\asymp t$ by
counting possible last angles. Integration there gives a fixed positive
lower bound for $\Im g(u+iv)$.

Choose a rectangle $|\Re r|\le M$, $m_0\le\Im r\le M$ containing the
limiting means $g(E+i0)$ in its interior with uniform margin. The errors
in replacing the continuous means of $R,tR^2$ by the grid means are
$O(L^{-1}t^{-2})$ by the gradient bounds. Hence the right side of
\eqref{anderson:free} maps the rectangle strictly inside itself and
has derivative $O(\sqrt t)$ there. Contraction gives the stated solution.
Its Lipschitz constant in $E$ is $O(t^{-2})$ by the same contraction
and the derivative bound with respect to $E$ at fixed $r$. A deterministic
mesh of size $t^{5004}$ suffices for the stored value. The coordinate
bounds can be fixed with enlarged margins from this rectangle.

The inverse $G$ has multiplier $R$, and $W=AG-rI$. Taking the imaginary
part of $r/A$ yields
\begin{equation}\label{anderson:ward0}
 t|A|^2\langle |R|^2\rangle_L=1+t|r|^2,\qquad F\mathbf1=\mathbf1 .
\end{equation}
The diagonal subtraction in $W$ removes exactly $t|r|^2$ from the
row sum. Thus $\|K\|\le1$ and
\[
       \widehat K(\xi)=tA^2\langle R(k)R(\xi-k)\rangle_L-tr^2 .
\]
Replacing $A^2$ by one costs $O(t)$ by Cauchy--Schwarz and
\eqref{anderson:ward0}. Both imaginary parts in the integrand are
positive, whence
\[
 \begin{aligned}
 \Re\widehat K(\xi)
 &\le t\langle(\Re R)^2\rangle_L+O(t)\\
 &=\tfrac t2\langle |R|^2\rangle_L+
      \tfrac t2\Re\langle R^2\rangle_L+O(t)
 \le \tfrac12+O(\sqrt t).
 \end{aligned}
\]
It follows that $\|(I+K)/2\|\le\sqrt{.8}<.9$ for small $t$.
At $E=0$ symmetry and uniqueness give $r$ purely imaginary, and shifting
$k$ by $\pi\mathbf1$ gives $K_{0x}=-(-1)^{x_1+x_2+x_3}F_{0x}$.
In particular $\widehat K(\pi\mathbf1)=-1$, explaining the shift.

For spatial decay, uniformly in $m$ and $U\ge1$,
$\int_U^{2U}|b_m(\tau)|^2\,d\tau\lesssim\log(2U)$. Indeed the image
of $e^{imk}dk/(2\pi)$ under $u=2\cos k$ has absolute density at most
$C(4-u^2)^{-1/2}$. The pieces within $1/U$ of the endpoints have total
variation $O(U^{-1/2})$ while the rest has squared $L^2$ norm
$O(\log(2U))$. Apply Plancherel to the latter. Using two such estimates
with Cauchy--Schwarz and the uniform pointwise estimate on the third
factor gives
\[
 \int_U^{2U}\prod_{j=1}^3|b_{x_j}(\tau)|\,d\tau
       \lesssim U^{-1/3}\log(2U).
\]
For $m=|x|_\infty\ge4$ and $\tau\le m/4$ the phase derivative in a
maximizing coordinate has modulus at least $m/2$ and all higher
derivatives are $O(m)$. Three integrations by parts on the circle give
$O(m^{-3})$ in that coordinate. In the infinite-volume Laplace formula
the three factors replace $b_0^3$ above. Summing dyadic intervals gives
\[
           |G^\infty_{0x}|\lesssim(1+m)^{-1/3}\log(2+m).
\]
Exponential conjugation as in Lemma~\ref{anderson:ct}, using truncated
distances on the full lattice, gives absolute convergence of periodization.
By the inverse equation the periodized kernel is $G$. On centered
representatives the nonzero translates contribute
$O(t^{-1}\exp(-ctL))$. This gives the required spatial bound.
Within distance $t^{-1/6}$ the fourth sum of a row of $h$ is
$O(t^{3/2})$ by pointwise boundedness of $W$. Outside, the largest
squared entry times the stochastic row sum gives
$O(t^{1+1/9}\log^2(2/t))$. Both are $o(H)$.

Finally $p=\Im r/|A|$ is constant and the symbol of $D$ is
$p^2(1-\widehat F(\xi))$, where
\[
 \begin{aligned}
 \widehat F(\xi)
     &=t|A|^2\langle R(k)\overline{R(k+\xi)}\rangle_L-t|r|^2,\\
 1-\widehat F(\xi)
     &=\tfrac t2|A|^2\langle |R(k)-R(k+\xi)|^2\rangle_L .
 \end{aligned}
\]
The first line incurs grid error $O(L^{-1}t^{-2})$ upon passage to
continuous means. Two Laplace integrals give factors
$b_0(|s-u e^{i\xi_j}|)$ at times $s,u\ge0$. On centered frequencies
the argument is comparable to $|s-u|+(s+u)|\xi_j|$, as follows by
squaring. Using a largest coordinate to gain a factor
$(1+(s+u)|\xi|)^{-1/4}$ leaves $(1+|s-u|)^{-5/4}$ from the product.
The continuous mean of the product of resolvents times $t$ is bounded by
\[
 C t\int_0^\infty e^{-ct l}(1+l|\xi|)^{-1/4}\,dl
            \lesssim \min(1,(t/|\xi|)^{1/4}).
\]
In particular $|\widehat F(\xi)|\lesssim t^{1/8}$ for $|\xi|\ge\sqrt t$.
For $0<|\xi|<\sqrt t$ take the patch at $\Re z$ with sine signs
matching $\xi$. Then $|d(k+\xi)-d(k)|\ge c|\xi|$ on it, by integrating
the directional derivative. The two denominators in the difference are
at most $Ct$ and $C(t+|\xi|)$. The second formula and the patch count
give the lower bound in
\[
                 1-\widehat F(\xi)\asymp\min(1,|\xi|^2/t^2).
\]
For the upper bound use stochasticity and
$|R(k)-R(k+\xi)|\le C|\xi|\,|R(k)|/v$.
This proves the broad inverse comparison because the lattice Laplacian
symbol is comparable to $|\xi|^2$. On the lower range we have
$1+t^2/|\xi|^2\lesssim t/|\xi|^2$. On the upper range the inverse
symbol is at most $p^{-2}(1+t^k)$ since $k<1/8$. This proves the
sharp comparison as well.
\end{proof}

\section{Propagation under deletion of ports}\label{anderson:forms}

We derive deterministic bounds for a prefix of a sweep assuming estimates
for the sums of the signed records \eqref{anderson:jl}. We later obtain
these estimates from local tests. The constants may depend on $w$, except
in the physical estimates that determine its choice.

\subsection{Fixed spaces and local extension}

For the current ports write $x_i$ for the site of port $i$. Push a
charge $z$ down to the lattice by adding at each site, padding by zero.
Use $\Lambda^+(z)$ on the resulting charge. For $b=t_0t$ set
\begin{equation}\label{anderson:potential}
 \begin{aligned}
 \mathcal E_b(f)&=\min_{f_i=\alpha_i+v_{x_i}}
           \big(\|\alpha\|_2^2+b^{-1}\|\nabla v\|_2^2\big),\\
 \mathcal E_b^*(z)&=\|z\|_2^2+b\Lambda^+(z),\qquad \sum_i z_i=0 .
 \end{aligned}
\end{equation}
The gradient counts each positive lattice edge once.
The first form is a squared norm modulo constants. Its dual squared
norm is the second line, by maximizing
$2\Re\langle z,f\rangle-\mathcal E_b(f)$ in $\alpha,v$ separately.
Restricting $f$ cannot increase the first form and extending a charge
by zero preserves the second. Likewise the inverse form of the Schur
trace of a connected Laplacian to a nonempty subset equals its original
inverse form on charges supported there. Minimize the energy over the
other coordinates first in the dual variational formula. Here connected
means that the kernel consists of constants.

For any charge and at most two ports per site,
\begin{equation}\label{anderson:sobolev}
                  \Lambda^+(z)\lesssim\|z\|_1^{4/3}\|z\|_2^{2/3}.
\end{equation}
Indeed split the normalized frequencies at $r\in[L^{-1},1]$. Nonzero
low frequencies contribute $O(r\|z\|_1^2)$ by shell counting with inverse
symbol $O(|\xi|^{-2})$ in dimension three. The rest costs
$O(r^{-2}\|z\|_2^2)$ by Plancherel. Take
$r=(\|z\|_2/\|z\|_1)^{2/3}$ for nonzero $z$, increasing to $1/L$ if
necessary at a bounded factor since the dimension is at most $2L^3$.
In particular $|v_x-v_y|\lesssim\|\nabla v\|_2$ by duality with the
difference of point masses. Telescoping on coordinate paths gives
$\sum_x |v_{x+h}-v_x|^2\le |h|_1^2\|\nabla v\|_2^2$. Summing over shifts
and bounding both $\alpha$ terms separately gives, for $r\ge1$,
\begin{equation}\label{anderson:translation}
       \sum_{\operatorname{dist}(x_i,x_j)\le r}|f_i-f_j|^2
                           \lesssim r^5\mathcal E_b(f).
\end{equation}

We also need a localized version. Let a cube $Q$ of side $R$ be embedded
with its fourfold enlargement, and let $v_Q$ be the lattice average.
For weights $0\le m_i\le M$ on the ports in $Q$ with $\sum m_i\le N$,
\begin{equation}\label{anderson:local-sobolev}
 \sum_{x_i\in Q}m_i|f_i-v_Q|^2
 \lesssim M\|\alpha\|_{2,Q}^2+
          M^{1/3}N^{2/3}\|\nabla v\|_{2,4Q}^2 .
\end{equation}
To estimate the $v$ term, test against $\sqrt{m_i}g_i$ for a unit vector
$g$, push to the lattice and subtract the constant charge on $Q$ with
the same total. Its one-norm is at most $2\sqrt N$ and its two-norm is
$O(\sqrt M)$ by orthogonal projection and bounded multiplicity.
Apply \eqref{anderson:sobolev} to this corrected charge against
$v-v_{4Q}$ cut off to zero outside $4Q$, unchanged on $Q$. A cutoff
of Lipschitz constant $C/R$ gives gradient norm
$O(\|\nabla v\|_{2,4Q})$ by cube Poincar\'e. The latter follows by
telescoping the differences in each coordinate separately to give
$\sum|u-\bar u|^2\le R^2\sum|\nabla u|^2$ on an interval of length $R$,
and using successive coordinate averages, which are contractions.

For tests on the tile cube $Q_0$ use \eqref{anderson:potential} on its
initial ports with $v$ on $Q_1=4Q_0$ and gradient charged only on the
internal edges of $Q_1$. Choose the minimizing linear decomposition
modulo constants and subtract the mean of $v$ on $Q_1$. Extend $\alpha$
by zero and cut $v$ off as above. This fixed linear extension to the
global space has bounded norm and preserves the values on $Q_0$ modulo
one constant. Conversely the sum of local squared norms of restrictions
of a global potential is bounded by the overlap of the enlarged cubes
times its global squared norm, by restricting a minimizing split. These
facts hold with the same test maps through the entire trial, even when
some ports disappear.

\subsection{The real comparison}

For port variables write $P,F,D$ as in Section~\ref{anderson:records}.
The imaginary-part identity of Lemma~\ref{anderson:ct} gives
\begin{equation}\label{anderson:ward}
              (FP)_i=P_i+O(\sqrt{b_i}(|U_{x_i}|+t)).
\end{equation}
Indeed with the full normalized Green diagonal the sum on the left is
$\sqrt{b_i}|A_{x_i}|\Im G_{x_ix_i}$. This uses total remaining mass
$t_j/t$ at each physical site $j$, where $t_j$ in this expression denotes
its local clock. Use \eqref{anderson:coordinates}, the formula for
$\Im(r/A)$ and the $O(\sqrt{b_i}t)$ cost of changing the same-site
entries. In particular at an exact stage boundary, with one port of
mass one, $|K|p\le(1+Ct)p$ entrywise. The weighted Schur test and
symmetry give $\|K\|\le1+Ct$.

Use subscripts $\mathrm{phys}$ for the physical quantities entering a sweep
and $0$ for those immediately after duplication.
Let \(M_i=p_i(F_{\rm phys}p)_i=p_i^2(1+O(t))\). For initial duplicated
charges \(z\), put \(z_{\Sigma i}\) equal to their sum at physical site
\(i\). Then
\begin{equation}\label{anderson:duplicate}
 X_0(z)=X_{\rm phys}(z_\Sigma)+
 \sum_i M_i^{-1}\left(\sum_{x_j=i}|z_j|^2/b_j-|z_{\Sigma i}|^2\right).
\end{equation}
Indeed write the potential as site averages \(\bar f_i=\sum_{x_j=i}b_j f_j\)
plus fluctuations. The energy is \(D_{\rm phys}(\bar f)+\sum_i
M_i\sum_{x_j=i} b_j |f_j-\bar f_i|^2\). Maximizing the dual functional
proves \eqref{anderson:duplicate}. The parenthesis is nonnegative and gives
a broad comparison and the sharp upper estimate with diagonal
\((1+t^k)P_i^{-2}\), since \(M_i^{-1}\le(1+t^k)p_i^{-2}\) for small \(t\).

Each real record $L_1$ is a survivor correction. Pad it with zeros on
all earlier losses. A conversion leaves all conductances between
distinct physical sites unchanged, since their weights use
$\Im r_i\Im r_j|G_{ij}|^2$ times the masses and $t$. It changes the
edge between its own ports by $O(t)$. The sum of these disjoint changes
is $O(t)\mathcal E_b$ in absolute form, since the lattice part of $f$
cancels at one site. Suppose that the partial sum of the padded $L_1$
is bounded in absolute form by $\epsilon\mathcal E_b$ with
$\epsilon=O(t^{a_*/2})$. Then the current $D$ is the trace of $D_0$
perturbed by the entire sum, including conversions, \emph{inside} the
trace. In fact each correction can be moved before all earlier
eliminations because its rows and columns vanish at those pivots.
The perturbed form on the starting space is connected and relatively
within $1+O_w(\epsilon+t)$ of $D_0$ in both directions. By trace duality
the same relative comparison holds for $X$ against $X_0$ on surviving
neutral charges. Throughout the sweep $p_i$ is unchanged apart from
relative $O(t^{5000})$ at conversion. Thus on every such prefix
\begin{equation}\label{anderson:prefix-sharp}
 \begin{aligned}
 D(f)&\asymp_w\mathcal E_b(f),\\
 X(z)&\le(1+O_w(t^k))\sum_i P_i^{-2}|z_i|^2+C_w t\Lambda^+(z).
 \end{aligned}
\end{equation}

At a full sweep only reserves remain. The physical output charge form is \(q
X_{\rm out}\), because \(P_{\rm res}=\sqrt q\,p_{\rm new}\) and \(T_{\rm
res}=h_{\rm new}\). The unperturbed target for a physical survivor charge
\(z\) is
\begin{equation}\label{anderson:reserves}
                    qX_{\rm phys}(z)+w\sum M_i^{-1}|z_i|^2 .
\end{equation}
Zero padding of entirely lost sites is understood. The lattice coefficient
\(t_0 t\) becomes \(t_0qt\) and the sharper \(C't\) becomes \(C'qt\). The
broad lower and upper diagonal constants follow by convex combination,
enclosing the \(M_i^{-1}\) among the fixed constants. The sharp diagonal
coefficient in \eqref{anderson:reserves} is at most \(1+qt^k+O(t)\) relative
to \(p_{\rm new}^{-2}\). Subsequent relative errors of size
\(O_w(t^{a_*/2})\), \(a_*/2>k\), can be paid from \((q^k-q)t^k\) with \(w\)
fixed. Broad errors and those affecting \(C'\) are summable by \(\sum_j
t_j^\alpha\le t_0^\alpha/(1-q^\alpha)\) for fixed \(\alpha>0\).

\subsection{The three-step return}

Suppose at a prefix that $|U_i|\lesssim t^{a_*}$, $H_i\lesssim H$,
at least half the torus remains active, and
\eqref{anderson:prefix-sharp} holds. Then for the port kernel and
for the physical off-diagonal kernel $F^\circ$ respectively,
\begin{equation}\label{anderson:cubic}
           (F^3)_{ii}\lesssim_w t^kH,\qquad
              ((F^\circ)^3)_{xx}\lesssim_w t^kH .
\end{equation}
Indeed fix a port $i$ and set $f_j=F_{ij}/P_j$,
$A_{jk}=P_jF_{jk}P_k$, $M=\operatorname{diag}(A\mathbf1)$.
We have $D=M-A$ and $M_{jj}/P_j^2=1+O(t^{a_*})$ by
\eqref{anderson:ward}. Subtract the $M$-weighted mean $\bar f$ from
$f$ to get $g$. Since row sums are bounded and the sum of squares in
a row of $F$ is $O(H)$, including the $O(t^2)$ same-site terms,
$|\bar f|\lesssim_w L^{-3}$ and the neutral charge $z=Mg$ satisfies
$\|z\|_1\lesssim_w1$, $\|z\|_2^2\lesssim_w H$. Test at $g$ in the
dual variational formula and apply \eqref{anderson:sobolev} to get
\[
 \begin{aligned}
 \langle g,Mg\rangle+\langle g,Ag\rangle
 &\le X(z)\\
 &\le (1+O_w(t^k))\langle g,Mg\rangle+C_w t H^{1/3}.
 \end{aligned}
\]
Since $A\mathbf1=M\mathbf1$, restoring the mean costs $O_w(L^{-3})$
in $\langle f,Af\rangle=(F^3)_{ii}$. Now $tH^{1/3}+L^{-3}\lesssim t^k H$.
Restricting the nonnegative triple sum to the reserve at each site
gives the second assertion with the factor $q^{-3}$.

\subsection{Complex comparison in a common choice of phases}
\label{anderson:phase}

The initial port matrix is $QK_{\rm phys}Q^T$, where $Q$ is the real
isometry $v\mapsto(\sqrt w\,v,\sqrt q\,v)$. At each conversion the
current matrix changes to $CKC+E$ with diagonal $C$ equal to one off
the converted sites, and value $c_i=\ell_i/A_i$ on both ports of each
converted site. The square in $K$ accounts for this factor. We have
$|c_i-1|=O(\lambda)$, $\big||c_i|-1\big|=O(t^{5000})$ and $E$
consists of disjoint same-site blocks of norm $O(t)$, from the
diagonal convention. No site converts twice in a sweep.

For a prefix let $C_*$ be the product of all conversions, with each
extended by the identity to the full port space. It is the lift of a
physical diagonal $D_c$. Write $C_{\rm past}$ for the product of the
conversions up to the record being considered. Assume
\[
       \left\|\sum C_{\rm past}^{-1}J C_{\rm past}^{-1}\right\|
                       \le\epsilon=O(t^{a_*/2}).
\]
Then the matrix at the prefix end is given by
\begin{equation}\label{anderson:phase-schur}
 \begin{aligned}
  I-K_{\rm out}
   &=\operatorname{Schur}_{\rm lost}
          (I-QD_c K_{\rm phys}D_c Q^T-\mathcal R),\\
  \|\mathcal R\|&\le(1+Ct^{5000})\epsilon+Ct .
 \end{aligned}
\end{equation}
Indeed, solely in this algebraic calculation, replace each intermediate
matrix by its congruence under the product of the conversions still to
occur. At a deletion all those factors equal one on the eliminated set.
Thus the Schur identity for $I-K$ holds with the new record
$C_* C_{\rm past}^{-1}J C_{\rm past}^{-1}C_*$. At a conversion the
two versions differ by the same block correction $E$, as all later
conversions avoid these sites. Such corrections over the whole prefix
have disjoint supports. Each correction, padded by zero on lost
coordinates, can be inserted before all earlier eliminations.
This proves \eqref{anderson:phase-schur} without predicting the set
of future conversions in any probability estimate.

Write $\mathcal T_V(R)=I-\operatorname{Schur}_V(I-R)$. If
$\|(I+R)/2\|\le\rho_1<1$, all principal blocks of $I-R$ have inverse
norm at most $[2(1-\rho_1)]^{-1}$ by a geometric series. Given
survivor data $v$, extend to $u$ with $(Ru)_V=u_V$. Then
$(Ru)_{V^c}=\mathcal T_V(R)v$. Applying the shifted norm bound to
$u$ and canceling the squared deleted norm gives
\[
                 \|(I+\mathcal T_V(R))/2\|\le\rho_1 .
\]
The map $\mathcal T_V$ is Lipschitz on this ball with constant depending
only on $\rho_1$, by the block formula and inverse difference identity.
In particular if $\rho=.9$ bounds the initial physical shifted norm,
\eqref{anderson:phase-schur} gives a shifted prefix bound
$\rho+O(\lambda+\epsilon+t)$, since the complement of the range of
$Q$ has initial shifted eigenvalue $1/2$. We may take
$\rho_1=(1+\rho)/2$ for all these operations.

At the full sweep endpoint first set $\mathcal R=0$. Eliminate both
ports on every entirely lost site $V$. Splitting the two ports into
the isometry direction and its orthogonal complement leaves the
duplication of $T=\mathcal T_V(D_c K_{\rm phys}D_c)$. Next eliminate
the first ports everywhere else. The resulting matrix is
\[
             qT+wqT(I-wT)^{-1}T=qT(I-wT)^{-1}.
\]
For $B_T=(I+T)/2$, its shift is
\[
 \frac{I+qT(I-wT)^{-1}}2
       =[wI+(1-2w)B_T][(1+w)I-2wB_T]^{-1}.
\]
Since $\|B_T\|\le\rho+O(\lambda)$, the limiting upper bound on this
norm is $[w+(1-2w)\rho]/[1+w-2w\rho]$, strictly below $\rho$ by
$w(1-\rho)(2\rho-1)/(1+w-2w\rho)$. Restoring $\mathcal R$ costs
$O(\epsilon+t)$ by the Lipschitz estimate for the full eliminated set.
Thus for fixed $w$ and sufficiently small disorder the shifted bound
improves by a fixed positive amount at every sweep end.

\section{Restoring the diagonal equation}\label{anderson:reset}

At a common clock $t$ keep all reports, auxiliary scales, site types
and terminals fixed. A reset solves $U(r)=0$ and constructs an accurate
stored solution by local operations. It will be used twice with
$\alpha=s/2$ and with $\gamma=\delta/4+\eta/16$ or $\gamma=.30\delta$.

\begin{lemma}\label{anderson:reset-result}
Suppose the geometric and broad coordinate bounds hold and
$\|(I+K)/2\|\le\rho<1$. Suppose for fixed
$0<\alpha<1/4$ and $\delta/4<\gamma<1/4$ that
\begin{equation}\label{anderson:reset-in}
 \|U\|_\infty\lesssim t^\alpha,\qquad
 \max_i S_i^{1/2}\lesssim t^\gamma,\qquad \max_i H_i\lesssim H .
\end{equation}
Let $l=\log(2/t)$ and define at the input
\[
 B_+(v)=\max_i\left(\sum_j F_{ij}|v_j|^2\right)^{1/2}
                                  +\sqrt t\|v\|_\infty .
\]
For small $t$ there is a unique $z$ with
$\|z\|_\infty\le t^{2\alpha/3}$ and $U(r+z)=0$, and
\[
                 \|z\|_\infty\lesssim l t^\alpha,\qquad
                   B_+(z)\lesssim l t^\gamma .
\]
The change of $K$ in norm and of $D$ in relative form is
$O(l t^\alpha)$. The changes in $H_i^{1/4}/H^{1/4}$ tend to zero with
a power of $t$. For the spatial bound the new constant can be taken to
be the old one times $1+O(l t^\alpha)$ plus $O(l t^{\gamma-3\beta})$.
Given stored inputs accurate to $O(t^{5000})$, one can obtain accuracy
$t^{5000}$ for $r+z$ by $O_\alpha(l)$ simultaneous layers of range
$O(t^{-4})$, each subdividing any common input interval polynomially
many times in $1/t$.
\end{lemma}

\begin{proof}
We give the estimates in the order needed for both the exact and the
stored solution.

\paragraph{Two inverse norms.}
The imaginary-part identity and the bounds on diagonal entries imply
$\max_i\sqrt t\,\|G_{i,*}\|_2\le C$. By \eqref{anderson:ward},
$Q=(I+F)/2$ satisfies $Qp\le(1+Ct^\alpha)p$. It majorizes
$B=(I+K)/2$ in absolute entries. For any large fixed $C_0$ and
$j\le m_0=\lceil C_0l\rceil$ the row sums of $Q^j$ are uniformly bounded
since $p_i\asymp1$. By Cauchy--Schwarz
$|B^j v|^2\le C Q^j |v|^2$ entrywise. Applying $F$ and commuting it with
$Q$ gives $B_+(B^j v)\le C B_+(v)$.

For the tail conjugate $B$ by
$D_x=\operatorname{diag}(\exp(t^3\operatorname{dist}(x,\cdot)))$.
At separations at most $t^{-2}$ the entries change relatively by $O(t)$.
At larger separations Lemma~\ref{anderson:ct} gives negligible row
and column tails even with this weight. Thus
$\|D_xBD_x^{-1}-B\|\le Ct$ by the row and column sums. This gives
\[
              |(B^j)_{ix}|
       \le ((1+\rho)/2)^j\exp(-t^3\operatorname{dist}(i,x)).
\]
Summation costs $O(t^{-9})$ by lattice point counting. Choose $C_0$
so the sum of absolute row norms from $m_0$ onward is at most $t^{100}$.
The floor $\sqrt t\|v\|_\infty$ in $B_+$ absorbs this tail. We obtain
\begin{equation}\label{anderson:two-norms}
 \begin{gathered}
 P=(I-K)^{-1}=\tfrac12\sum_{j\ge0} B^j,\\
 \|Pv\|_\infty\lesssim l\|v\|_\infty,\qquad
             B_+(Pv)\lesssim l B_+(v).
 \end{gathered}
\end{equation}

\paragraph{The displacement.}
With $D_A=\operatorname{diag}(A_i)$ direct differentiation gives
\begin{equation}\label{anderson:derivative}
 dU=(-I+K)D_A^{-1}dr+
        \operatorname{diag}\big(\mathbf1_{\{i\ {\rm coupled}\}}
                                      2a_i U_i/A_i\big)dr .
\end{equation}
Indeed $dG=tG\operatorname{diag}(dr)G$ by the full inverse formula
on active indices. The coupled diagonal derivative is
$tA_i G_{ii}^2+(2a_i-2tr_i)G_{ii}-1=(K_{ii}-1+2a_iU_i)/A_i$,
and the auxiliary one is $t\ell_i G_{ii}^2-1/\ell_i$.

For $\|z\|_\infty$ small and $G'=G(r+z)$, the resolvent identity gives
\begin{equation}\label{anderson:reset-difference}
       \sqrt t\max_i\|(G'-G)_{i,*}\|_2+\|G'-G\|_{\max}
                                             \lesssim B_+(z).
\end{equation}
In fact $\sqrt t\,\|G_{i,*}\operatorname{diag}z\|_2\lesssim B_+(z)$
including the diagonal. Use
$G'-G=tG\operatorname{diag}(z)G'$ and $\|G'\|\lesssim1/t$ for the
row bound, then transpose symmetry to bound column norms and obtain
the maximum bound. The second-order remainder of a diagonal is
bounded by $C\|z\|_\infty B_+(z)$ by taking the diagonal of
$tG\operatorname{diag}(z)(G'-G)$. Since the second derivatives of the
$A_i$ are $O(t)$, for
$T(z)=U(r+z)-U(r)+(I-K)D_A^{-1}z$ this yields
\[
 \begin{aligned}
 \|T(z)\|_\infty&\lesssim(\|U\|_\infty+\|z\|_\infty)\|z\|_\infty,\\
 B_+(T(z))&\lesssim(\|U\|_\infty+\|z\|_\infty)B_+(z).
 \end{aligned}
\]
For the second line keep the linear term of \eqref{anderson:derivative}
inside the weighted sum. Every remaining term is individually bounded
by $C\|z\|_\infty B_+(z)$. The second derivative of each $G_{ii}$ is
uniformly bounded on maximum-norm unit directions in this ball. The two
outside row or column norms cost $O(t^{-1/2})$ each, the middle inverse
costs $O(t^{-1})$ and there are two factors $t$. Thus $T$ has Lipschitz
constant $O(\|U\|_\infty+b)$ on a ball of radius $b$ about zero.

Now $z\mapsto D_A P(U+T(z))$, with $D_A,P,U$ at entry, is a strict
contraction into the stated ball by \eqref{anderson:two-norms}. Its
fixed point solves the equation uniquely there. Apply the same bounds
at this point and absorb the terms involving the displacement norm.
Here $B_+(U)\lesssim t^\gamma$ by \eqref{anderson:reset-in} and
$F_{ii}=O(t)$. This proves both assertions on $z$.

\paragraph{Other bounds.}
Put $\theta=\|z\|_\infty$, $\psi=B_+(z)$. The outside factors of $W$
change relatively by $O(\theta)$. Interpolating the two bounds in
\eqref{anderson:reset-difference} gives
$\|\sqrt t(G'-G)_{i,*}\|_4\lesssim t^{1/4}\psi$.
The change in the normalized fourth norm off the diagonal is therefore
$O(\theta+t^{-\delta/4}\psi)$. By row Cauchy--Schwarz on the difference
of squares, symmetry and $\psi\lesssim\theta$,
$\|K'-K\|\lesssim\theta$, including the changes in the diagonal.
Through distance $t^{-3}$ the resolvent change costs
$O(t^{-3\beta}\psi)$ in the weighted maximum. More distant pairs
contribute negligibly by Lemma~\ref{anderson:ct}.

For the energy, the gauges cancel and
\[
 D(f)=\tfrac t2\sum_{ij}\Im r_i\Im r_j|G_{ij}|^2|f_i-f_j|^2 .
\]
With $V=\operatorname{diag}f$ the commutator $[V,G]$ has entries
$(f_i-f_j)G_{ij}$. Apply the commutator to
$G'-G=tG\operatorname{diag}(z)G'$ to get
\[
 \|[V,G'-G]\|_{\rm HS}
 \lesssim\theta\big(\|[V,G]\|_{\rm HS}+\|[V,G']\|_{\rm HS}\big).
\]
Absorbing the second term after the triangle inequality shows that
the energy changes relatively by $O(\theta)$ since the positive
weights are comparable to one and change relatively by $O(\theta)$.
The same holds for the dual comparisons, including the factors $p_i$
in the sharp term.

\paragraph{Local realization.}
Write $r_*=r+z$ and use the simultaneous map
$\Phi(r)=r+\tfrac12 D_{A(r)}U(r)$. By \eqref{anderson:derivative},
\[
 L=\Phi'(r_*)=D_{A(r_*)}[(I+K(r_*))/2]D_{A(r_*)}^{-1}.
\]
The gap remains fixed at $r_*$. Thus with sufficiently large $C_0$,
$\|L^j\|_{\infty\to\infty}\le C$ for $0\le j\le m_0$ and
$\|L^{m_0}\|_{\infty\to\infty}\le t^{40}$. The Taylor error at $r_*$
is quadratic in the maximum norm by the derivative bounds above.

At each site use the previous stored iterate in the ball of radius
$\lceil8t^{-4}\rceil$ enlarged by its incident zero classes. On each
common input interval the cut diagonal entry of the inverse is a
rational function of energy with numerator and denominator degrees at
most the cut volume $n\lesssim t^{-12}$. It is bounded by $C/t$ as
long as the iterates remain in a small fixed ball of $r_*$.
Subdivide at level equations of its real and imaginary parts with mesh
$t^{10000}$. Each equation after clearing denominators has degree at
most $2n$ and is either identically zero or gives at most that many
cuts. Thus only polynomially many subintervals are needed. Store the
new value computed at an interior representative on each subinterval.
The resulting map differs from the exact global map on the same stored
iterate by at most $t^{9000}$ by \eqref{anderson:cutcompare} with
$\epsilon=0$. Finite interval endpoints are omitted as specified in
Section~\ref{anderson:replay}.

For a block of $m_0$ layers starting at maximum error $b\le2t^{2\alpha/3}$,
variation of constants keeps intermediate errors at most
$2C(b+m_0t^{9000})$. Indeed, up to the first possible crossing the
sum of quadratic terms after propagation is
$O(m_0(b+m_0t^{9000})^2)$, smaller than the slack. The error at block
end is bounded by
\[
 t^{40}b+C m_0(b+m_0t^{9000})^2+C m_0t^{9000}
                    \le t^{2\alpha/5} b+t^{8000}.
\]
The initial error meets the required bound by the displacement estimate.
Taking $\lceil15000/\alpha\rceil$ blocks suffices for $t^{5000}$ accuracy.
All operations have the specified ranges by Lemma~\ref{anderson:metric}.
\end{proof}

\section{One ordinary trial}\label{anderson:matrix}

Here we fix the energy and the entering history. We prove the estimate
for the exact system on the full torus, with the local norms of
Section~\ref{anderson:records}. Its use for stored decisions is
addressed in Section~\ref{anderson:sweep}.

\subsection{Conditional experiment and stopping rule}

Start just after the simultaneous conversions. Use the uniform random
order and the conditional laws of Section~\ref{anderson:design}. Thus
unread suffixes at distinct sites are independent given the held
reports and the history, including the saved reports of provisional
sites. This requirement concerns sites available for physical queries.
Hard pending sites cannot be reached. Auxiliary signs and the
permutation are fresh. Reveal the order one slot at a time. If a
site has departed its slot contributes zero. The same convention
applies after any stop.

For the color in question put
\[
 M_0=t^r,\qquad M=4t^{r-d},\qquad
 \omega_{ij}=(1+\operatorname{dist}(i,j))^\beta .
\]
We require the following bounds at the beginning of each step.
Use the coordinate bounds of Section~\ref{anderson:design}, the active
inverse decay of Lemma~\ref{anderson:ct}, and
\begin{equation}\label{anderson:matrix-stops}
 \max_i |U_i|\le Ct^{a_*},\qquad H_i\le CH,\qquad
 \omega_{ij}|W_{ij}|\le C\quad(i\ne j).
\end{equation}
Use \(S_i\le M\) on the tested rows, with \(S_i\le CM_0\) at entry
and on the exterior strip of width \(t^{-3}\) throughout the trial.
Every possible edit is on a tested row. We need the broad upper bound
for the port Laplacian in the potential norm \eqref{anderson:potential}
and the cubic return bound \eqref{anderson:cubic} at the current
prestate. Stop after the first violation. One may also stop after a
crossing of any of the other global bounds. All stops use only the
history through the crossing. At a count alarm we include the whole
proposed update except when a single exploration would have more than
\(B\) centers, in which case there is no numerical action.

\begin{proposition}\label{anderson:matrix-result}
Let \(\tau_{\rm num}\) be the first slot at which any inner bound
of \eqref{anderson:tests} fails on the exact records,
\(\tau_{\rm count}\) the first count alarm, and \(\tau_{\rm glob}\)
the first global crossing. Use infinity for an absent event. For
sufficiently small \(w\) and then sufficiently small disorder,
conditionally on the entering history, we have
\[
 \mathbb P\bigl(\tau_{\rm num}<\tau_{\rm count},\
                 \tau_{\rm num}\le\tau_{\rm glob}\bigr)
                 \le\exp(-t^{-k/10}).
\]
This holds also with every slot auxiliary. In the energy test we
pull the full
record back by the fixed extension on \(Q_0\), including all incident
edges. The estimate is uniform in the volume and in the specified
entering states.
\end{proposition}

We prove the proposition in the rest of the section. All conditional
calculations concern a prestate satisfying the stated bounds and,
for the divisor estimate, auxiliary stops on individual inverse entries
specified below. For a possible next root \(x\) let \(\mathbb E_x\)
denote expectation over its replies with this prestate fixed. Write
\[
                     \Sigma Y=\sum_x\mathbb E_x Y .
\]
An expression depending on the root inside \(\Sigma\) uses that root's
update. If there are \(j\) slots left, the actual conditional expectation
is \((\Sigma Y)/j\). In particular we never condition a one-step law
on passing a count test. There are \(O(t^{-20})\) slots, so
\(\sum_j j^{-1}\le C\log(2/t)\). Before choosing \(w\) we fix the
compact bounds on \(r_i\), including a positive lower bound on
\(\Im r_i\), uniform bounds on \(|A_i|^{\pm1}\) and \(|a_i|\),
the spatial and fourth-sum constants in
\eqref{anderson:matrix-stops}, and the requirement \(q=1-w\ge3/4\).
The sharper bound \(|a_i|\le C_w\lambda\) and the comparison of port
forms may have constants depending on \(w\). We specify the uniform
coefficients needed when choosing it.

\subsection{Single updates and simultaneous installations}

For each available root first consider the ordinary update, even if
the reply would cause an exploration. Write \(\gamma\) for its
coefficient. In the two cases it is
\begin{equation}\label{anderson:matrix-rank}
 \begin{aligned}
  \gamma&=\Delta/(1+\Delta U_x)
                    &&\text{on a coupled site},\\
  \gamma&=v/(1+v W_{xx}),\qquad v=\pm\sqrt{wt}+wt\,r_x/\ell_x
                    &&\text{on an auxiliary site}.
 \end{aligned}
\end{equation}
Indeed, at a coupled site the change in \(y_x\) is
\(A_x\Delta/(1-\Delta r_x)\), by \(2a_x\Delta+\Delta^2=wt\).
On an auxiliary site it is \(\ell_x v\). Rank-one inversion therefore
gives the physical inverse change \(-A_x\gamma G_{:x}G_{x:}\).
For the coupled root the new square root of \(A_x\) is
\(\sqrt{A_x}/(1-\Delta r_x)\). Substitution using
\(A_xG_{xx}=U_x+r_x\) gives the new gauged pivot row
\(W'_{xj}=W_{xj}/(1+\Delta U_x)\), including the diagonal.
Thus in both cases, on all physical coordinates,
\[
 W'=W-\gamma W_{:x}W_{x:},\qquad U_i'=U_i-\gamma W_{ix}^2 .
\]
The denominators stay away from zero by \eqref{anderson:matrix-stops}
and small disorder. Uniformly for small \(w\),
\begin{equation}\label{anderson:matrix-mom}
 \begin{aligned}
 |\mathbb E_x\gamma|&\le Cwt(|U_x|+\sqrt t),\\
 |\mathbb E_x\gamma^2-wt|+
 \big|\mathbb E_x|\gamma|^2-wt\big|&\le Cwt(|U_x|+\sqrt t),\\
 \mathbb E_x|\gamma|^j&\le C_jwt\lambda^{j-2}\qquad(j\ge2).
 \end{aligned}
\end{equation}
For the coupled case subtract \(\Delta\) from \(\gamma\) to get
\(-U_x\Delta^2/(1+\Delta U_x)\), and use the first two moments of
\(\Delta\) and \(|\Delta|\le2\lambda\). In the auxiliary case expand
\(\gamma=v-v^2 W_{xx}+O((wt)^{3/2})\). The contribution \(wt\,r_x/\ell_x\)
in the mean cancels the corresponding part of \(wt W_{xx}\).

In physical units the increment of \(h\) is
\(-c h_{:x}h_{x:}\) with \(c=\gamma/\sqrt t\). In port units, with
\(x\) denoting the deleted port of mass \(w\), that of \(T\) on
survivors is \(-c T_{:x}T_{x:}\) with \(c=\gamma/\sqrt{wt}\).
Use the appropriate convention in each calculation. On a late
reversal let \(Z\) be the set of sites installed simultaneously and
\(V\) their ports. If \(D_Z\) denotes their diagonal change, set
\[
               B_Z=D_Z(I+G_{ZZ}D_Z)^{-1}.
\]
The physical inverse change is \(-G_{:Z}B_ZG_{Z:}\). This formula
follows from the full inverse by multiplication, so it also holds
on entries retained for monitoring after loss of their damping,
using the full inverse on those rows and columns. On surviving
sites the increment of \(h\) is
\begin{equation}\label{anderson:matrix-block}
 -\sum_{z,z'\in Z} C_{zz'}h_{:z}h_{z':},\qquad
 C_{zz'}=\frac{(B_Z)_{zz'}}{\sqrt t\,\sqrt{A_z}\sqrt{A_{z'}}}.
\end{equation}
The two square roots account for the endpoint gauges. The subtraction
in \(W\) on coupled diagonals never enters these factors, since the
endpoints survive. In port units use one port for each \(z\), taking
the bit port at \(x\), and divide the coefficient by
\(b_z^{1/4}b_{z'}^{1/4}\). Then \eqref{anderson:matrix-block} holds
with \(T\) in place of \(h\).

Let \(N=\lceil C_B t^{-3u}\rceil\) bound the number of candidate sites
and ports in the ball of radius \(3BR\) about a root. A center has
diagonal change \(O(\lambda)\), and every other change is \(O(\sqrt t)\).
In fact without a sign reversal the change in report modulus on a
request through the horizon is \(O(t/\lambda)\) in the late regime.
Substituting a provisional site costs an additional \(O(t)\) at
conversion and \(O(\sqrt t)\) for a possible auxiliary update. Hence
\[
       \sum_{z\in Z}|(D_Z)_{zz}|\le C_B(\lambda+N\sqrt t).
\]
This makes \(\|G_{ZZ}D_Z\|_{\infty\to\infty}\le1/2\) by the entry
bounds, after reducing the disorder. In the Neumann expansion of
\(B_Z\) every term has a factor from each endpoint, with a single
factor for the term \(D_Z\) itself. It follows that
\(|C_{zz'}|\le C t^{-1/2}\), and \(|C_{zz'}|\le CN^2\) if at least
one endpoint is not a center. With just one center and no return
reversal at the root, \(|C_{xx}-c|\le CN^2\) as well. Indeed the
root diagonal change differs from its single-step value by \(O(\sqrt t)\).
The one-site coefficient before normalization is Lipschitz in that
change, and terms of the expansion visiting other sites cost
\(O(N\sqrt t)\) by summing the geometric series with one distinguished
visit.

Off a late reversal put \(C=c e_x e_x^{\mathsf T}\). On an aborted
exploration put \(C=0\) and delete nothing. Pad coefficients by zeros
over the candidate set. Write \(\varepsilon_{zz'}\) for the difference
from \(c e_x e_x^{\mathsf T}\), and \(\varepsilon^{(2)}\) for any
difference of products of two coefficients from the corresponding
single-step product, allowing conjugation. Then
\begin{equation}\label{anderson:matrix-errors}
 \begin{aligned}
 \mathbb E_x|\varepsilon_{zz'}|+\mathbb E_x|\varepsilon_{zz'}|^2
       &\le C N^6 t^{1-4a},\\
 \mathbb E_x|\varepsilon^{(2)}|&\le C N^6 t^{1/2-4a},\\
 \mathbb E_x|\varepsilon^{(2)}|^2&\le C N^6 t^{-4a}.
 \end{aligned}
\end{equation}
Indeed a late sign reversal has probability \(O(t/\lambda^2)\le
Ct^{1-2a}\), by the ratio of the held to the next modulus.
The same estimate applies to a fresh request through the horizon.
A reversal together with a second center or a return reversal has
probability at most \(CN t^{2-4a}\) by successive conditioning. This
also covers an abort. The coefficient bounds on these two events give
the first line. The other lines follow by expanding the product
difference and using the maximum \(Ct^{-1/2}\).

In sums over roots, specify an internal index by its displacement
from \(x\), with a port type if needed. For fixed displacement and type
this index is injective in \(x\). Summing a squared expression with
four such indices costs at most \(N^8\) times a uniform bound for
fixed displacements, by Cauchy--Schwarz. Fixed powers through \(N^{50}\)
are \(O(t^{-10^{-15}})\). We use this loss only in estimates with
substantially larger exponent margins. In particular a product
involving only centers has bounded multiplicity in a single step,
since there are at most \(B\) centers.

\subsection{Three estimates on the current columns}

Ward's identity on active indices, from the difference of the full
inverse and its adjoint, gives
\[
 G^*\operatorname{diag}(t_i\Im r_i)G
   =\Im G=G\operatorname{diag}(t_i\Im r_i)G^* .
\]
Both \(T\) and \(h\) have row and column two-norms bounded by \(C\),
entries bounded by \(C\sqrt t\), fourth sums bounded by \(CH\) and
operator norms at most \(C/\sqrt t\). Here we used
\eqref{anderson:matrix-stops} and \(\|G\|\le C/t\). With \(F=|T|^{\circ2}\)
and \(\pi(i)\) the site of port \(i\), we have
\begin{equation}\label{anderson:matrix-ward}
 \begin{aligned}
 (FP)_i &= P_i(1+O(t^{a_*})),\\
 \left|\sum_j P_j\overline{T_{ij}}T_{yj}\right|
     &\le C\bigl(|G_{\pi(i),\pi(y)}|+t\bigr)
                  \qquad(\pi(i)\ne\pi(y)).
 \end{aligned}
\end{equation}
Indeed the first sum without diagonal subtractions is
\(\sqrt{b_i}|A_{\pi(i)}|\Im G_{\pi(i),\pi(i)}\), by adding the port
masses at each site. Use \eqref{anderson:coordinates} and the identity
for \(\Im(r_i/A_i)\) at conversion. The other sum likewise uses the
corresponding entry of \(\Im G\). The subtractions cost \(O(t)\)
in both sums.

A stronger column estimate, for either \(T\) or \(h\) denoted here
by \(T\), with \(\pi\) the identity in physical units, is
\begin{equation}\label{anderson:matrix-column}
             \|\operatorname{diag}(T_{:x})T\|^2
                    \le C t^{\delta/2+\eta}.
\end{equation}
To see this put \(f_i=|T_{ix}|^2\) and take the rows where
\(f_i>t^{1+\delta/2+\eta}\) as a set \(A\). On the other rows the
operator norm bound suffices. On \(A\) we have
\(\sum_{i\in A}f_i\le Ct^{\delta/2-\eta}\) by the fourth sum.
Consider first the rows of
\(\sqrt t\,G\operatorname{diag}(\sqrt{t_i\Im r_i/t})\), with row
duplication if necessary, multiplied by \(\sqrt{f_i}\).
By Ward the squared Hilbert--Schmidt norm of their Gram matrix is
bounded by
\[
 C\sum_{i,j\in A} f_i f_j\omega_{\pi(i),\pi(j)}^{-2}
   \le C\bigl(t^{.7}+t^{\delta-2\eta+.2\beta}\bigr).
\]
At distances up to \(t^{-.1}\) use \(Ct^{-.3}\) choices of \(j\),
\(f_j\le Ct\) and \(\sum_i f_i\le C\). At larger distances use the
mass of \(A\) twice. Row factors have bounded norm and the column
rescaling and duplication factor on the right by a bounded operator.
The weighted diagonal correction has norm \(O(t)\). Taking the
square root of the Gram bound proves \eqref{anderson:matrix-column}
since \(.2\beta>4\eta\). The same estimate holds with conjugation
of either factor.

Write \(\mathcal E=\mathcal E_{t_0t}\) for the squared potential norm
on the initial ports. Use the representative \(f_i=\alpha_i+v_{\pi(i)}\)
with mean-zero lattice part in its minimizing decomposition. For
\(\mathcal E(f)\le1\) we have
\begin{equation}\label{anderson:matrix-dual}
 \begin{aligned}
 \|\alpha\|_2&\le1,\qquad \|v\|_\infty\le C\sqrt t,\\
 |\langle g,v\rangle|&\le C\sqrt t\,\|g\|_2^{1/3}\|g\|_1^{2/3},\\
 \sum_{i,j:\,\operatorname{dist}(\pi(i),\pi(j))\le b}
      |f_i-f_j|^2&\le C b^5\qquad (b\ge1).
 \end{aligned}
\end{equation}
Here \(v\) is lifted to ports in the pairing. These follow from
\eqref{anderson:sobolev}, \eqref{anderson:translation} and
\(\|\nabla v\|_2\le\sqrt{t_0t}\le\sqrt t\), using a point mass
for the maximum estimate. In the pairing \(g\) may
have nonzero sum because the zero mode is omitted. For future use put
\[
 E_x(f)=\sum_i F_{ix}|f_i-f_x|^2.
\]
The broad comparison and the lower bound on \(P\) at fixed \(w\)
give \(\sum_x E_x(f)\le C_w\) over the present ports.

\subsection{The two survivor records}

Use the Euclidean norm for \(J\) and the potential norm for \(L_1\).
As a map from potentials to charges, \(L_1\) has output norm measured
by the dual norm \(\|\cdot\|_{\mathcal E^*}\). We claim that on each
legal prestate the increments in \eqref{anderson:jl} satisfy
\begin{equation}\label{anderson:matrix-target}
 \begin{aligned}
 \|J\|+\|L_1\|&\le Ct^s,\\
 \|\Sigma J\|+\|\Sigma L_1\|&\le Ct^{a_*},\\
 \Sigma\bigl(\|Jb\|_2^2+\|J^*b\|_2^2+
       \|L_1f\|_{\mathcal E^*}^2\bigr)&\le Ct^s
 \end{aligned}
\end{equation}
for \(\|b\|_2\le1\), \(\mathcal E(f)\le1\). All matrices are extended
by zero on departed coordinates. For \(L_1\) the squared bound gives
the second moment of its self-adjoint representative on the fixed
potential Hilbert space.

For a single update deleting just the first port \(x\), the entries
of \(J\), and the edge weights defining the Laplacian \(L_1\), are,
respectively, for \(i,j\ne x\),
\begin{equation}\label{anderson:matrix-single}
 \begin{aligned}
 &-2c T_{ij}T_{ix}T_{xj}
    +\bigl(c^2-(1-K_{xx})^{-1}\bigr)K_{ix}K_{xj},\\
 &P_iP_j\bigl[-2\Re(c\overline{T_{ij}}T_{ix}T_{xj})
       +(|c|^2-P_x^2/D_{xx})F_{ix}F_{xj}\bigr].
 \end{aligned}
\end{equation}
This follows by expanding the two squares and taking the Schur
complement. Loops give zero in the Laplacian. Both subtracted
coefficients are \(1+O(t^{a_*})\) by \eqref{anderson:matrix-ward}.
In port units \eqref{anderson:matrix-mom} gives
\begin{equation}\label{anderson:matrix-mismatch}
 \begin{aligned}
 |\mathbb E_x c|&\le C\sqrt t\,t^{a_*},\qquad
     \mathbb E_x|c|^4\le C/t,\\
 |\mathbb E_x c^2-1|+
   \big|\mathbb E_x|c|^2-1\big|&\le Ct^{a_*}.
 \end{aligned}
\end{equation}

\paragraph{Mean of the hypothetical single update.}
For now use \eqref{anderson:matrix-single} even on a reversal.
Include the missing endpoints \(i=x\) or \(j=x\) in the linear
term. In the signed sum the resulting \(J\) matrix is a constant
times the entrywise product of \(T\) with \(T M' T\), where \(M'\)
is diagonal with entries \(\mathbb E_x c\) on the possible roots and
zero elsewhere. Its absolute row and column sums are at most
\(C t^{a_*}\) by Cauchy--Schwarz, the row two-norm bound and
\(\|M'\|\|T\|\le Ct^{a_*}\). For \(L_1\) take real unit tests \(f\),
put \(A=\operatorname{diag}(f)\), and use the commutator
\([A,T]=AT-TA\). The absolute quadratic form of the signed linear
sum is at most
\[
 C\|[A,T]\|_{\rm HS}\|[A,TM'T]\|_{\rm HS}\le Ct^{a_*}.
\]
Indeed \(\|[A,T]\|_{\rm HS}^2=\sum_x E_x(f)\), and
\([A,M']=0\). The extra terms at the pivot endpoints just inserted
cost at most \(Ct F_{ij}\) per entry or edge after summation,
since \(|T_{xx}|\le C\sqrt t\). The quadratic terms including the
Schur corrections use the \(O(t^{a_*})\) mismatch in
\eqref{anderson:matrix-mismatch}, bounded row sums of \(F\), and
\[
 \sum_{ij} F_{ix} F_{jx}|f_i-f_j|^2\le C E_x(f).
\]
This proves the required signed bound for the hypothetical update.

\paragraph{Endpoint and Schur corrections.}
On a late reversal the actual step may lose several ports or be
aborted. Denote the candidate ports within \(3BR\) of the root by
\(\mathcal N_x\). For a unit potential put
\[
 B_x(f)=\sum_{z\in\mathcal N_x} E_z(f)
       +\sum_{z,z'\in\mathcal N_x}|f_z-f_{z'}|^2 .
\]
For a Euclidean unit test \(b\) use the same definition with every
difference replaced by \(|b_i|+|b_j|\) on the corresponding pair.
In both cases \(B_x\le CN^2\) and \(\sum_x B_x\le CN^4\). For the
potential use \eqref{anderson:matrix-dual}, counting at most \(N\)
roots for any given nearby pair. For the Euclidean test use the row
and column sum bounds and the same counting.

In either matrix the block being eliminated has diagonal bounded
away from zero and absolute off-diagonal row sums \(O(Nt)\) by
\eqref{anderson:matrix-ward}. Thus the inverse on the block has bounded
absolute row sums. The Schur correction on survivors has weights
bounded by
\[
                  C\sum_{z,z'\in V}F_{iz} F_{jz'} .
\]
For the Laplacian the added conductances are precisely the sum of
these products with coefficients
\(P_iP_z(D_{VV}^{-1})_{zz'}P_{z'}P_j\), as follows from the
off-diagonal entries and zero row sums. The same bound holds for the
hypothetical single correction. Each can be handled separately on
the reversal event.

When expanding a rank change with all endpoints included, an entry
or edge with a missing endpoint \(j\in\mathcal N_x\) is bounded by
\(C N^4\sum_{z\in\mathcal N_x} F_{iz}\), for either rank change.
Indeed \(|C_{zz'} T_{z'j}|\le C\), and the linear product uses
\(2|T_{ij}T_{iz}|\le F_{ij}+F_{iz}\). The quadratic case uses two
such inner factors and the same inequality on the outside pair.
These estimates apply to each linear and quadratic part. For
\(L_1\) removing an edge removes the entire corresponding Laplacian,
including both diagonal contributions.

The absolute bilinear forms of these corrections on a reversal are
each bounded, for the appropriate tests, by
\begin{equation}\label{anderson:matrix-edge}
             CN^8 B_x(f)^{1/2} B_x(g)^{1/2}.
\end{equation}
For instance the weight \(F_{iz}F_{jz'}\) gives the squared cost
\(C(E_z(f)+E_{z'}(f)+|f_z-f_{z'}|^2)\) by inserting \(z,z'\)
in the difference. For a missing endpoint the single weight \(F_{iz}\)
gives \(C(E_z(f)+|f_z-f_j|^2)\). Sum over the indicated internal
choices and apply Cauchy--Schwarz. The Euclidean version follows by
majorizing matrix pairings using the two sums of absolute endpoint
values. Thus the total mean and the sum of squared output norms of
these corrections are each at most \(CN^{24}t^{1-2a}\), by the
probability of a late reversal and the two bounds on \(B_x\).
For the squared output norms one takes the supremum over \(g\) at
each root. This argument already estimates the potential dual norm.

\paragraph{Mean of the rank corrections.}
It remains to compare the rank terms with all endpoints included,
using \eqref{anderson:matrix-errors}. On an abort the difference
cancels the entire hypothetical rank change. For the linear term
replace \(M'\) in the earlier calculation by the sum over roots
of the means of the coefficient error matrices. Its absolute row
and column sums are \(O(N^8t^{1-4a})\), since each entry has at most
\(N\) possible roots and each row or column at most \(CN\) possible
partners. The Euclidean estimate and the two commutator terms in
which \(A\) acts on \(T\) cost \(O(N^8 t^{1/2-4a})\).
For the additional term use
\[
 \|T[A,M']T\|_{\rm HS}
 \le Ct^{-1/2}\sqrt N\,\|[A,M']\|_{\rm HS}
 \le CN^{10}t^{1/2-4a}.
\]
The first inequality uses the bounded row two-norms of \(T\) on
the right and the row support of \([A,M']\). The second uses
\eqref{anderson:matrix-dual} for the nearby pairs. Before the
coefficient, a quadratic correction with four internal indices is
bounded by a constant times
\[
                      (F_{iz}+F_{iv})(F_{jz'}+F_{jv'}).
\]
Using \eqref{anderson:matrix-errors} and the estimate for
\(F_{iz}F_{jz'}\) above, summing over at most \(N^4\) choices and
then over roots costs at most \(CN^{16}t^{1/2-4a}\). This completes
the signed mean estimate in \eqref{anderson:matrix-target}.

\paragraph{Sum of squared outputs.}
First consider the linear terms in \eqref{anderson:matrix-single}.
For \(L_1\), ignoring the scalar coefficient and taking real tests,
the output before taking the real part has entries
\[
 g_i=T_{ix}\sum_j T_{xj}v^i_j,\qquad
 v^i_j=P_iP_j\overline{T_{ij}}(f_i-f_j).
\]
Use \(v^i_j=T_{ij}b_j\) for \(J\). In either case
\(\sum_i\|v^i\|_2^2\le C\), so with all endpoints included
\begin{equation}\label{anderson:matrix-linear}
 \sum_x\|g\|_2^2\le Ct^{\delta/2+\eta},\qquad
 \sum_x\|g\|_1^2\le C/t .
\end{equation}
For the first apply \eqref{anderson:matrix-column} for each \(i\),
using symmetry. For the second use Cauchy--Schwarz in \(i\) against
\(T_{:x}\), then \(\|T\|^2\le C/t\). Omitting \(j=x\) adds a term
with both squared sums \(O(t)\), by \(|T_{xx}|\le C\sqrt t\) and
\(\sum_{ix}|v^i_x|^2\le C\). Dropping the output at \(x\) decreases
both norms. These estimates allow the coefficient \(c\) by
\(\mathbb E_x|c|^2\le C\).
For the filled linear correction replace \(T_{ix},T_{xj}\) by
\(T_{iz},T_{z'j}\) with fixed displacements. The second bound
persists by injectivity of \(x\mapsto z'\). The first is now \(O(1)\)
by \(\sup |T_{iz}|^2\le Ct\) and \(\|T\|^2\le C/t\). Multiply by
\(CN^{10}t^{1-4a}\) using \eqref{anderson:matrix-errors} and the
cost of the displacements. Extra endpoint restrictions on a reversal
cost \eqref{anderson:matrix-edge}.

For the principal quadratic rank term use only the actual surviving
endpoints of a completed update, and zero on an abort. Include the
ordinary Schur correction on a single update. On a reversal account
for the actual Schur correction separately by
\eqref{anderson:matrix-edge}. In particular we do not have to estimate
the squared norm of a principal quadratic output at a site that
has just been removed. The \(J\) output is bounded entrywise by
\[
              C(1+|c|^2)F_{ix}\sum_j F_{jx}|b_j|.
\]
The sum of squared two-norms costs \(CH/t\) by the fourth sums,
\eqref{anderson:matrix-mismatch} and bounded row sums of \(F\).
For \(L_1\) the corresponding bound is
\[
             C(1+|c|^2)F_{ix}(|f_i-f_x|+E_x(f)^{1/2}).
\]
Its squared one-norms cost \(C/t\) after summation. The term with
\(E_x(f)^{1/2}\) costs \(CH/t\) in squared two-norms. For the other
term take out one factor \(F_{ix}\) and sum \(E_x(f)\).
On an early step \(\mathbb E_x|c|^4\le Ct^{2a-1}\) by
\eqref{anderson:matrix-mom}. On a late step without reversal
\(|c|\le C\). Thus \(F_{ix}\le Ct\) suffices in both cases.
On a late reversal the full radius-\(R\) ball of active sites about
the root is removed, so \(F_{ix}\le Ct^{1+2\beta u}\) on surviving
outputs. Together these estimates cost at most \(C(t^{2a}+t^{2\beta u})\).

For the quadratic coefficient error keep the same survivor restrictions.
At fixed displacements the absolute majorant for \(L_1\) before the
product coefficient is a sum of terms of the type
\[
          C F_{iz}\bigl(|f_i-f_z|+|f_z-f_{z'}|
                                +E_{z'}(f)^{1/2}\bigr).
\]
Its squared one-norms and two-norms sum over roots to at most
\(CN^2\) and \(CN^2t\), respectively. Indeed use bounded row sums,
\(\max F_{iz}\le Ct\), injectivity, and
\eqref{anderson:matrix-dual} on nearby pairs. For \(J\) replace the
parenthesis by \(\sum_j F_{jz'}|b_j|\), with the same bounds.
Multiply these estimates by \(CN^{14}t^{-4a}\) for coefficient
moments and displacements. Since \(J\) is complex symmetric its
adjoint estimates follow by conjugation.

The resulting bounds for the rank contributions to \(L_1 f\) are
\(\Sigma\|g\|_2^2\le Ct^{2\beta u}\) and
\(\Sigma\|g\|_1^2\le C/t\), with the corrections of
\eqref{anderson:matrix-edge} estimated separately. To pair with the
lattice part of a unit test, \eqref{anderson:matrix-dual} and
H\"older's inequality give additional squared cost at most
\[
 Ct(\Sigma\|g\|_2^2)^{1/3}(\Sigma\|g\|_1^2)^{2/3}
      \le Ct^{1/3}.
\]
We can use the fixed representatives even for individual pieces of a
sum, since the complete output charge is neutral. This proves the
last line of \eqref{anderson:matrix-target}.

\paragraph{Size of one increment.}
For \(J\) each linear term has operator norm
\(O(t^{\delta/4+\eta/2}\sqrt t)\) before its coefficient by
\eqref{anderson:matrix-column} on one side and the entry bound on
the other. A quadratic term has norm \(O(H)\) before its coefficient,
by Cauchy--Schwarz on the fourth sums of the two outside columns
at each end. The Schur term costs \(CN^2 H\). The maximum
\(Ct^{-1/2}\) per rank factor, even with \(N^4\) terms, proves the
claimed jump bound.

For \(g=L_1 f\), \(\mathcal E(f)\le1\), a linear term, apart from
bounded factors at \(i\), conjugations and its coefficient, is
\[
       T_{iz}\sum_{j\ {\rm surviving}}
             P_j\overline{T_{ij}}T_{z'j}(f_i-f_j).
\]
We have \(\|T_{:z} f\|_2\le C\sqrt t\) for pointwise multiplication,
using \(\|\alpha\|_2\le1\) and \(\|v\|_\infty\le C\sqrt t\).
Thus the \(f_j\) term has two-norm \(O(t^{\delta/4+\eta/2}\sqrt t)\)
before its coefficient by \eqref{anderson:matrix-column}. In the
\(f_i\) term the inner sum without \(f_i\) is bounded by
\(C(|G_{\pi(i),\pi(z')}|+Nt)\) by \eqref{anderson:matrix-ward}
and omission of at most \(N\) entries, or by \(C\) for equal sites.
For \(v_{\pi(i)}\) use
\[
         \big\| (T_{iz}G_{\pi(i),\pi(z')})_i\big\|_2
                    \le C\sqrt{H/t},
\]
by the fourth sums including the bounded physical diagonal. After the
coefficient the cost is \(O(\sqrt{H/t}+Nt)\).
For \(\alpha_i\) take a supremum of the multiplier. With both
internal sites centers on a reversal, the surviving endpoint is at
distance at least \(R\) from both. This gives two factors
\(t^{\beta u}\) after the coefficient, with at most \(B^2\) pairs.
All other pairs in such an installation have coefficient \(O(N^2)\),
giving \(O(N^2\sqrt t)\) each. On early single updates use
\(|c|\le Ct^{a-1/2}\), and on late single updates use \(|c|\le C\).

For a quadratic term the product of two outside \(T\) factors at \(i\)
multiplies \(\alpha_i\) and a bounded inner pairing. With all internal
sites centers, it gains \(t^{2\beta u}\) after both coefficients,
with at most \(B^4\) choices. Otherwise one coefficient is small,
or the update is single and the preceding bounds on \(c\) suffice.
The \(v_{\pi(i)}\) and \(f_j\) terms use the two-norm of the outside
product, at most \(C\sqrt H\), and a factor \(C\sqrt t\) from the
lattice maximum or the column bound for \(T_{:z}f\). Even the
coefficient product \(C/t\) leaves \(C\sqrt{H/t}\).
Schur terms have the same estimates with bounded coefficients.
Consequently \(\|g\|_2\le Ct^{2\beta u}\).

For the one-norm each linear term costs \(C\) before the coefficient,
using \(\|T_{:z}f\|_2\le C\sqrt t\) on the side containing the
potential, the bounded column two-norm on the other side and
\(\|T\|\le C/\sqrt t\) between them. Each quadratic term costs
\(C\sqrt t\) before coefficients by Cauchy--Schwarz on the two
column pairs. Hence \(\|g\|_1\le CN^4/\sqrt t\).
By \eqref{anderson:matrix-dual} the dual norm is at most
\(C(t^{2\beta u}+N^3 t^{1/6})\). This finishes
\eqref{anderson:matrix-target}.

\subsection{Physical row increments and their moments}

For the row tests revert to physical coordinates. Set
\(F^\circ_{ij}=|h_{ij}|^2\mathbf 1_{\{i\ne j\}}\) and
\(F^+=F^\circ+C_0 tI\) with \(C_0\) large enough to dominate the
squared diagonal of \(h\). The row sums of \(F^+\) are bounded and
the squared row sums \(\sum_j(F^+_{ij})^2\) are at most \(CH\).
The cubic estimate \eqref{anderson:cubic} implies
\begin{equation}\label{anderson:matrix-cubic}
                    ((F^+)^3)_{ii}\le C_w t^k H .
\end{equation}
Here the cube is a matrix product. Indeed restricting to reserve
ports in the nonnegative cubic sum costs at most \(q^{-3}\), and
the added diagonal contributes \(O(tH+t^3)\).

For one update let \(d_{ij}\) be the increment of \(h_{ij}\), using
the right side of \eqref{anderson:matrix-block} on \emph{all} old
coordinates in an installation. Set \(b_i=d_{ii}/\sqrt t\), now
using \(b\) for the vector of increments of \(U\). These formulas
give the correct changes on survivors. The artificial values on lost
coordinates are used only in computing upper estimates. Write \(d_i\)
and \(h_i\) for rows. Products of vectors below are pointwise.
The hypothetical single step and its error are
\[
 d^0_{ij}=-\gamma h_{ix}h_{xj}/\sqrt t,\qquad
 b^0_i=-\gamma h_{ix}^2/t,\qquad e_i=d_i-d_i^0 .
\]
For a surviving \(i\), the increment in the fourth-sum record is
\[
 \sum_{j\ne i}\bigl(|h_{ij}+d_{ij}|^4-|h_{ij}|^4\bigr),
\]
where the sum runs over the old columns. The analogous upper
record for \(S_i\) uses
\((h_{ij}+d_{ij})(U_j+b_j)\) in place of \(h_{ij}U_j\).
Omitting the newly lost columns would subtract nonnegative terms,
so the cumulative changes bound the actual increases from entry.
At loss of a row freeze its records just before the loss. For an
individual entry freeze on loss of either endpoint. The algorithm
can compute these quantities from the observed changes. The weighted
test in \eqref{anderson:tests} uses the actual \(S_i\).

Here are estimates before freezing, valid even on filled coordinates.
In bounds with a term \(Cw\), its coefficient \(C\) can be chosen
independently of small \(w\).
\begin{equation}\label{anderson:matrix-rows}
 \begin{aligned}
 \|\Sigma d_i\|_2+t^{-1/2}\|\Sigma d_i\|_\infty+|\Sigma b_i|
   &\le Cw\sqrt{S_i+t}+C_w t^{.3},\\
 \|\operatorname{diag}(h_i)\Sigma d_i\|_2
   &\le Cw t^{1/2+\delta/4}\sqrt{S_i+t}+C_wt^{.8},\\
 \Sigma |d_{ij}|^2
   &\le Cw((F^+)^2)_{ij}+C_w t^{1.3},\\
 \Sigma |b_i|^2&\le C_w t^\delta,\\
 \Sigma\|e_i\|_2^2&\le C_w t^{.9},\qquad
       \Sigma|e_{ij}|^2\le C_w t^{1.9},\\
 \Sigma\|d_i U\|_2^2 &\le Cw(F^+S)_i+C_wt^{.3},\\
 \Sigma(\|h_i b\|_2^2+\|d_i b\|_2^2)&\le C_wt^\delta .
 \end{aligned}
\end{equation}
For the principal row mean the coefficient vector with entries
\(-h_{ix}\mathbb E_x\gamma/\sqrt t\) has two-norm at most
\(Cw\sqrt{t(S_i+t)}\) by \eqref{anderson:matrix-mom}. Multiply by
\(h\), using its operator norm, the column two-norms and
\eqref{anderson:matrix-column}, respectively. The variance of
\(d^0_{ij}\) is bounded in summed second moment by
\(Cw((F^+)^2)_{ij}\) by \(\mathbb E_x|\gamma|^2\le Cwt\).
For \(b_i^0\) divide the diagonal second moment by \(t\) and use the
fourth bound. For the weighted row sum note that
\(\sum_j F^+_{xj}|U_j|^2\le S_x+Ct\).
All these physical estimates use only the fixed coordinate and spatial
bounds, \(q\ge3/4\), and the physical fourth bound. In particular
the column estimate for \(h\) has a uniform constant.

For the error in the mean use \(h M' h\) with the physical
coefficient error matrix summed in expectation as before. Its
middle factor has absolute row and column sums at most
\(CN^8t^{1-4a}\). The row two-norm of the product is thus bounded by
\(CN^8t^{1/2-4a}\), and its maximum entry by \(CN^8t^{1-4a}\).
This controls the diagonal and the row multiplied by \(h_i\) as well.
For fixed displacements \(z-x,z'-x\) we have
\[
 \sum_x|h_{iz}|^2\|h_{z'}\|_2^2\le C,\qquad
 \sum_x|h_{iz}|^2|h_{z'j}|^2\le Ct .
\]
Multiplication by \(CN^{10}t^{1-4a}\), using
\eqref{anderson:matrix-errors}, proves the two estimates for \(e\).
These also bound its weighted row contribution since \(U\) is
bounded. One can use a factor two throughout when squaring the
sum of a principal term and an error.

For the last line of \eqref{anderson:matrix-rows} sum the bound for
\(\Sigma|b_j|^2\) against \(|h_{ij}|^2\). For \(d^0_i b^0\) the
fourth moment of \(\gamma\) is at most \(Ct\), giving the bound
\[
          Ct^{-2}\sum_x F^+_{ix}\sum_j(F^+_{xj})^3
                         \le CH/t .
\]
In \(d_i b-d_i^0 b^0\) use the difference of coefficient products
divided by \(\sqrt t\). For fixed displacements the squared sum
before this multiplier costs at most
\[
       \sum_x F^+_{iz}\sum_j F^+_{z'j} F^+_{jv} F^+_{jv'}
           \le CtH ,
\]
using the entry bound on one factor and the fourth sums on two.
Multiplication by \(CN^{14}t^{-1-4a}\) gives \(O(t^{.9})\).

Two further bounds are
\begin{equation}\label{anderson:matrix-extra}
 \|h_i b\|_2^2+\|d_i b\|_2^2\le Ct^\delta,\qquad
 \Sigma\sum_j|d_{ij}|^4\le CH^2/t .
\end{equation}
The first is deterministic for a single step. A term of \(b_j\)
has coefficient at most \(C/t\) multiplying two \(h\) entries,
so its squared contribution with \(h_i\) costs at most
\[
             Ct^{-2}\sum_j F^+_{ij}F^+_{jv}F^+_{jv'}\le CH/t .
\]
With \(d_i\) the extra factor \(h_{iz}/\sqrt t\) is bounded, and
\(h_{z'j}\) takes the place of \(h_{ij}\). The single update or
the at most \(B^4\) terms with all indices centers suffice at this
power. Every other term gains a factor \(\sqrt t\) up to powers of
\(N\). For the second bound the principal term costs at most
\[
            (C/t)\sum_x(F^+_{ix})^2\sum_j(F^+_{xj})^2\le CH^2/t.
\]
For a fixed pair of offsets the correction costs \(CN^6t^{-4a}H^2\)
by the fourth moment of \(\varepsilon_{zz'}\), bounded by its
second moment times \(C/t\). The additional \(N^8\) for sums and
fourth powers fits within the claimed bound.

\subsection{Single jumps and the weighted defect}

Put \(\epsilon=100s<\beta u\). For a surviving row \(i\), and for
the entry test a surviving \(j\) as well, we have
\begin{equation}\label{anderson:matrix-jumps}
 \begin{aligned}
 \|d_i\|_4&\le Ct^\epsilon H^{1/4},\qquad
 \|d_i U\|_2\le Ct^\epsilon\sqrt{M+t},\\
 \omega_{ij}|d_{ij}|/\sqrt t+|b_i|&\le Ct^\epsilon .
 \end{aligned}
\end{equation}
The row norms here include filled columns. In an installation term
with two centers \(|h_{iz}|/\sqrt t\le Ct^{\beta u}\) by removal
of the full ball. The other factor has fourth norm at most \(CH^{1/4}\)
and two-norm after multiplication by \(U\) at most \(C\sqrt{M+t}\),
since internal sites are tested. On a pair at distance greater than
\(12BR\) one of the two exterior distances is at least a quarter of
the pair distance, so one factor pays the weight and the other keeps
the gain. At shorter distances the weight costs \(O_B(t^{-\beta u})\)
and there are two gains. Terms with a noncenter coefficient gain
\(\sqrt t\) up to powers of \(N\), sufficient even after paying
\(Ct^{-7\beta}\) for any tested weight. For a single step use
\(\omega_{ij}\le\omega_{ix}\omega_{xj}\) and the bound
\(|\gamma|\le Ct^a\) on early steps or \(C\sqrt t\) on late steps
without reversal.

The same row norm bounds without \(t^\epsilon\) hold even on a
lost row, and the unweighted entry bounds then hold without that
gain. When computing signed means for a row or entry, freezing
therefore costs at most \(CNt^{1-2a}\) times the corresponding
maximum filled change. Indeed loss requires a reversal at one of
\(O(N)\) nearby roots. For the fourth and weighted sums these maxima
are \(CH\) and \(C(M+t^\delta)\), respectively, by the row bounds
and \eqref{anderson:matrix-extra}. For an individual weighted entry
we can additionally pay \(Ct^{-7\beta}\). In second moments freezing
can only decrease the cost.

Let \(\mathcal M_l\) now denote the running maximum of the actual \(S_i\)
over tested active rows through \(l\) slots, enlarged to at least
\(C_1t^r\) to cover the entering and exterior strip bounds. In this
subsection \(l\) counts slots, with the color fixed. Choose \(C_1\)
fixed. On a legal prestate
\[
               (F^+S)_i\le C \mathcal M_l
\]
on tested rows, since the part outside distance \(t^{-3}\) is
negligible by Lemma~\ref{anderson:ct}. The constant is uniform in
small \(w\) by the physical row sum bound.

Let \(Y_i\) be the filled change of the weighted sum, zero when \(i\)
is lost. With coordinate \(i\) omitted, on survival it is
\[
 Y_i=2\Re\langle h_i U,Z_i\rangle+\|Z_i\|_2^2,\qquad
 Z_i=d_i U+h_i b+d_i b .
\]
At the prestate after \(l\) slots we claim
\begin{equation}\label{anderson:matrix-weighted}
 \begin{aligned}
 \Sigma Y_i&\le Cw \mathcal M_l+C_w t^\delta,\qquad
     |Y_i|\le C_wt^\epsilon M,\\
 \Sigma |Y_i|^2&\le C_wt^{2\epsilon}M^2 .
 \end{aligned}
\end{equation}
Here \(C\) is independent of small \(w\).
First, \(\Sigma\|Z_i\|_2^2\le Cw \mathcal M_l+C_wt^\delta\) by
\eqref{anderson:matrix-rows}. In the linear pairing compute the
signed means before freezing. The first two terms of \(Z_i\) cost
at most
\[
 \sqrt{S_i}\bigl(Cw\sqrt{S_i+t}
       +Cw\sqrt{(F^+S)_i+Ct}+C_wt^{.3}\bigr)
\]
by the row mean and the individual defect means, using bounded
\(\|U\|_\infty\). For the \(d_i b\) term apply Cauchy--Schwarz
to \(d_i U\) and \(h_i b\) over the columns, roots and replies.
This costs at most
\[
          (Cw \mathcal M_l+C_wt^{.3})^{1/2}(C_w t^\delta)^{1/2}.
\]
Using \(2ab\le a^2+b^2\) and the preceding freezing estimate proves
the drift bound with the stated uniformity.

By \eqref{anderson:matrix-extra} and \eqref{anderson:matrix-jumps},
\(\|Z_i\|_2\le C_wt^\epsilon\sqrt M\) on survival. This proves the
jump bound and controls the contribution of the squared norm to the
variance by its maximum times its summed expectation. In the linear
pairing the two terms containing \(b\) and the error \(e_i U\)
cost at most \(C_w M(t^\delta+t^{.9})\) in summed squares. The
remaining term, using \eqref{anderson:matrix-column}, costs at most
\[
 \begin{aligned}
 C\sum_x |h_{ix}|^2
   \left|\sum_{j\ne i}\overline{h_{ij}}h_{xj}|U_j|^2\right|^2
 &\le Ct^{\delta/2+\eta}\sum_{j\ne i}|h_{ij}|^2|U_j|^4\\
 &\le Ct^{\delta/2+\eta}M .
 \end{aligned}
\]
As \(r\le\delta/2+\eta/4\) all these bounds fit the last line of
\eqref{anderson:matrix-weighted}.

Center each stopped increment by its conditional mean, dividing
\(\Sigma\) by the number \(j_l\) of remaining slots. The cumulative
conditional variance is at most \(C_w t^{2\epsilon} M^2\log(2/t)\).
At deviation \(t^r\), Lemma~\ref{anderson:freedman} gives exception
probability at most \(\exp(-t^{-\epsilon/2})\) for small \(t\),
since \(d<\epsilon/10\). Take a union over the polynomially many
tested rows. On the complementary event the filled sums bound the
actual increases and give, through each stopped prefix,
\[
 \mathcal M_n\le C_1' t^r+C_wt^\delta\log(2/t)
                       + Cw\sum_{l<n} \mathcal M_l/j_l .
\]
This also bounds each initial value plus its filled increments,
by the same right side. Iterating, or bounding
\(\prod_{l<n}(1+Cw/j_l)\) by an exponential, gives
\(C_w t^r\exp(C' w\log(2/t))\) with \(C'\) independent of small
\(w\). Choose \(C'w<d/4\). Then the weighted sums are below
\(t^{r-d/2}\) for small enough \(t\). This is the choice of \(w\)
in Section~\ref{anderson:design}.

\subsection{Entries and fourth sums}

The estimates \eqref{anderson:matrix-rows} and
\eqref{anderson:matrix-jumps} also give the entry and lag tests.
Indeed on the tested region \(\omega_{ij}\le Ct^{-7\beta}\).
Using \(r-d\ge\delta/2+\eta/8\) and
\(((F^+)^2)_{ij}\le CH\), the accumulated absolute values of
conditional means are at most \(Ct^{\delta/4-7\beta}\log(2/t)\),
and cumulative conditional variances at most
\(Ct^{\delta-14\beta}\log(2/t)\). These bounds include the freezing
cost and the factor \(1/\sqrt t\) for physical \(W\). Centered
jumps are bounded by \(Ct^\epsilon\). Apply
Lemma~\ref{anderson:freedman} to the real and imaginary parts at a
small fixed fraction of \(t^s\). Since \(\epsilon=100s\), the
failure probability per entry is at most
\(\exp(-t^{-\epsilon/2})\) for small \(t\), with the inner margins.

For a surviving row the filled fourth-sum increment is
\[
 \begin{aligned}
 Y_i^{(4)}
    &=4\Re\sum_{j\ne i} F^\circ_{ij}\overline{h_{ij}}d_{ij}+Q_i,\\
 |Q_i|&\le C\sum_{j\ne i}
               (F^\circ_{ij}|d_{ij}|^2+|d_{ij}|^4).
 \end{aligned}
\]
The remainder bound follows by expansion and \(2ab\le a^2+b^2\).
By \eqref{anderson:matrix-cubic}, \eqref{anderson:matrix-rows} and
\eqref{anderson:matrix-extra},
\[
 \Sigma|Q_i|\le C\bigl(t^kH+t^{1.3}+H^2/t\bigr)\le Ct^kH.
\]
The main term of the first sum is at most
\(C\sum_j F^+_{ij}((F^+)^2)_{ij}\).
The signed mean of the linear term before freezing costs at most
\[
       C\sqrt H\bigl(t^{1/2+\delta/4}\sqrt{M+t}+t^{.8}\bigr)
               \le CH t^{\eta/16}
\]
by the second line of \eqref{anderson:matrix-rows}. Freezing adds
at most \(CNt^{1-2a}H\). Cauchy--Schwarz gives the squared cost
of the linear term at most
\[
          CH\,\Sigma\sum_j F^\circ_{ij}|d_{ij}|^2
                         \le Ct^k H^2 .
\]
For the squared remainder use \(\max|Q_i|\le CH\) times
\(\Sigma|Q_i|\). By \eqref{anderson:matrix-jumps} and the triangle
inequality for the row four-norm the whole jump is at most
\(CHt^\epsilon\). Thus the drift through the trial is bounded by
\(CHt^k\log(2/t)\). At a small fixed fraction of \(H t^{k/4}\),
the exponent in Lemma~\ref{anderson:freedman} is bounded below by
\[
       c\min\left\{\frac{t^{-k/2}}{\log(2/t)},\,
                             t^{k/4-\epsilon}\right\}\ge t^{-k/3}
\]
for sufficiently small \(t\). This proves the required fourth-sum
estimate through the stops.

\subsection{Monitoring entries after installation}

The divisor in \eqref{anderson:tests} involves sites that may already
have lost their damping. Let \(\mathcal A\) consist of all sites
active on entry within the tested region. This contains every possible
edit. In this subsection continue to write \(G_{ij}\) for the
entries of the full inverse on these coordinates, even after a site
is installed and becomes passive. The rank identities show existence
of the next inverse from the admissible prestate, without inverting
any principal submatrix on the terminals.

Choose \(A\ge1\) bounding \(\omega_{ij}|G_{ij}|\) initially on
\(\mathcal A\). Add stops after a first violation of \(2A\) on
unweighted entries there, or \(2A\) on weighted entries while at
least one endpoint is active. Continue each weighted record through
the step when its last active endpoint departs, then freeze it.
Unweighted records continue to the end of the trial or a stop.

For every \(i\in\mathcal A\) we have at such a prestate
\begin{equation}\label{anderson:matrix-passive}
 \begin{aligned}
 t\sum_{x\ {\rm active}} |G_{ix}|^2
     &\le C\Im G_{ii}\le C_A,\\
 t\sum_{x\in\mathcal A\ {\rm active}}|G_{ix}|^4
     &\le C_A(t^{1/2}+t^{\beta/3}).
 \end{aligned}
\end{equation}
Use Ward on the full inverse, with zero damping on the terminals.
For the second bound split at distance \(t^{-1/6}\), using volume
on the near part and the squared spatial weight on the rest.
For active \(i\) the second bound improves to \(Ct^\delta\) by
the fourth sums, and
\[
       t\sum_{x\ {\rm active}} |G_{ix}|^2 |U_x|^2
            \le C(S_i+t)\le Ct^{.004}.
\]

The principal physical increment on a pair is
\(-A_x\gamma G_{ix}G_{xj}\), including on passive rows.
By \eqref{anderson:matrix-mom} and \eqref{anderson:matrix-passive}
the absolute value of its signed mean under \(\Sigma\) is
\(O_A(t^{a_*}+\sqrt t)\), and its summed second moment is
\(O_A(t^{\beta/3})\) by Cauchy--Schwarz. For a weighted record
choose an active endpoint \(j\) at the prestate. Before applying the
weight, the signed mean is bounded in modulus by
\[
 C\left(t\sum_{x\ {\rm active}}|G_{ix}|^2\right)^{1/2}
  \left(t\sum_{x\ {\rm active}}|G_{jx}|^2(|U_x|^2+t)\right)^{1/2}
            \le C_A t^{.002}.
\]
The second moment is bounded by \(C_A t^{\delta/2}\) using the
improved fourth bound at \(j\). This permits the additional factors
\(Ct^{-7\beta}\) and \(Ct^{-14\beta}\), respectively.
For the installation correction in physical inverse units multiply
\(\varepsilon_{zz'}\) in \eqref{anderson:matrix-errors} by
\(\sqrt t\,\sqrt{A_z}\sqrt{A_{z'}}\).
For fixed displacements, \(\sum_x|G_{iz}G_{z'j}|\le C_A/t\)
by \eqref{anderson:matrix-passive}, and the same holds for the
sum of squares by the entry stops. Thus both error costs are
\(O_A(t^{.4})\) even with the spatial weights and the factors
for summing over displacements.

For this calculation only, omit from the martingale records late
reversals within distance \(t^{-\chi}\) of either endpoint. The
number of such updates at a given pair through the count stop is
at most \(2B+1\), by counting their roots and allowing the crossing
update. The Neumann expansion gives
\[
 \sum_{z,z'\in Z}\omega_{zz'} |(B_Z)_{zz'}|
 \le\frac{\sum_z|(D_Z)_{zz}|}{1-2A\sum_z|(D_Z)_{zz}|}
 \le C_B(\lambda+N\sqrt t).
\]
Indeed the endpoint weight is at most the product of the weights
along any chain of indices. Each physical Green factor in the chain,
including the exterior factors, has weighted size at most \(2A\)
because it meets a pre-update active site. The same weight inequality
therefore bounds an omitted jump, weighted or unweighted, by
\(C_{A,B}(\lambda+N\sqrt t)\). Their combined contribution is less
than \(A/8\) for small disorder. The change to the summed mean costs
\(O_{A,B}(t^{1-2a-3\chi})\) by counting nearby possible roots.

On a far reversal both endpoint distances to the edit set exceed
\(t^{-\chi}/2\). Use
\[
              \omega_{ij}\le 3^\beta
                \max(\omega_{iz},\omega_{zz'},\omega_{z'j}).
\]
After paying this weight at least one exterior factor still gains
\(t^{\chi\beta}\). The retained jumps in either record are therefore
\(O_{A,B}(t^{\chi\beta})\). On an early update the bound is \(O_A(t^a)\)
and on a late single update \(O_A(\sqrt t)\), by the rank-one
formula.

Divide the summed means and second moments by the number of slots
remaining at each step. The cumulative drift is \(o(1)\) and the
cumulative conditional variance at most
\(C_{A,B} t^{\beta/3}\log(2/t)\). Lemma~\ref{anderson:freedman}
at a small fixed fraction of \(A\) for the real and imaginary
parts gives failure probability at most
\(\exp(-t^{-\chi\beta/2})\) per pair for small \(t\). Including
the omitted jumps leaves strict slack before the passive stops.
For the set \(S\) of sites edited in a prefix the inverse identity
gives
\[
               (I+G^0_{SS}D_S)^{-1}=I-G^{\rm now}_{SS}D_S .
\]
Here \(|S|\le t^{-40}\) and \(\|D_S\|\le C\), so the entry bounds
give operator norm at most \(1+2AC t^{-40}\le t^{-80}\), including
the prospective crossing step.

\subsection{Concentration on the fixed local spaces}

Compress \(J\) to the initial ports in \(Q_0\). For \(L_1\) use
the fixed minimizing extension \(\mathcal R\) of
Section~\ref{anderson:forms} from \(Q_0\) to the global potential
space. Its local squared norm charges the independent part on
\(Q_0\) and the lattice gradient on \(Q_1=4Q_0\) with coefficient
\((t_0t)^{-1}\). The extension cuts off the lattice part after
subtracting its cube mean and has bounded norm independently of
the state. Use its pullback on the entire record. In particular an
edge leaving the support of the extension contributes its diagonal
term at the inside endpoint. The zero extensions on the lost ports
have already been made in \eqref{anderson:matrix-target}.

All three estimates of \eqref{anderson:matrix-target} pass to these
fixed spaces. For example under Hilbert space identification the
squared sum for the real form at \(f\) costs at most
\(\|\mathcal R\|^2\Sigma\|L_1\mathcal R f\|_{\mathcal E^*}^2\).
The two squared bounds for \(J\) give the estimate for its Hermitian
dilation. For \(J\), diagonal multipliers of bounded norm on both
sides, fixed by the prestate and common to all possible next roots,
preserve these estimates up to constant factors.

In a slot with \(j\) choices left the conditional means have norm at
most \(Ct^{a_*}/j\). After centering the jumps have norm at most
\(Ct^s\), and the conditional second moment is bounded above by
\((Ct^s/j)I\). Indeed centering a Hermitian matrix subtracts the
square of its conditional mean from that moment. Set increments
to zero after the joint stop. The total predictable drift is at most
\(Ct^{a_*}\log(2/t)\). With \(x=t^{a_*/2}/8\),
Lemma~\ref{anderson:freedman} bounds the exceptional probability
for either centered record by
\[
 Ct^{-40}\exp\left(-\frac{c x^2}{t^s\log(2/t)+xt^s}\right),
\]
since the fixed spaces have dimensions at most \(Ct^{-40}\).
The drift is smaller than \(x\) for sufficiently small disorder.

Finally the number of tested rows, pairs and passive probes is
polynomial in \(1/t\), independent of the torus volume. Summing
the preceding bounds costs at most \(\exp(-t^{-k/10})\), by
\eqref{anderson:params}. The passive estimates exclude a first
passive stop on the complementary event. All other estimates include
the step causing any first global stop, with the stated convention
for count alarms. This proves Proposition~\ref{anderson:matrix-result}.

\section{Continuation through the first possible failure}\label{anderson:sweep}

For an entering global state satisfying \eqref{anderson:stage}, we
prove the following deterministic implication. Through any prefix
admitted by the local tests, the exact prestate bounds of
Section~\ref{anderson:matrix} continue to hold with room, except that
the passive probes are internal to the one trial. A complete sweep
followed by the first reset gives the stage bounds with extra slack
for a possible clearing. In the probability calculation the same
implication with the inner tests excludes a first global failure
before the numerical or count stops.

\subsection{Comparison for a prescribed discrete history}

On each common interval of the stored tile data, the entering active
inverse on the padded cut is a matrix of rational functions of $E$.
The degrees of numerators and denominators are at most the cut volume
$n\le t^{-40}$, and the entries are bounded by $C/t$ by
Lemma~\ref{anderson:ct}. Split the interval at the real and imaginary
level equations with mesh $t^{6000}/(4n)$ for each such entry, ignoring
identically satisfied equations. As in the stored reset this gives
polynomially many subintervals. On each of them the entering matrix
oscillates by at most $t^{6000}$ in norm. The cuts precede any new
answers. Compare the stored calculation at an interior representative
to the exact calculation at an arbitrary energy of the subinterval,
with the same discrete prefix, replies and labels.

By \eqref{anderson:cutcompare}, the two entering active inverses
$G^0,\widehat G^0$ restricted to $Q_1$ with an additional $2t^{-4}$
margin differ in norm by at most $t^{4900}$. Indeed each row at the
actual energy costs $O(t^{4998})$, and there are at most $t^{-40}$
rows. At a conversion the error in $r_i$ is unchanged. At an ordinary
update the derivative of $r/(1-\Delta r)$ is bounded and auxiliary
increments use the same scale. Each site surviving an accepted sweep
is converted at most once and updated at most once. Its stored error
through the sweep is $O(t^{5000})$. The total physical change $D_S$ on
the set $S$ of edited sites in the prefix differs between the two
calculations by $O(t^{5000})$, also for sites installed at their true
values.

Restricted to the initially active indices the current inverse, including
now passive coordinates, is
\begin{equation}\label{anderson:woodbury}
       G^0-G^0_{*,S}D_S(I+G^0_{S,S}D_S)^{-1}G^0_{S,*}.
\end{equation}
This identity follows by multiplication in the full space since the
edited sites were active on entry. If either inverse factor in
\eqref{anderson:woodbury} has norm at most $t^{-100}$, the other has
norm at most $2t^{-100}$ by the inverse difference identity and a
geometric series. A bound $t^{-80}$ gives $2t^{-80}$ in the same way.
The factors then differ by at most $Ct^{4690}$, and the current
restrictions agree within $t^{4500}$ using $\|G^0\|\le C/t$. There
is only one comparison per prefix, so the loss from this inverse
estimate does not grow with the number of updates. In the direction
from an exact trial the identity
\[
             (I+G^0_{S,S}D_S)^{-1}=I-G^{\rm now}_{S,S}D_S
\]
explains the passive bound in Proposition~\ref{anderson:matrix-result}.

For active rows, contributions at distances \(>t^{-3}\) to the row sums are
negligible in either inverse by Lemma~\ref{anderson:ct}. To compare a filled
fourth-sum update, use the rank expansion in Section~\ref{anderson:matrix}
at the preceding prestate, when both indices were active. The edited
block of the step has diameter \(O_B(t^{-u})\). For a pair at distance
\(D>t^{-3}\), at least one of the two exterior factors in each rank
term spans distance at least \(D/3\). Its exponential decay gives a
summable negligible tail even for a column lost at this step.
The small physical Woodbury inverse has bounded absolute row sums
since the number of large terms is bounded and all other entries have
a power gain. For \(J,L_1\), only the step's deleted block at the
preceding prestate is inverted. For $D$ its diagonal is bounded below by a
positive constant
depending on $w$ by \eqref{anderson:ward}, since the loop costs
$O(t)$. For $I-K$ the diagonal is $1+O(t)$. In both cases the
absolute off-diagonal row sum is $O_{B,w}(t^{1-3u})$. This follows from
\(O_B(t^{-3u})\) removed ports and the entry cap. The isolated cut
calculation has the same bounds by comparison. The incident weights in the
relevant diagonals use the larger cube and negligible tails. A conservative
comparison error for all cumulative scalar and operator tests is
\(t^{1000}\). Forming weights from entries uses at most four factors bounded
by
$Ct^{-1}$. A diagonal sum costs at most $t^{-40}$. Schur differences
use two outside blocks and at most two pivot inverses with bounded
row sums. The filled increments use one small physical inverse and two
outside columns, with the same bounds on summation indices. Even allowing
\(t^{-40}\) at each matrix product and \(t^{-40}\) from entrywise to
operator bounds, one step loses fewer than 1000 powers. The \(O(t^{-20})\)
slots, normalizations \(\le t^{-10}\), spatial weights \(\le
Ct^{-10\beta}\), and quotient-form norm conversion lose fewer than 200
further powers. For the latter choose the representative of a unit local
potential with zero mean of its lattice part and use cube Poincar\'e on side
\(O(t^{-6})\), giving squared Euclidean norm at most \(Ct^{-12}\).

In consequence the inner bounds from the exact representative trial
imply the local tests in \eqref{anderson:tests}. Conversely an accepted
local prefix implies the outer bounds on the shadow at every admissible
energy of the subinterval. In the latter direction one has in fact
$S_i\le .6t^{r-d}$ on tested rows. Count alarms use only discrete labels.
These implications require the prestate bounds up to the slot preceding
the comparison and no assumption of global admissibility after it.

\subsection{Summing over a sweep}

Order accepted tiles serially within a color, in any order, and include
a prospective output of the current tile. Suppose all earlier slots had
the required prestate. On the exact history use the outer bounds on
the additive records and the divisor through this output and the
transferred bound $S_i\le .6t^{r-d}$ for the tested rows. These
bounds also cover an exact trial satisfying the inner tests.
Discard reverted numerical changes.

All ordinary edits are within \(C_Bt^{-u}\) of a tile and satisfy the bounds
in Section~\ref{anderson:geometry}. For a surviving entry outside its
\(t^{-5}\) enlargement the change is negligible by
\eqref{anderson:cutcompare}, with exponential tail in the distance to that
enlargement. For the off-diagonal spatial weight one can also use separate
inverse decay at pair distances \(>t^{-3}\). A remote row has negligible
changes to its discrepancy, fourth and weighted sums. Indeed split columns
at distance \(t^{-3}\) from the row, use negligible changes to both
endpoints and their defects on the near part, and exponential pair tails on
the far part. Lost columns are far from such a row. At a prospective
crossing only polynomial bounds at the new state are needed for these tails.
These follow from active damping and the coordinate formulas. The same
reasoning controls remote matrix records. For the Schur corrections use
prestate tails from all distant endpoints to the removed block, with bounded
block inverse and polynomially many entries in that block. Each correction
between two endpoints decays in the sum of their distances to the edited
block. Edge truncations of \(L_1\) always retain the diagonal terms of the
retained edges. Thus Section~\ref{anderson:tails} bounds all cumulative
discarded errors in the global norms, even over arbitrarily many tiles.
Multiplication of each cumulative \(J\) by a pair of bounded diagonal
operators does not affect the discarded Euclidean tails.

A fixed row or pair meets only boundedly many tile enlargements.
Sum the absolute values of the net changes within such tiles, measured
in their individual choices of phases. Any later conversions multiply
a surviving pair by factors of modulus $1+O(t^{5000})$, at most once
per endpoint. For $U_i$ include also an additive $O(t)$ at its sole
conversion. Since $U_i$ started at zero, this gives
\begin{equation}\label{anderson:global-rows}
 \begin{aligned}
   \max_i |U_i|&\le C t^s,& H_i&\le .75H+C H t^{k/4},\\
   (1+\operatorname{dist}(i,j))^\beta|W_{ij}|
        &\le C_{\rm in}+Ct^s && (i\ne j)
 \end{aligned}
\end{equation}
where $C_{\rm in}$ is the entering spatial constant. Lost columns only
decrease the fourth sum relative to the filled upper estimate.

Each row lies in the tested region of at most one tile of the
current color. At entry to such a tile \(S_i\le t^r\) up to negligible tails
since all previous same-color changes were remote. The same is true during
that tile on the outer strip of thickness \(t^{-3}\) adjacent to the tested
region. Preconversion contributes \(O(t)\), including the case of many
columns converting at once by the bounded row sum and the uniform defect
conversion error. On tested rows \(S_i\le .6t^{r-d}\) is strictly below the
stop \(4t^{r-d}\). At color end every row satisfies \(S_i\le t^{r-d}\) with
fixed slack. For an exact representative trial using the inner bound
\(t^{r-d/2}\) the same proof applies. Initially \(S_i=0\). At sweep end
\begin{equation}\label{anderson:weighted-end}
                     \max_i S_i\le t^{\delta/2+\eta/8}.
\end{equation}
Indeed $N_c d<\eta/100$ by construction.

For the complex record, multiply each tile sum on both sides by the
inverse of the conversion factors through the start of its random
updates. No further conversions occur within those steps. The bounded
diagonal multipliers commute with compression to the fixed test cubes.
For any two unit vectors, sum the localized bilinear estimates by
Cauchy--Schwarz over the restrictions to the cubes $Q_0$. Their bounded
overlap gives total norm $O(t^{a_*/2})$.

For the real record, restrict a global test potential to each $Q_0$ and
use the fixed extensions of Section~\ref{anderson:forms}. On edges
internal to the cube this agrees with the original potential up to a
single constant. On the remaining edges the change record is negligible
since at least one endpoint is remote from the edits. For the original
potential this follows from \eqref{anderson:translation} and
Section~\ref{anderson:tails}, and for the extensions from their bounded
norms and the same estimates in each cube. The sum of squared local
norms is bounded by a constant times the global squared norm by bounded
overlap of the $Q_1$. Thus the total form error is
$O(t^{a_*/2})\mathcal E_b$. No volume factor enters either estimate.

Apply \eqref{anderson:phase-schur} and \eqref{anderson:prefix-sharp}.
They give the shifted bound with $\rho_1=.95$ at intermediate times
and both inverse comparisons with room. By \eqref{anderson:global-rows}
the fourth bound remains below $.80H$, and $|U_i|\le t^{a_*}$.
The geometric estimate holds by Lemma~\ref{anderson:metric}. Hence the
three-step estimate \eqref{anderson:cubic} is available at this new
prestate. The exterior strip for $S_i$ at each new tile still satisfies
the starting bound since earlier edits of this color are remote. The
disjoint $O(t)$ conversion corrections in the real and complex forms
are already included in Section~\ref{anderson:forms}.

\subsection{Two implications at a possible crossing}

For the exact trial stopped at the first violation, include that update
in Proposition~\ref{anderson:matrix-result}. If its inner estimates hold
through the crossing, the preceding deterministic argument precludes
the violation of any global prestate bound. The passive entry estimates
are needed only for the comparison within that trial.

Suppose the first stored numerical rejection at the representative
occurs in slot \(l\) before a count alarm. An earlier global crossing
is excluded by the accepted prefix. Inner bounds through \(l\) would
force acceptance in that slot. Thus
\[
 \tau_{\rm num}\le l\le\tau_{\rm glob},\qquad
                         \tau_{\rm num}<\tau_{\rm count}.
\]
Proposition~\ref{anderson:matrix-result} covers the case of equality
at the global stop. The conditional probability of a numerical
rejection before a count alarm is therefore at most
$\exp(-t^{-k/10})$ whenever the entering local data have a legal
extension with the required unused replies. The comparison uses this
extension at the representative only.

Conversely, given an admitted local path, start at its actual global
prestate at any admissible energy on its interval. The comparison through
each slot yields the outer estimates, and the deterministic argument
precludes a first violation. Thus the accepted local decisions can be
used throughout the interval. This includes the auxiliary retry. For
existence of a successful retry take the restored state at the
representative with the new pending labels and conversions. A
hypothetical trial with independent auxiliary signs and a fresh
permutation has no count alarms and probability strictly less than one
of numerical failure. The finite enumeration therefore succeeds.
This argument uses no randomness from the failed physical queries.

\subsection{Preliminary reset}

At the endpoint set $t'=qt$. The physical $S_i$ rescale by $q$ and
$H_i$ by $q^2$. Consequently
\[
 \begin{gathered}
 H_i/(t')^{1+\delta}\le .75 q^{1-\delta}+o(1),\\
 S_i\le C(t')^{\delta/2+\eta/8},\qquad |U_i|\le C(t')^s .
 \end{gathered}
\]
The shifted norm has fixed slack by Section~\ref{anderson:phase} and
the sharp diagonal coefficient is at most
$1+qt^k+O_w(t^{a_*/2})$ by \eqref{anderson:reserves}. Apply
Lemma~\ref{anderson:reset-result} at $t'$ with
$\alpha=s/2$, $\gamma=\delta/4+\eta/16$. The maximum displacement is
$O_w(t^{s/2}\log(2/t))$, the relative form changes and the norm change
in $K$ are $o_w(t^{a_*/2})$, and the normalized fourth-root change is
$o(1)$. The spatial losses are summable since $\gamma>3\beta$.
There remains fixed slack below the fourth and shifted bounds and at
least half the slack $(q^k-q)t^k$ in the sharp coefficient. The stored
pre-reset error $O_w((t')^{5000})$ is reduced to $(t')^{5000}$.
This restores \eqref{anderson:stage} before clearing.

\section{Clearing one pending component}\label{anderson:heat}

We describe a trial that installs a small component of pending sites,
called the core. Installing it immediately could produce a large change
on a surviving row. We first use the inverse to choose exterior sites
where the core columns are concentrated. We will control this
concentration by an expected decrease of a function of the row scores.
We call one such exterior query and installation a heat. The proof
controls the number of heats as well as the change of the inverse.
All choices must work on an interval of energies, even near real parts
of eigenvalues of the matrix with the core installed.

\subsection{Local hypotheses and conclusion}

Use the exponents of \eqref{anderson:params} and write
\[
 H=t^{1+\delta},\quad \ell=t^{1+e},\quad
 N=\lfloor t^{-1-e_h}\rfloor,\quad r_*=t^{-\nu}.
\]
Here \(0<t\le\lambda^2\), \(t_f=t_m\le t^2\), and the reversal cap is
\(B\) from Section~\ref{anderson:design}. The estimates hold for
sufficiently small \(\lambda\) and \(t\), uniformly in \(t_f\).
In this section \(d(i,j)=\operatorname{dist}(i,j)\).

Take a cut of \(n\le t^{-30}\) sites of the torus with its internal
edges, diameter at most \(t^{-10}\) and \(L>t^{-10}\). No cut edge
touches a terminal. Assume the bound \eqref{anderson:metric-bound} on
the terminal metric \(d_T\), in the form
\(d_T(i,j)\ge d(i,j)/2-Ct^{-1.03}\). A disconnected pair can have
infinite \(d_T\). The nonempty core \(\mathcal C\) consists of at most
\(r_*\) initially active sites. The cut contains its entire
\(2t^{-4}\)-neighborhood. Write \(A_0\) for the initial active set,
\(R_0=A_0\setminus\mathcal C\) for the initial exterior actives and
\(K=\{i\in A_0:d(i,\mathcal C)\le 2t^{-4}\}\).

In this section \(G\) denotes the \emph{full cut inverse}, including
terminal rows and columns, and \(h\) is in physical units,
\[
 H_y=-\operatorname{Adj}+\operatorname{diag}y,\qquad
 G=(H_y-E)^{-1},\qquad h=\sqrt t\,G .
\]
On the input interval \(J_0\subset I\) all initial data except \(E\)
are constant. The entries \(y_i\) are bounded, real at terminals,
with \(-\Im y_i=t d_i\), \(d_i\asymp1\) at actives. A superscript
\(0\) denotes the initial matrix. Suppose for fixed \(A_\circ\ge1\)
that
\begin{equation}\label{anderson:heat-entry}
 \begin{aligned}
  (1+d(i,j))^\beta|G^0_{ij}|&\le A_\circ &&(i,j\in K),\\
  \|h^0_{i,A_0}\|_4&\le A_\circ H^{1/4} &&(i\in K).
 \end{aligned}
\end{equation}
At each \(x\in K\setminus\mathcal C\) assume the coupled formula of
\eqref{anderson:coordinates}, using the stored parameters, denoted
here by \(r_x\). Thus
\[
 \begin{gathered}
 y_x=a_x-tr_x,\quad a_x\in\mathbb R,\quad a_x^2+t=\lambda^2,\quad
 |r_x|\lesssim1,\quad \Im r_x=d_x,\\
 A_x=1+2a_xr_x-tr_x^2,\qquad |A_xG^0_{xx}-r_x|\le t .
 \end{gathered}
\]
It suffices that the entry bounds hold off a finite set in \(J_0\).

Read the bounded real final values on the core at entry, reusing any
earlier answers. We require no distributional estimate on these values.
On each prescribed execution we require the following conditional law
at \emph{every} exterior query, including one whose reply causes a stop.
If \(x\in K\setminus\mathcal C\) is the selected site and
\(a_x+\Delta_x\) its final value, then
\begin{equation}\label{anderson:heat-law}
   (a_x+\Delta_x)^2+t_f=\lambda^2,\qquad
                   \mathbb E_x\Delta_x=0 .
\end{equation}
Here \(\mathbb E_x\) conditions on the input transcript, including the
core values, and the replies along the single execution up to the
choice of \(x\). We specify the execution below. The same final values
are used at every energy. Section~\ref{anderson:replay} verifies this
law when the trial is reached.

A block consists of one primary heat and its queue of extra heats.
At a block boundary define \(G^{\rm fr}\) on \(R_0\times R_0\) as
follows. For a pair with either site already heated, use its value
just before the first block heating either endpoint. For a surviving
pair use its current value. All these inverses are evaluated at the
energy in question. Put
\(\Delta G=G^{\rm fr}-G^0_{R_0R_0}\),
\(\Delta h=\sqrt t\,\Delta G\).

\begin{proposition}\label{anderson:heat-result}
The trial below partitions \(J_0\), apart from finitely many endpoints,
into at most \(\exp(C(1+\log(1/t))^2)\) intervals of fixed queries,
replies and outcome. Failure leaves the numerical input unchanged and
retains the replies. Spatial failure has priority and requires, at a
late clock, more than \(B\) exterior sign reversals in a ball of radius
\(10t^{-\chi}\). Conditional on the input transcript including the
core replies, the probability of numerical failure somewhere in
\(J_0\) is at most \(\exp(-t^{-10^{-12}})\).

On success fewer than \(N\) exterior sites, all within distance
\(t^{-4}\) of \(\mathcal C\), are installed at their true values,
followed by the whole core. The following bounds hold on the entire
successful interval. At every prefix before installing the core,
\((1+d(i,j))^\beta|G_{ij}|\lesssim1\) for \(i,j\in K\), including
newly terminal indices. At every block boundary,
\begin{equation}\label{anderson:heat-before}
 \begin{aligned}
 \max_{i,j}(1+d(i,j))^\beta|\Delta G_{ij}|&\lesssim t^{s/2},\\
 \max_i\big(\|\Delta h_{i:}\|_2+
            H^{-1/4}\|\Delta h_{i:}\|_4\big)&\lesssim t^{s/2},\\
 \|\Delta h\|_{\rm HS}^2&\lesssim t^{-1-.5\delta},\\
 \operatorname{diag}(\Delta G)&=a'+b',\\
 \|a'\|_2^2&\lesssim t^{-1+.58\delta},\qquad
 \|b'\|_\infty\lesssim t^{.31\delta}.
 \end{aligned}
\end{equation}
Write \(D G\) for the separate change on surviving active pairs when
installing the core. Then
\begin{equation}\label{anderson:heat-complete}
 \begin{aligned}
 \max_{i,j}|D G_{ij}|&\lesssim\ell/t,\qquad
 \max_i t\sum_j|D G_{ij}|^2\lesssim\ell/t,\\
 t\|D G\|_{\rm HS}^2&\lesssim |\mathcal C|/t,\qquad
 \sum_i|D G_{ii}|^2\lesssim|\mathcal C|\ell/t^2,\\
 \max_i\sum_j|\sqrt t\,D G_{ij}|^4&\lesssim\ell^3/t^2 .
 \end{aligned}
\end{equation}
Both changes with an exterior endpoint outside \(K\) are negligible.
We require no bound on the terminal block after core installation.
\end{proposition}

\subsection{Resolvents, scores and the spatial rule}

We first establish the deterministic estimates used to construct the
trial. Up to \(N+|\mathcal C|\) new terminal sites can reduce a shortest
path length by at most \(2(N+|\mathcal C|)\), by testing an updated
simple shortest path in the old metric. This preserves the assumed
metric inequality with a changed constant, independently of the
locations. For the next estimates assume that none of the new
terminals touches the cut. We verify this successively below.

We need two full inverse bounds, even for a matrix with a nearly
singular terminal block. Uniformly for real \(E\),
\begin{equation}\label{anderson:heat-full}
 \|G\|\le\exp(t^{-1.06}),\qquad
 \|G\|\le\frac{2n}{\operatorname{dist}(E,\operatorname{spec}H_y)}.
\end{equation}
Fix a uniform bound \(Y_*\) for the moduli of the initial and installed
diagonals. Since \(\|H_y\|\le 6+Y_*\), for \(|E|>2(6+Y_*)\) the
geometric series gives \(\|G\|\le 2/|E|\). For the first estimate
it remains to consider \(|E|\le 2(6+Y_*)\). Write \((H_y-E)f=g\)
and denote the current active set by \(A\). Then
\(ct\|f_A\|_2^2\le\|f\|_2\|g\|_2\) by imaginary parts.
For a terminal \(x\) use the equation at \(x+e_1\), which is in the
cut. It bounds \(|f_x|\) by \(\|g\|_2+C\max_y |f_y|\) with successors
\(x+e_1,x+2e_1,x+e_1\pm e_j\) for \(j=2,3\), omitting absent sites.
Each terminal successor has zero distance from the preceding terminal,
including the two-edge moves. A terminal chain of length
\(\lceil C' t^{-1.03}\rceil\) would violate the metric bound for
large fixed \(C'\), since the first coordinate advances by one or
two and cannot wrap around this early. Hence
\[
  \|f\|_2\le\sqrt n\exp(C''t^{-1.03})
                     (\|g\|_2+\|f_A\|_2).
\]
This proves invertibility and, substituting the imaginary-part bound
and absorbing half of \(\|f\|_2\), the first estimate in
\eqref{anderson:heat-full}.

For any real \(E\) use the following local matrices, with \(W\) diagonal on \(A\)
and a subscript on \(W\) denoting a principal block,
\[
 \mathscr D=-\Im H_y,\quad W=\sqrt{\mathscr D_{AA}},\quad F=G_{:A}W,\quad
 S=I+2iWG_{AA}W .
\]
The inverse difference identity and symmetry give
\begin{equation}\label{anderson:heat-ward}
 \begin{gathered}
 V=\Im G=G^*\mathscr D G=G\mathscr D G^*=FF^*\succeq0,\quad S^*S=I,\\
 G^{\mathsf T}=G,\quad \|F\|\le\sqrt{\|G\|},\quad
 \|G_{AA}\|\lesssim t^{-1}.
 \end{gathered}
\end{equation}
Indeed \(T=WG_{AA}W\) has \(\Im T=T^*T\), so multiplication gives
\((I+2iT)^*(I+2iT)=I\). For the last estimate use \(\|T\|\le1\)
by unitarity.
Expanding real and imaginary parts under the trace gives
\[
 \|G\|_{\rm HS}^2=\Re\operatorname{tr}(G^2)+2\operatorname{tr}(V^2)
 \le |\operatorname{tr}(G^2)|+2|\operatorname{tr}G|^2 .
\]
Expressing both traces using eigenvalues counted with multiplicity
gives the second estimate of \eqref{anderson:heat-full}.

Before completing the core write \(A=\mathcal C\sqcup R\). At every
step, including after an extra heat, recompute
\begin{equation}\label{anderson:heat-score}
 \begin{aligned}
 X&=S_{R\mathcal C},\quad P=G_{:\mathcal C}W_{\mathcal C},\quad
 M=X^*X+bI+\alpha P^*P,\\
 m_i&=\|(XM^{-1/2})_{i:}\|_2^2
    =\sup_{z\ne0}\frac{|(Xz)_i|^2}
         {\|Xz\|_2^2+b\|z\|_2^2+\alpha\|Pz\|_2^2}
                 \qquad(i\in R).
 \end{aligned}
\end{equation}
The parameters are \(b\ge0\), \(\alpha=\rho\tau>0\) with \(\rho,\tau\)
specified below. The full column matrix \(P\) is injective, so \(M\)
is positive definite. We call \(m_i\) the score of \(i\).

The active estimate of Lemma~\ref{anderson:ct} gives
\begin{equation}\label{anderson:heat-tail}
 |G_{ij}|\lesssim t^{-1}\exp(-ctd_T(i,j))\qquad(i,j\in A).
\end{equation}
Indeed exponential conjugation with weight \(\exp(ctd_T(i,\cdot))\)
changes only the active-active matrix by a perturbation of norm
\(O(ct)\), absorbed by \eqref{anderson:heat-ward} for small \(c\).
Work within each connected component. For \(f=Pz\) let \(\psi\) be
zero at terminal distance at most one from \(\mathcal C\), one elsewhere.
Then \(\psi f=G[H_y,\psi]f\). Both endpoints of a varying edge are
in \(R\) at terminal distance at most two. The right hand forcing
\([H_y,\psi]f\) has norm at most \(C\|f_R\|_2\), also after conjugating
by \(\exp(ctd_T(\mathcal C,\cdot))\). The same active inverse bound
therefore gives
\[
 |f_i|\lesssim t^{-1}\exp(-ctd_T(i,\mathcal C))\|f_R\|_2
   \qquad(i\in R,\ d_T(i,\mathcal C)>2).
\]
Components disjoint from the core have \(f=0\). Since \(Xz=2iW_R f_R\),
the scores are negligible beyond distance \(t^{-4}/2\) from the core,
even if \(X\) has arbitrarily small nonzero singular values.

Whenever the maximum score is at least \(2\ell\), heat a maximizing
site, with fixed tie breaking. This is a primary heat. A heat replaces
the diagonal by the queried real value, making the site terminal.
At a late clock, each answer reversing the current sign puts all
remaining exterior actives within \(\lceil t^{-u}\rceil\) of that site
on a queue. Drain the queue in fixed order, skipping duplicates, and
apply the same reversal rule to these extra heats before any new
primary or parameter change. There are no extras at early clocks.
Stop at the first excess of \(B\) late reversals in any ball of
radius \(10t^{-\chi}\), counting this execution alone.
Before or at this stop every reached site in a block is within
\((B+1)\lceil t^{-u}\rceil\) of its primary. Indeed the first \(B+1\)
reversals in the block would already be in a single test ball.
The primary is within \(t^{-4}/2\) by the score estimate at its
prestate. All contacts are thus within \(t^{-4}\), away from the cut.
This inductively validates the geometry and full inverse bounds above,
including at a prospective stop and on installing the core.

\subsection{Numerical tests}

Read the following tests jointly, with a violation ending the trial on
the current interval. On simultaneous spatial and numerical failures
take the spatial outcome. At each query use the prospective updated
matrix for the tests, before any rollback. Stop numerically upon
reaching \(N\) heats. At late clocks impose the following additional
upper limits throughout the execution,
\[
 \begin{array}{c|ccc}
 &\text{reversals}&\text{extra heats}&\text{extra reversals}\\ \hline
 \noalign{\vskip 3pt}
 \text{limit}&t^{-.004}&t^{-.005}&t^{-10^{-9}} .
 \end{array}
\]
For each \(i\in K\) record \(h_{iK}\), freezing the column of each
pivot just before its own heat, while the other columns remain live.
Continue even after \(i\) itself is heated. With this vector denoted
by \(f_i^{\rm fr}\), the passive tests are
\begin{equation}\label{anderson:heat-passive}
 \max_{i,j\in K}(1+d(i,j))^\beta|G_{ij}|\le 2A_\circ,\qquad
 \max_{i\in K}\|f_i^{\rm fr}\|_4\le 2A_\circ H^{1/4}.
\end{equation}
The first test uses live entries, including pairs of heated sites.
At each completed block test the inequalities of
\eqref{anderson:heat-before} separately with prefactor one, imposing
the two row inequalities individually. For the diagonal decomposition,
project each complex entry to the closed disk of radius \(t^{.31\delta}\)
to obtain \(b'\), then test the residual \(a'\).
Before each primary, stop without querying if including it would
violate
\begin{equation}\label{anderson:heat-budget}
 \sum_{x\ {\rm primary}}|U_x|^2\le t^{-1+.26\delta},
       \qquad U_x=A_xG_{xx}-r_x .
\end{equation}
Each summand is evaluated at its actual pre-query energy and retained.
Finally require all scores to be at most \(4\ell\) at block boundaries
and \(8\ell\) inside a block. Retest physical and score bounds after
changing the representative energy, using the fixed history of queries
and recomputing frozen entries at their specified prefixes. There are
no representative changes within blocks.

\subsection{Subdivisions and motion of a fixed history}

First divide \(J_0\) into bands
\[
 d_0\le\min(1,\operatorname{dist}(E,\operatorname{spec}H_{y^0}))
                                                   \le 2d_0
\]
with dyadic \(d_0\le1/2\), discarding or assigning tied endpoints.
The first bound of \eqref{anderson:heat-full} bounds the reciprocal
of the spectral distance by \(\exp(t^{-1.06})\), so only polynomially
many bands occur. Except for the top band each is contained in a union
of \(n\) intervals of length \(4d_0\) and has \(O(n)\) endpoints,
by intersecting spectral disks with the real line. The top band has
bounded length and \(O(n)\) endpoints. Split the components further
into intervals of length at most \(\rho=t^{6000}d_0\), with only
polynomially many resulting initial intervals in total. Keep \(\rho\)
fixed on all descendants.

On one such interval write \(\operatorname{osc}\) for the largest
operator norm of a difference at two energies, taking a supremum.
By \eqref{anderson:heat-full} and \eqref{anderson:heat-ward},
\[
 \rho\|G^0\|\le t^{5900},\qquad
 \operatorname{osc} G^0_{A_0 A_0}\le t^{5800}.
\]
For the second bound apply the resolvent identity with the two
outer active restrictions, each of norm at most
\(C(\|G^0\|/t)^{1/2}\) at its own energy by \eqref{anderson:heat-ward}.

Fix a list of heats through an accepted prefix or its prospective
next step. With \(T\subset K\) the heated sites and \(V_T\) their
diagonal change, at the energy of the test
\[
 \|(I+G^0_{TT}V_T)^{-1}\|=\|I-G_{TT}V_T\|\le t^{-40}.
\]
Indeed \eqref{anderson:heat-passive} bounds every entry in \(G_{TT}\)
at an accepted state. One more exterior edit of size \(O(\lambda)\)
preserves bounded entries up to a fixed factor by the rank-one inverse
formula, since \(G_{xx}\) is bounded and \(\lambda\) is small.
The oscillation bound on \(G^0_{TT}\) extends the displayed inverse
bound with factor two to the initial interval by Neumann inversion.
For this fixed list,
\[
 G=G^0-G^0_{:T}V_T(I+G^0_{TT}V_T)^{-1}G^0_{T:}.
\]
Both outer factors have norm at most \(C(\|G^0\|/t)^{1/2}\) and their
initial active compressions have norm at most \(C/t\). The middle
inverse oscillates by at most \(4t^{-80}\|V_T\|t^{5800}\).
It follows throughout the initial interval that
\begin{equation}\label{anderson:heat-move}
    \rho\|G\|\le t^{5500},\qquad
    \operatorname{osc}G_{A_0 A_0}\le t^{5500}.
\end{equation}
This applies separately to every reached prefix, since the argument
starts at the representative of that prefix. Thus moving a fixed
history within its initial interval costs at most \(t^{5000}\) in
each tested physical record. Indeed the entries, including frozen
entries at their original prefixes, change by at most \(t^{5500}\).
The norms, factors \(H^{-1/4}\), distance weights, at most \(t^{-30}\)
sites and at most \(t^{-2}\) edits leave this margin. A diagonal
decomposition may put the transfer error into its bounded component.

For a change of energy by \(w'\), prime the new matrices, keeping the
edits and parameters fixed. The resolvent identity gives
\[
 \begin{aligned}
 \|(X'-X)z\|_2&\le 2|w'|\sqrt{\|G'\|}\,\|Pz\|_2,\\
 \|(P'-P)z\|_2&\le |w'|\|G'\|\|Pz\|_2 .
 \end{aligned}
\]
For example, in the first inequality \(W_R G'_{R:}\) has norm at most
\(\sqrt{\|G'\|}\) by symmetry and \eqref{anderson:heat-ward}.
If \(|w'|\le\rho\) and \(|w'|\le t^{-40}\rho\sqrt\tau\), then by
\eqref{anderson:heat-move} and \(\alpha=\rho\tau\) these changes in
\(Xz,\sqrt\alpha Pz\) are at most \(t^{2600}\|M^{1/2}z\|_2\).
The denominator in \eqref{anderson:heat-score} is the squared norm
of the stacked vector \((Xz,\sqrt b\,z,\sqrt\alpha Pz)\).
Normalizing this vector at each energy and taking suprema proves
\begin{equation}\label{anderson:heat-score-move}
                       |m'_i-m_i|\le t^{2500}.
\end{equation}

\subsection{Parameter schedule and completion}

Use \(\tau_0=1\), \(\tau_1=t^{64}\) and \(\tau_{j+1}=\tau_j^2\)
for \(j\ge1\). A level \(j\) interval has length at most \(\rho\tau_j\).
Choose its representative by a deterministic measurable rule as in
Section~\ref{anderson:replay}, avoiding excluded energies. On the
initial interval at level zero start with \(\tau=1\), \(b=t^{-10}\),
so \(m_i\le t^{10}\) by unitarity. Decrease \(b\) continuously to
zero at fixed \(\tau\). Then, at every level \(j\), decrease \(\tau\)
from \(\tau_j\) to \(\tau_{j+1}\) with \(b=0\). Throughout a decrease
and at both endpoints process blocks while the maximum score is at
least \(2\ell\), pausing the parameter change to do so. Treat the
empty maximum as zero. At fixed matrix each score is a continuous
nondecreasing rational function along the direction of decrease,
by the inverse formula in \eqref{anderson:heat-score}. The first
threshold or endpoint is thus measurable. The cap \(N\) prevents
infinitely many interruptions.

At the end of a level on which no failure has occurred, all scores
are less than \(2\ell\) at its representative. Since
\(\tau_j/\sqrt{\tau_{j+1}}\le t^{-32}\), they are at most
\(2\ell+t^{2500}\) throughout this level interval by
\eqref{anderson:heat-score-move}. Use the same list of edits everywhere
in that interval, without reselecting earlier pivots. At failure end
the whole current interval, keeping its contacts pending.

Put \(\alpha=\rho\tau_{j+1}\). Let \(G^\sharp\) be the inverse after
installing all the known core values, with the other data fixed.
We show that the trial can finish wherever
\begin{equation}\label{anderson:heat-finish}
       \alpha\max(\|G\|,\|G^\sharp\|)\le t^{10}.
\end{equation}
Temporarily use \(D G\) for the full difference \(G^\sharp-G\).
For the diagonal change \(V_{\mathcal C}\) on the core put
\[
 T_0=-W_{\mathcal C}^{-1}(I+V_{\mathcal C}G_{\mathcal C\mathcal C})^{-1}
                     V_{\mathcal C}W_{\mathcal C}^{-1}.
\]
The inverse exists since both physical matrices are invertible.
By the finite rank inverse identity,
\[
 \begin{aligned}
 D G &= P T_0 P^{\mathsf T},\\
 Z_0&=2iW_R(D G)_{RR}W_R=(2i)^{-1}X T_0X^{\mathsf T}.
 \end{aligned}
\]
Thus \(Z_0\) has rank at most \(|\mathcal C|\) and norm at most two,
as the difference of the new scattering matrix and a compression
of the old one. Stack \(X,\sqrt\alpha P\) vertically into \(Y_0\).
Then \(\|Y_0 T_0Y_0^{\mathsf T}\|\lesssim1\). Its two diagonal blocks
are bounded by the scattering estimate and \eqref{anderson:heat-finish},
and the mixed block has norm at most
\[
 2\sqrt\alpha\|W_R(D G)_{R:}\|
   \le 2\sqrt\alpha\big(\sqrt{\|G\|}+\sqrt{\|G^\sharp\|}\big)
\]
by \eqref{anderson:heat-ward}. The other mixed block is its transpose.
The range projection \(Y_0M^{-1}Y_0^*\) has upper diagonal entries
\(m_i\) since \(b=0\). The stacked product is unchanged by this
projection on the left and its conjugate on the right. Hence
\[
 |(Z_0)_{ij}|\lesssim\sqrt{m_i m_j},\qquad
 \|(Z_0)_{i:}\|_2^2\lesssim m_i .
\]
The sum of its absolute diagonal entries is at most its trace norm,
bounded by \(2|\mathcal C|\), and its squared Hilbert--Schmidt norm
is at most \(4|\mathcal C|\). Use \(m_i\lesssim\ell\) and
\(W_{ii}\asymp\sqrt t\) to obtain \eqref{anderson:heat-complete}.
For the diagonal squares multiply the diagonal maximum by the sum
bound, and for the row fourth powers multiply the squared maximum
by the squared row norm. Far rows have negligible scores by the
relative estimate following \eqref{anderson:heat-tail}.

The first inverse in \eqref{anderson:heat-finish} meets the condition
by \eqref{anderson:heat-move}. For the second, exclude intervals of
radius \(t^{-50}\alpha\) about the real parts of the eigenvalues of
the known completed matrix. Outside them,
\(\alpha\|G^\sharp\|\le2nt^{50}\le t^{10}\)
by \eqref{anderson:heat-full}, so finish there. Inside, intersect
with the parent, merge overlaps and subdivide into children of length
at most \(\alpha\), continuing the same history at level \(j+1\).
This produces at most \(Cn t^{-50}\) children and exit intervals
combined. Once \(\tau_{j+1}\le\exp(-2t^{-1.06})\),
\eqref{anderson:heat-full} gives \eqref{anderson:heat-finish}
everywhere. Thus there are \(O(1+\log(1/t))\) levels and the product
of the polynomial bounds, including the initial subdivisions, is at
most \(\exp(C(1+\log(1/t))^2)\).

\subsection{A single filtration}

Prescribe one initial interval index and one list of child indices
of the maximal possible depth, numbering children in energy order.
Simulate only that list, terminating at an absent index, exit or
failure. Each subdivision and next representative uses only the
stored data, the core values and replies along the preceding history.
In particular the completed matrix defining a child requires no new
exterior answers. This defines a predictable sequence of choices for
\eqref{anderson:heat-law}. We never condition on the existence of a
prescribed descendant or on the outcome of a sibling.

In every estimate use the increments at their actual representatives
and include the full prospective numerical increment of the last
query, even if the answer triggers a spatial or numerical stop.
Then pad by zero after termination. This convention uses the full
conditional distribution in \eqref{anderson:heat-law}. At a change of
representative recompute the records of the fixed history, with the
original freezing times. By \eqref{anderson:heat-move} these moves
cost less than \(t^{4900}\) in total in the physical records, even in
comparing chronologically observed pivot diagonals with frozen values.
There is no reevaluation of past martingale increments at a later
representative. Use \eqref{anderson:heat-score-move} for the current
scores at the transition. All estimates below are for this single
stopped execution.

\subsection{One heat and the reversal counts}

At the selected site \(x\), put \(\xi=\Delta_x+tr_x\), the physical
diagonal change. For brevity write \(a_0=a_x,\ r=r_x,\ \Delta=\Delta_x\).
The rank-one formula on all indices, including terminals, is
\begin{equation}\label{anderson:heat-update}
 h'_{ij}=h_{ij}+c h_{ix}h_{xj},\qquad
 c=-\frac{\xi}{\sqrt t(1+\xi G_{xx})}.
\end{equation}
The binary law gives \(\Delta^2+2a_0\Delta=t-t_f\), so
\[
 \begin{aligned}
 z=\frac{\xi}{A_x+r\xi}
   &=\Delta+\frac{t_f r}{1+2a_0 r+r\Delta},\\
 c&=-\frac{A_x}{\sqrt t}\frac{z}{1+zU_x},
      \qquad U_x=A_xG_{xx}-r .
 \end{aligned}
\]
All denominators apart from the indicated factor \(\sqrt t\) are
bounded away from zero by \eqref{anderson:heat-passive} at the
prestate, \(|\xi|+|\Delta|\lesssim\lambda\) and smallness of \(\lambda\).
As \(\mathbb E_x\Delta^2=t-t_f\) and \(t_f\le t^2\),
\(\mathbb E_x z=O(t^2)\), \(\mathbb E_x|z|^2=t+O(t^2)\).
Replacing \(z/(1+zU_x)\) by \(z\) costs \(O(|U_x||z|^2)\).
Thus at primaries and extras alike
\begin{equation}\label{anderson:heat-moments}
 \begin{aligned}
 |c|&\lesssim\lambda/\sqrt t,
       &|\mathbb E_x c|&\lesssim\sqrt t(|U_x|+t),\\
 \mathbb E_x|c|^2&=|A_x|^2(1+O(t+|U_x|)),
       &\mathbb E_x|c|^4&\lesssim t^{-1}.
 \end{aligned}
\end{equation}
For the last estimate use the squared maximum times the second
moment. At late clocks the conditional reversal probability is
\[
 \tfrac12\left(1-\sqrt{(\lambda^2-t)/(\lambda^2-t_f)}\right)
 \lesssim t/\lambda^2\le t^{1-2a}.
\]
A nonreversal then satisfies \(|\xi|\lesssim t/\lambda\lesssim\sqrt t\).

For a reversal indicator with conditional probability at most \(p\),
the conditional exponential moment at one is at most
\(\exp((\exp(1)-1)p)\). Iterating this bound on at most \(N\) slots
costs exponent \(O(Nt^{1-2a})=O(t^{-.0038})\), so exceeding
\(t^{-.004}\) reversals has probability at most \(\exp(-ct^{-.004})\).
With the reversal count respected, the queue creates at most
\(Ct^{-.004-3u}<t^{-.005}\) extras. Applying the same exponential
estimate just at extra slots, selected before the answers and
numbering at most \(\lceil t^{-.005}\rceil+1\) through a first stop,
bounds the extra reversal failure probability by
\(\exp(-ct^{-10^{-9}})\). These estimates charge no spatial failure.

\subsection{Vector concentration and sums at pivots}

For finite-dimensional real or complex \(\ell^p\), \(p=2,4\), we use
the following maximal inequality. Let \(V_j\) be centered adapted
increments with \(\|V_j\|_p\le D_*\) and
\(\sum_j\mathbb E_{j-1}\|V_j\|_p^2\le V_*\) almost surely. Then
\begin{equation}\label{anderson:heat-vector}
 \mathbb P\left(\max_n\left\|\sum_{j\le n}V_j\right\|_p>z\right)
   \le 2\exp\big(-c\min(z^2/V_*,z/D_*)\big).
\end{equation}
Indeed, for \(r=\|y\|_p\) the directional derivatives along \(v\)
satisfy \(|r'|\le\|v\|_p\), \(rr''\le(p-1)\|v\|_p^2\) away from zero.
For the latter, the second derivative of \(\sum|y_i|^p\) is bounded
by \(p(p-1)\sum |y_i|^{p-2}|v_i|^2\), then use H\"older and concavity
of the outer root. By \(\tanh z\le z\) for \(z\ge0\), the second
derivative of \(\cosh(\theta r)\) is at most
\(p\theta^2\|v\|_p^2\cosh(\theta r)\), also on a line through zero.
For \(\theta D_*\le1\), along a jump the hyperbolic cosine grows
by at most a factor \(\exp(1)\). Taylor's formula and centering
bound its conditional expectation by its prevalue times
\(\exp(C\theta^2\mathbb E_{j-1}\|V_j\|_p^2)\).
Dividing by the product of these predictable factors gives a
nonnegative supermartingale. Stop at the first crossing and use
\(\theta=c'\min(z/V_*,1/D_*)\) for small fixed \(c'\).
This proves \eqref{anderson:heat-vector}, with the zero-bound cases
immediate. Centering a raw increment costs at most factors two and
four in the jump and second moment estimates.

For each \(i\in K\), the following sums use the actual pre-query
observations at successive primaries, including a prospective last
query,
\begin{equation}\label{anderson:heat-pivots}
 \sum_x |h_{ix}|^4\lesssim H,\qquad
 \sum_x |h_{ix}|^2\lesssim\sqrt{NH}\le t^{.32\delta}.
\end{equation}
At the last prestate, \(f_i^{\rm fr}\) includes the previous pivot
columns frozen before each corresponding query, as well as the
current column. The cumulative cost of representative changes is
less than \(t^{4900}\). Thus \eqref{anderson:heat-passive} gives the
first inequality, and Cauchy--Schwarz the second. In particular these
are pathwise bounds for sums of predictable terms. For \(x\) the
current pivot, \eqref{anderson:heat-passive} bounds the live part
of \(h_{xK}\) in fourth norm by \(2A_\circ H^{1/4}\). Its live
columns outside \(K\) are negligible by \eqref{anderson:heat-tail}
and the location bound. Also
\[
     t\sum_{j\in A}d_j|G_{xj}|^2=\Im G_{xx}\lesssim1 .
\]

\subsection{The diagonal and the pre-query budget}

Start by tracking changes of the physical diagonal on \(R_0\cap K\)
with each component frozen just before its individual heat. Thus a
primary increment has the predictable mask \(i\in R\setminus\{x\}\)
on these indices, with values \(c h_{ix}^2/\sqrt t\).
Its two-norm is at most \(C|c|\sqrt{H/t}\). By
\eqref{anderson:heat-moments} the jump and accumulated conditional
second moment bounds are \(C\sqrt H/t\) and \(CNH/t\), respectively.
Use \eqref{anderson:heat-vector} on centered primary increments at
threshold \(t^{(-1+.58\delta)/2}/10\). The ratios of threshold to
jump and squared threshold to variance are bounded below by constant
multiples of \(t^{-.0021}\) and \(t^{-.0006}\).

The sum of absolute conditional means in any coordinate is at most
\(C\sum_x |h_{ix}|^2\lesssim t^{.32\delta}\) by the bounded prestate
defect and \eqref{anderson:heat-pivots}. All nonreversing extras
together cost \(O(t^{.495})\) in each coordinate by
\eqref{anderson:heat-update}. Reversing extras cost at most
\(C(t^{-10^{-9}}+1)\sqrt H/t\) in vector norm, using the count
through the prospective step. Consequently, outside the stated
concentration tail, the change vector at every prefix decomposes
as \(a''+b''\) with
\begin{equation}\label{anderson:heat-diagonal}
 \|a''\|_2\le\tfrac14 t^{(-1+.58\delta)/2},\qquad
 \|b''\|_\infty\lesssim t^{.32\delta}.
\end{equation}
Here the second term absorbs the errors of moving representatives.

For each primary the defect is \(U_x^0+A_x(G_{xx}-G^0_{xx})\)
at its own prestate. Earlier such differences are exactly the
individual frozen diagonal entries up to the transfer error.
Including a proposed next primary before querying it, their squared
defect sum is therefore at most
\[
 C\big(t^{-1+.58\delta}+N(t^{.64\delta}+t^2)\big)
       =o(t^{-1+.26\delta}).
\]
Indeed \(.64\delta-e_h=.0028>.26\delta\).
Thus \eqref{anderson:heat-budget} cannot be the first failure on
this event. The diagonal estimate itself used only boundedness of
the defects, so the reasoning applies also at a proposed query
stopped by this budget. Moving the freezing times back to the
start of the block changes only the extra departures, at most
\(t^{-.005}+1\) coordinates by a bounded amount each, from the
passive tests at the two prestates. Their two-norm cost is absorbed
in the first term of \eqref{anderson:heat-diagonal} with room in
the block test.

\subsection{Rows, pairs and the whole exterior matrix}

Use three types of records on \(K\). Track each live entry of \(G\)
with weight \((1+d(i,j))^\beta\), and each \(f_i^{\rm fr}\) in the
two-norm and in the four-norm divided by \(H^{1/4}\). The latter
records measure changes from the initial row. A bound on the
two-norm of an entire live terminal row is unnecessary. Each row
increment in either norm is at most \(C|c h_{ix}|\), because column
\(x\) is frozen before the heat and the remaining live pivot row
obeys the two bounds following \eqref{anderson:heat-pivots}.
Its conditional mean has the same estimate with \(|\mathbb E_x c|\)
in place of \(|c|\). Thus the primary second moments sum to
\(O(t^{.32\delta})\) and the norms of their means sum to at most
\[
 C\left(t\sum_x(|U_x|+t)^2\right)^{1/2}
       \left(\sum_x |h_{ix}|^2\right)^{1/2}
   \lesssim t^{.29\delta}
\]
by \eqref{anderson:heat-budget} and \eqref{anderson:heat-pivots}.
For the pair increment \(c h_{ix}h_{xj}/\sqrt t\) times its weight,
the respective bounds are
\[
 C t^{\delta-20\beta},\qquad C t^{.32\delta-10\beta}.
\]
Indeed the weight is \(O(t^{-10\beta})\), the sum of squared products
is at most \(CH\), and the sum of absolute products is at most
\(Ct^{.32\delta}\), by Cauchy--Schwarz in \eqref{anderson:heat-pivots}.

For each of these martingale estimates omit a late primary reversal
within \(2t^{-\chi}\) of the row, or of either endpoint for a pair.
This is a truncation of the raw increment before centering. It only
decreases the raw second moments. The additional predictable bias is
\(O(t^{1-2a-3\chi})\) in total, since the primary sites are distinct
and there are \(O(t^{-3\chi})\) possible nearby sites. Indeed the
normalized raw jump is at most \(C|\xi|\) for each record. For a
pair this uses
\[
 1+d(i,j)\le 2\max(1+d(i,x),1+d(j,x))
\]
and the two factors \(G_{ix},G_{xj}\) in the change of \(G_{ij}\).
The same calculation leaves a distance gain on a retained late
reversal, giving jump at most \(Ct^\theta\), where
\(\theta=\chi\beta=10^{-8}\). Early jumps cost \(O(t^a)\) and
late nonreversals \(O(\sqrt t)\). Apply \eqref{anderson:heat-vector}
with threshold \(t^{s/2}/100\). After a polynomial union over all
records, the centered retained primary sums stay below threshold
at all prefixes except with probability at most
\(\exp(-t^{-10^{-10}})\), for sufficiently small \(t\).

At most \(2B+2\) nearby reversals, including extras, can actually
contribute to any one record through the prospective stop. They
cost at most \(C(2B+2)\lambda\). Far reversing extras and all
nonreversing extras together cost
\[
 C\big((t^{-10^{-9}}+1)t^\theta+(t^{-.005}+1)\sqrt t\big).
\]
Choose \(\lambda\) small after \(A_\circ,B\) and then \(t\) small.
This excludes a first crossing of \eqref{anderson:heat-passive},
with slack for all representative changes, even for heated rows
and pairs of heated endpoints.

At a completed block boundary an exterior site still active has
distance greater than \(\lceil t^{-u}\rceil\) from every earlier
reversal center, by the queue rule. Thus a nearby reversal
contributing to a surviving row or surviving pair costs at most
\(Ct^{\beta u}\) in the corresponding test. Even their total
is \(o(t^{s/2})\), as \(\beta u=10^{-25}>s/2\).
For a lost pair stop at the boundary before the first block of
loss. For a lost row use the boundary before its own block of loss,
with the columns lost earlier already frozen. The maximal estimates
cover all these prefixes without conditioning on survival. Replacing
individual column freezing by block freezing changes at most
\(t^{-.005}+1\) columns by \(O(\sqrt t)\) per entry in \(h\) units,
using the two passive prestates. This costs
\(O((t^{-.005}+1)^{1/4}\sqrt t/H^{1/4})\) in normalized four-norm
and \(O((t^{-.005}+1)^{1/2}\sqrt t)\) in two-norm. Both are
\(o(t^{s/2})\), proving the row and pair tests with room.

For the Hilbert--Schmidt test first freeze each pair in \(R_0\cap K\)
before its first individual departure. The increment mask is then
predictable and the norm in \(h\) units is at most \(C|c|\), by
the live two-norm at \(x\). The primary jump is at most \(Ct^{-1/2}\)
and the second moment sum at most \(CN\). At threshold
\(t^{(-1-.5\delta)/2}/10\), the two ratios in
\eqref{anderson:heat-vector} are bounded below by constant multiples
of \(t^{-.0014}\) and \(t^{-.0025}\), respectively. The sum of norms
of means is at most
\[
 C\left(tN\sum_{x\ {\rm primary}}(|U_x|+t)^2\right)^{1/2}
       \lesssim t^{-1/2-.05\delta}.
\]
Extras cost \(O(t^{-.005}+t^{-1/2-10^{-9}})\), also negligible
relative to the threshold. Changing to block freezing costs \(O(1)\)
in Hilbert--Schmidt norm per extra departure. Indeed assign a pair
to its first individual departure. At both prestates all assigned
indices were active, so each restricted column and its transpose
have bounded two-norm by \eqref{anderson:heat-ward} and the passive
diagonal bound.

For pairs with a surviving endpoint outside \(K\), the factor to the
pivot is negligible by \eqref{anderson:heat-tail}, and the other
active factor is \(O(1/t)\). This works until the freezing time,
with polynomially many entries and steps. It extends the estimates
to all of \(R_0\). Even near the edge of \(K\), the initial
fourth-norm bound of \eqref{anderson:heat-entry} includes the
untested far columns. This finishes the physical estimates for
\eqref{anderson:heat-before} through the joint stops.

\subsection{Updating the scores with full columns}

We now bound the remaining two causes of numerical failure, the score
cap and the duration. All estimates use the prestate tests and the same
stopped filtration. At fixed parameters define
\[
 J_c=S_{\mathcal C\mathcal C},\quad \Gamma=X^*X,\quad Q=P^*P,
 \qquad \mathcal U=XM^{-1/2}.
\]
Thus \(M=\Gamma+bI+\alpha Q\) and
\(\mathcal U^*\mathcal U\preceq I\). Write \(u_i=\mathcal U_{i:}\)
for its rows, so \(m_i=\|u_i\|_2^2\). At a heat at \(x\), put
\[
 R'=R\setminus\{x\},\quad m=m_x,\qquad
 v_i=h_{ix}\sqrt{d_i/d_x}\quad(i\in R'),\qquad
 g=\mathcal U_{R':}^* v .
\]
The following estimate controls the cross term in the update,
\begin{equation}\label{anderson:heat-cross}
                         \|g\|_2\lesssim\sqrt{m/t}.
\end{equation}
To see this, write a bar for entrywise conjugation. Since \(G\)
is symmetric, \eqref{anderson:heat-ward} implies
\(\overline F S=F\) by expanding \(S\) and using
\(2i\overline G\mathscr D G=G-\overline G\). Hence
\(\overline P J_c=P-\overline{F_{:R}}X\).
Also \(\Gamma=I-J_c^*J_c\) and
\(\overline\Gamma=I-J_cJ_c^*\), by symmetry and unitarity. Therefore
\[
 \begin{aligned}
 J_c^*\overline\Gamma J_c&=\Gamma-\Gamma^2\preceq\Gamma,\\
 J_c^*\overline Q J_c&\preceq 2Q+2\|G\|\Gamma.
 \end{aligned}
\]
Since \(\alpha\|G\|\le t^{5500}\) by \eqref{anderson:heat-move},
we have \(J_c^*\overline M J_c\preceq3M\) and
\(\|M^{-1/2}J_c^*\overline M^{1/2}\|\le\sqrt3\).
Orthogonality of column \(x\) to the core columns of \(S\) gives
\[
 X^* S_{Rx}=-J_c^*X_{x:}^{\mathsf T},\qquad
 \|\mathcal U^* S_{Rx}\|_2\le\sqrt{3m},
\]
since \(\overline M^{-1/2}X_{x:}^{\mathsf T}=u_x^{\mathsf T}\).
Subtract the \(x\) term of norm at most \(\sqrt m\), and use
\(S_{ix}=2i\sqrt t\,d_x v_i\) on \(R'\) to get
\eqref{anderson:heat-cross}. Here the \(i\) in \(2i\) is the
imaginary unit.

Denote post-heat matrices by primes, before changing either parameter.
By \eqref{anderson:heat-update},
\begin{equation}\label{anderson:heat-score-update}
 \begin{aligned}
 Y&=X'M^{-1/2}=\mathcal U_{R':}+c v u_x,\\
 D_0&=Y^*Y-\mathcal U^*\mathcal U\\
    &=(|c|^2\|v\|_2^2-1)u_x^*u_x+c g u_x+\overline c\,u_x^*g^*,\\
 Z&=\alpha M^{-1/2}(Q'-Q)M^{-1/2},\qquad D_1=D_0+Z,\\
 M'&=M^{1/2}(I+D_1)M^{1/2},\qquad
 m_i'=Y_{i:}(I+D_1)^{-1}Y_{i:}^*\quad(i\in R').
 \end{aligned}
\end{equation}
In particular \(P'\) includes the newly terminal row \(x\).
Write \(\|\cdot\|_{\rm tr}\) for the trace norm. The rank-one change
has
\[
 \begin{aligned}
 \|\sqrt\alpha(P'-P)M^{-1/2}\|_{\rm tr}
 &=\left\|\frac{\sqrt\alpha c}{2i\sqrt{d_x}}G_{:x}u_x\right\|_{\rm tr}\\
 &\lesssim \sqrt{\alpha\|G\|}\,\sqrt m/t .
 \end{aligned}
\]
Here \(\|\sqrt{td_x}G_{:x}\|_2\le\sqrt{\|G\|}\) by
\eqref{anderson:heat-ward}. Since
\(\|\sqrt\alpha PM^{-1/2}\|\le1\), expanding the difference
of Gram matrices and using \eqref{anderson:heat-move} gives
\(\|Z\|_{\rm tr}\le t^{2000}\). This estimate needs no lower
bound on the smallest singular value of \(P\).

By the pivot estimates and \eqref{anderson:heat-ward},
\[
 \begin{aligned}
 \|v\|_2^2
 &=\frac{\Im G_{xx}}{d_x}-t|G_{xx}|^2
           -\frac{t}{d_x}\sum_{j\in\mathcal C}d_j|G_{jx}|^2,\\
 \|v\|_4^4&\lesssim H,\qquad \|v\|_2\lesssim1 .
 \end{aligned}
\]
From \(\Im(r_x/A_x)=d_x(1+t|r_x|^2)/|A_x|^2\) and
\eqref{anderson:heat-moments} we deduce
\[
 (\mathbb E_x|c|^2)\|v\|_2^2=1+O(\epsilon_x),\qquad
                \epsilon_x=|U_x|+r_*t .
\]
Indeed \(G_{xx}=(r_x+U_x)/A_x\), and the subtracted terms are
\(O(r_*t)\) by the live entry bound. With \(m\le8\ell\) and
\(\|gu_x\|_{\rm tr}\lesssim m/\sqrt t\), equations
\eqref{anderson:heat-moments} and \eqref{anderson:heat-score-update}
now give
\begin{equation}\label{anderson:heat-d0}
 \begin{gathered}
 \|D_0\|_{\rm tr}\lesssim\ell/t,\qquad
 \|\mathbb E_x D_0\|_{\rm tr}\lesssim\ell\epsilon_x,\qquad
 \mathbb E_x\|D_0\|_{\rm tr}^2\lesssim\ell^2/t .
 \end{gathered}
\end{equation}
For the mean of the cross term we used the signed mean of \(c\).
Both inverses \( (I+D_j)^{-1}\), \(j=0,1\), have norm at most two
for small \(t\). Also \(\|Y\|^2\le1+C\ell/t\), and
\(\|Y_{i:}\|_2^2\lesssim\ell\), because \(|cv_i|\lesssim\lambda\)
by the passive bound or the far tail. Define \(\widehat m_i'\) by
the last line of \eqref{anderson:heat-score-update} with \(D_0\)
in place of \(D_1\). The inverse difference has trace norm at most
\(4\|Z\|_{\rm tr}\), whence
\begin{equation}\label{anderson:heat-zerror}
 \sum_{i\in R'}|m_i'-\widehat m_i'|\lesssim t^{2000},\qquad
 |m_i'-\widehat m_i'|\lesssim\ell t^{2000}.
\end{equation}
For the sum take the absolute diagonal sum after multiplication
by \(Y,Y^*\) and bound it by the trace norm of that product.

\subsection{The maximum score}

Track the normalized changes \(L_i=(m_i'-m_i)/\ell\) for \(i\in R'\),
putting zero at the heat removing \(i\) and subsequently. Only changes
at heats enter this record. Up to additive \(O(t^{1900})\) errors
from \eqref{anderson:heat-zerror},
\begin{equation}\label{anderson:heat-row-score}
 \begin{aligned}
 |\mathbb E_x L_i|&\lesssim
    \sqrt t(|U_x|+t)|v_i|+|v_i|^2+\ell\epsilon_x
                +\ell |v_i|/\sqrt t+\ell^2/t,\\
 \mathbb E_x |L_i|^2&\lesssim |v_i|^2+\ell^2/t .
 \end{aligned}
\end{equation}
In fact the unnormalized change before correcting the inverse is
\[
 q_i=\|Y_{i:}\|_2^2-m_i
     =2\Re(c v_i u_x u_i^*)+|c|^2 |v_i|^2 m .
\]
Equation \eqref{anderson:heat-moments} gives the first two terms
for the mean of \(q_i/\ell\), and its second moment is
\(O(|v_i|^2)\) by \(|cv_i|\lesssim\lambda\). For the correction
\(f_i=\widehat m_i'-\|Y_{i:}\|_2^2\), expand
\[
 (I+D_0)^{-1}=I-D_0+D_0^2(I+D_0)^{-1}.
\]
The linear term at the old row, divided by \(\ell\), has mean
\(O(\ell\epsilon_x)\). Replacing the old row by \(Y_{i:}\)
there costs at most \(C|v_i|\mathbb E_x(|c|\|D_0\|_{\rm tr})\),
which is \(O(\ell |v_i|/\sqrt t)\) by Cauchy--Schwarz.
The normalized remainder in mean and the normalized correction
in second moment cost \(O(\ell^2/t)\) by \eqref{anderson:heat-d0}.

For a fixed row, over primaries before departure
\(\sum_x |v_i|^2\lesssim t^{.32\delta}\)
by \eqref{anderson:heat-pivots} or the far tail. Hence the sum of
absolute means in \eqref{anderson:heat-row-score} is bounded by a
constant times
\[
 \begin{aligned}
 &t^{.29\delta}+t^{.32\delta}
          +\ell\sqrt{Nt^{-1+.26\delta}}+\ell N r_*t\\
 &\hspace{20mm}+\ell\sqrt{Nt^{.32\delta}/t}+N\ell^2/t=o(1).
 \end{aligned}
\]
This uses \eqref{anderson:heat-budget} and Cauchy--Schwarz.
The second moments sum to \(O(t^{.32\delta}+N\ell^2/t)
=O(t^{.32\delta})\) since \(2e-e_h=.0034\).

For the martingale bound truncate nearby late primary reversals
within \(2t^{-\chi}\) of \(i\) as for the physical rows. The raw
jump is at most \(C(|cv_i|+\ell/t)+O(t^{1900})\) by
\eqref{anderson:heat-score-update} and \eqref{anderson:heat-d0}.
Thus truncation costs \(O(t^{1-2a-3\chi})\) total predictable bias,
and the retained jumps are \(O(t^\theta+\ell/t)\).
By \eqref{anderson:heat-vector} at threshold \(1/10\), the centered
retained primary sums on every prefix and every row stay below that
threshold outside a tail of at most \(\exp(-t^{-10^{-10}})\).

Actual nearby reversals including extras cost at most
\(C(B+1)(\lambda+\ell/t)\). Far extra reversals cost
\(C(t^{-10^{-9}}+1)(t^\theta+\ell/t)\). At nonreversing extras
\(|c|\lesssim1\), hence \(\|D_0\|_{\rm tr}\lesssim\ell/\sqrt t\)
by \eqref{anderson:heat-cross} and \eqref{anderson:heat-score-update}.
Their combined cost is \(O((t^{-.005}+1)(\sqrt t+\ell/\sqrt t))\).
The sum of normalized heat changes on each prefix of a surviving
row is consequently at most \(1/3\) in absolute value, for sufficiently
small \(\lambda,t\). Between any two prefixes it is at most \(2/3\).
At initialization, at a representative change or just as a parameter
decrease pauses, the scores are at most \(2\ell+t^{2500}\).
Until the next such event this excludes reaching \(4\ell\), even
within a queue. The argument controls all scores through the joint
first stop.

\subsection{A drift bound for the number of queries}

Put
\[
 \mathcal A=\sum_{i\in R}m_i,\qquad
 \mathcal P=\sum_{i\in R}m_i^2,\qquad
 \Phi=\mathcal P-10\ell\mathcal A .
\]
Since \(\mathcal U^*\mathcal U\preceq I\), one always has
\(\Phi\ge-10\ell r_*\). At any legal prestate \(\Phi\le0\).
Decreasing a parameter cannot increase \(\Phi\) because each score
is then nondecreasing and at most \(2\ell\). Representative moves
cost less than \(t^{2000}\) in total by
\eqref{anderson:heat-score-move} and the bounds on site and level counts.

We claim that at a heat, including the prospective output that might
trigger a stop,
\begin{equation}\label{anderson:heat-drift}
 \mathbb E_x\Delta\Phi\le
 \begin{cases}
 -\ell^2+C\ell^2 t^{-.014\delta}(|U_x|+t)
                                      &\text{at a primary},\\
 C\ell^2 t^{-.014\delta}              &\text{at an extra}.
 \end{cases}
\end{equation}
By \eqref{anderson:heat-zerror} and the row bound after
\eqref{anderson:heat-d0}, suppressing \(Z\) costs \(O(\ell t^{2000})\)
in this estimate. With \(Z=0\), cyclicity of trace and
\(Y^*Y=\mathcal U^*\mathcal U+D_0\) give
\[
 \Delta\mathcal A=\operatorname{tr}
       \big((I-\mathcal U^*\mathcal U)(I+D_0)^{-1}D_0\big).
\]
The expectation is \(O(\ell\epsilon_x+\ell^2/t)\) by expanding
to first order and using \eqref{anderson:heat-d0}.

For \(\Delta\mathcal P\) the lost square contributes \(-m^2\).
The remaining change is
\[
        \sum_{i\in R'}\big(2m_i(q_i+f_i)+(q_i+f_i)^2\big).
\]
We detail the bounds because the linear term in \(c\) has little
exponent margin. Its mean contribution in \(\sum_i m_i q_i\)
is at most
\[
 \begin{aligned}
 &C\sqrt t(|U_x|+t)\sqrt\ell
                   \left(\sum_i m_i^2 |v_i|^2\right)^{1/2}\\
 &\qquad\le C\sqrt t(|U_x|+t)\ell(r_*\ell H)^{1/4}.
 \end{aligned}
\]
Use the contraction \(\mathcal U^*\) on the vector with entries
\(m_i v_i\), then Cauchy--Schwarz with
\(\sum_i m_i^4\lesssim r_*\ell^3\) and \(\sum_i |v_i|^4\lesssim H\).
Relative to \(\ell^2\), the exponent of the coefficient of
\(|U_x|+t\) is \((\delta-3e-\nu)/4>-.014\delta\).
The quadratic term in \(\sum_i m_i\mathbb E_x q_i\) and the sum
\(\sum_i\mathbb E_x q_i^2\) together cost at most
\[
 C\left(\ell\sqrt{r_*\ell H}+\ell^2 H/t\right)=o(\ell^2).
\]
Indeed \(|u_x u_i^*|^2\le m m_i\),
\(\sum_i m_i |v_i|^2\lesssim\sqrt{r_*\ell H}\), and
\(\mathbb E_x |c|^4\lesssim1/t\). Both savings are strict since
\(\delta>e+\nu\).

For \(\sum_i m_i\mathbb E_x f_i\), take the term linear in \(-D_0\)
first at the old rows. It costs \(O(\ell^2\epsilon_x)\) since
\[
 \|\mathcal U_{R':}^*\operatorname{diag}(m_i)_{i\in R'}
                      \mathcal U_{R':}\|\lesssim\ell .
\]
Replacing these rows by \(Y\) in that term costs at most
\[
 C\ell^{3/2}\mathbb E_x(|c|\|D_0\|_{\rm tr})
      \lesssim\ell^{5/2}/\sqrt t=o(\ell^2),
\]
using \(\|Y-\mathcal U_{R':}\|\lesssim |c|\sqrt\ell\)
and the bounded norms of both matrices. The higher order terms
and \(\sum_i\mathbb E_x f_i^2\) cost at most
\(C\ell\mathbb E_x\|D_0\|_{\rm tr}^2\lesssim\ell^3/t\).
For the squares, set \(D'=(I+D_0)^{-1}-I\). Then
\[
 \sum_i|Y_{i:}D'Y_{i:}^*|^2
  \le\max_i\|Y_{i:}\|_2^2\,\|YD'\|_{\rm HS}^2
  \lesssim\ell\|D_0\|_{\rm tr}^2 .
\]
Use \((q_i+f_i)^2\le2q_i^2+2f_i^2\). Since \(r_*t=o(1)\)
and \(m\ge2\ell\) at a primary, the lost square absorbs all
\(o(\ell^2)\) errors with room. At an extra \(U_x\) is bounded
and \(-m^2\le0\). This proves \eqref{anderson:heat-drift}.

\subsection{Duration and simultaneous probability}

Condition on any reached prefix of the prescribed simulation before
termination. Through the prospective last heat, the total positive
error in \eqref{anderson:heat-drift}, divided by \(\ell^2\), is
bounded pathwise by
\[
 C t^{-.014\delta}
 \big(\sqrt{N t^{-1+.26\delta}}+Nt+t^{-.005}+1\big)
       =o(r_*/\ell).
\]
Here \eqref{anderson:heat-budget} applies before each primary,
and the extra count includes the possible crossing slot. The first
term has order \(t^{-1-.00064}\), whereas \(r_*/\ell=t^{-1-e-\nu}\).
Keep the prospective value of \(\Phi\) on a stop, without rolling it
back in this calculation. Iterating conditional expectations over at
most \(N\) steps, using the lower bound \(-10\ell r_*\), the
nonpositive starting value and the deterministic costs of moving
parameters and representatives, bounds the conditional expected
remaining number of primaries by \(Cr_*/\ell\). Increasing \(C\)
also covers all extras. This applies even immediately before any
of the numerical caps.

At successive multiples of \(\lceil2Cr_*/\ell\rceil\) queries,
conditional Markov bounds the probability of continuing for another
such block of queries by \(1/2\). Thus the probability of reaching
\(N\) without an earlier stop is at most
\[
       C'\exp\big(-c t^{-(e_h-e-\nu)}\big).
\]
The exponent is positive. This argument uses the filtration of
reached prefixes only.

\begin{proof}[Conclusion of the proof of
              Proposition~\ref{anderson:heat-result}]
If a first numerical failure occurs before a priority spatial stop,
one of the count, concentration or duration bounds above must have
failed. Indeed the diagonal argument excludes the pre-query stop
using only earlier tests, and the row and matrix estimates exclude
physical failures using the bounds through that prestate. The score
argument uses the same prestate and includes the prospective answer.
These estimates have slack for the stated tests at all changes of
representative. The combined numerical failure probability for a
prescribed list is at most \(\exp(-t^{-10^{-11}})\) for small \(t\).
Taking a union over at most \(\exp(C(1+\log(1/t))^2)\) lists gives
the claimed probability on the entire input interval. No independence
between lists is required. On a successful interval transfer all
physical records by \eqref{anderson:heat-move} and use the completion
estimate at the actual energy. The far endpoint estimates follow from
the location bound and the two active tail arguments. This proves
all the assertions.
\end{proof}

\section{Combining successful clearings}\label{anderson:commit}

\subsection{Checking the local hypotheses}

Take the state at the preliminary reset and let $t=t_j$ be the new
clock, with $z_j\le z_m/2$. Thus $t_m\le t^2$.
The pending components of Section~\ref{anderson:design} are from this
single state. For each eligible core $\mathcal C$ take the $8t^{-4}$
neighborhood and all zero classes meeting it. Since
$|\mathcal C|\le t^{-\nu}$ and it is connected at range $t^{-8}$,
the cut has at most $Ct^{-12-\nu}\le t^{-30}$ vertices and diameter
at most $C(t^{-8-\nu}+t^{-4})\le t^{-10}$. Also $L>t^{-10}$.
There is no cut edge incident to a terminal and the distance from
the $2t^{-4}$ neighborhood to the boundary is at least $5t^{-4}$.
Lemma~\ref{anderson:metric} gives the initial metric estimate and
the provisional one inside this box, with the latter requiring only
the number of contacts. Thus the location argument of
Section~\ref{anderson:heat} applies within the box. The resulting
installations satisfy the global separation in Lemma~\ref{anderson:metric}.

On a common input cell cut data are constant except for subtracting energy.
Active dampings have the form \(t\Im\widehat r\asymp t\). Every active site
in the box outside the core is coupled at its true current report. This uses
that all provisional guard sites remaining active are pending at the sweep
end, as are any still-active sites whose posterior has been compromised in a
failed trial. The probability law of unvisited answers, including after
revealing the core, is supplied separately by Section~\ref{anderson:replay}
for \eqref{anderson:heat-law}. Numerical values of the core need not be
close to the true ones.

Apply \eqref{anderson:cutcompare} on near active rows against the
preliminary exact reset with \(\epsilon\ll t^{5000}\). At every energy in
the parent cell where the shadow comparison holds this transfers all active
entries and full near row norms to error at most \(t^{4900}\). The exact
state has zero defect, bounded \(|r|\), \(|A|^{\pm1}\), weighted spatial cap
and normalized fourth-cap \(0.75 H\) with \(H=t^{1+\delta}\). Hence the near
rows in physical \(G\), including core rows, meet
\eqref{anderson:heat-entry} for a fixed \(A_\circ\). Their diagonal
contributions to the normalized fourth sum are \(O(t^2)\). The exterior
starting coupled defects are bounded by \(t^{4800}\). The cut inverse is
continuous throughout the cell by damped invertibility, so a finite omission
of energy values in that comparison is immaterial to these non-strict
estimates.

For transfer at output use only active-active rows after applying each
group's edits, including after the true core has become entirely terminal.
Use \eqref{anderson:cutcompare} with the same errors since remaining active
parameters are unchanged and the same terminals are installed. No
terminal-terminal submatrix bound is needed at completion. The prestate
global comparison can be done at the original reset for all groups. If
previous groups have been installed, their edits are outside the box, so the
same comparison applies directly. The outer active change for rows beyond
\(3t^{-4}\) has a summable tail by the exterior cut of
Section~\ref{anderson:geometry}. All relevant finite inside sums have
polynomial size, with errors negligible compared to any tolerance used
below.

\subsection{Survivor rows}

Write $h=\sqrt t\,G$ in physical units on active pairs and
$\ell=t^{1+e}$. For the change $d h$ from one successful group,
restricted to survivors, \eqref{anderson:heat-before} and
\eqref{anderson:heat-complete} give
\begin{equation}\label{anderson:survivors}
 \begin{aligned}
 \max_i\|(d h)_{i,*}\|_2&\lesssim t^{s/2}+(\ell/t)^{1/2},\\
 \max_i\|(d h)_{i,*}\|_4&\lesssim t^{s/2}H^{1/4}+(\ell^3/t^2)^{1/4},\\
                 \|d h\|_{\rm HS}^2&\lesssim t^{-1-.5\delta}.
 \end{aligned}
\end{equation}
Here $\ell^3/t^2=t^{1+3e}=o(H)$, and $t^{-\nu}/t$ is absorbed
in the last line. For each row at most one group can have a
nonnegligible effect. The row estimates therefore hold for the total
change as well. The Hilbert--Schmidt bound will only be used locally.
For the spatial estimate, beyond distance $t^{-3}$ between endpoints
the active inverse itself has negligible tails before and after. Through
this distance the cost for $G$ with the spatial weight is
$O(t^{s/2}+t^{e-3\beta})$. The new $U_i$ is $O(t^{s/2})$, since the
surviving gauges have not changed. By row Cauchy--Schwarz on the
difference of squares and symmetry, the new $K$ differs from the old
principal survivor matrix by $O(t^{s/2})$ in operator norm. Restriction
does not increase the shifted norm.

For $S_i$, restrict the column sum to distances at most $t^{-3}$.
At most one group affects the defects there up to negligible tails.
By the two diagonal estimates in \eqref{anderson:heat-before} and
\eqref{anderson:heat-complete} the defects have a decomposition $a+b$
on these columns with
\[
 \sum_j|a_j|^2\lesssim t^{-1+.58\delta}+t^{-\nu}\ell/t^2,
                  \qquad \max_j|b_j|\lesssim t^{.31\delta}.
\]
This absorbs the bounded multipliers in $U$. In particular $a$ is
bounded because both the total defect and $b$ are bounded. The row sum
of $F$ is bounded by \eqref{anderson:ward} and its squared entries
sum to $O(H)$ by \eqref{anderson:survivors}, using the original
normalized $W$ convention again. Consequently
\begin{equation}\label{anderson:post-weight}
 S_i\lesssim t^{.62\delta}+\sqrt H
     \big(t^{-1+.58\delta}+t^{-\nu}\ell/t^2\big)^{1/2}
                         \lesssim t^{.60\delta}.
\end{equation}

\subsection{Simultaneous comparison of the real forms}

We can compare all committed deletions at once. Call their union \(V\), the
surviving subset \(R\), the preliminary physical form \(D_0\), its trace to
\(R\) denoted \(D_{\rm tr}\), and the output form \(D_1\). Use \(b=t_0t\)
and the norm of \eqref{anderson:potential} on \(R\). Fix a minimizing split
\(f_i=\alpha_i+v_i\) there. Tile the torus by cubes of side comparable to
\(t^{-4}\), enlarging by a fixed factor for \eqref{anderson:local-sobolev}
and for neighboring cube comparisons. Each enlarged cube meets at most one
group's \(3t^{-4}\) neighborhood. The sum of the local decomposition costs
is bounded by a fixed multiple of \(\mathcal E_b(f)\).

The squared changes of \(h\) on surviving edges have row bound \(M\ll t^s\)
from \eqref{anderson:survivors}. Their total weight on an enlarged cube is
\(N\ll t^{-1-.5\delta}\) by the same equation and the one-group property,
including negligible contributions from every other group. On short edges of
length \(\le t^{-3}\) assign the first endpoint to a grid cube and estimate
differences by subtracting the mean on an enlargement containing both
endpoints. Apply \eqref{anderson:local-sobolev} separately at both ends.
Long edges are negligible by Section~\ref{anderson:tails}. Thus
\[
           \sum_{i,j\in R}|d h_{ij}|^2|f_i-f_j|^2
              \ll (M+b M^{1/3}N^{2/3})\mathcal E_b(f)
              \ll t^s\mathcal E_b(f).
\]
Here \(d h\) denotes total change on survivors. The unchanged edge
multipliers in \(D\) for distinct sites are \(\Im r_i\,\Im r_j\), since
\(h\) in this estimate is physical. The old surviving edges have total
energy \(\le D_{\rm tr}(f)\ll\mathcal E_b(f)\) by the variational definition
of trace and the broad comparison. Cauchy--Schwarz in the difference of
squares bounds their total energy change by \(C t^{s/2}\mathcal E_b(f)\).

The difference between the old trace and the old surviving edges is
nonnegative. For an upper bound set every deleted value to the mean of \(v\)
on its grid cube in the trace minimum. On short edges with a deleted
endpoint, compare to the mean on one enlarged cube containing the edge and
both grid cubes. Squared differences between these means cost \(\ll
t^4\|\nabla v\|^2\) on a further enlargement by Poincar\'e and division by
cube volume. Old incident weights at deletions total \(N'\ll t^{-1-e_h}\)
per cube by bounded row sums and the one-group size cap. For short edges
from a survivor to deletions the individual row bound is
\[
                 M'\ll \sqrt{H\,t^{-1-e_h}}
                      =t^{(\delta-e_h)/2}
\]
by Cauchy--Schwarz. Again use \eqref{anderson:local-sobolev} for the
survivor terms. The bound for all the short incident edges is
\[
      C\big(b t^4 N'+M'+b(M')^{1/3}(N')^{2/3}\big)
          \mathcal E_b(f)\ll t^{s}\mathcal E_b(f).
\]
Long incident edges are still negligible. Indeed the test extension differs
from \(v\) on the deleted sites by an \(\ell^2\) vector of squared norm
\(O(t^{-8}\|\nabla v\|_2^2)\) by cube Poincar\'e. The polynomial loss is
absorbed by the long-edge tail estimate.

Combining the last two estimates gives
\[
 |D_1(f)-D_{\rm tr}(f)|\ll t^{s/2}\mathcal E_b(f)
                         \ll t^{s/2} D_{\rm tr}(f).
\]
This proof requires the broad comparison solely at the pre-clearing state.
By trace duality and zero padding it yields the sharp and broad inverse
comparisons on every committed subset with relative error \(O(t^{s/2})\),
without invoking any pivot inverse for the entire sequence of deletions.

\subsection{Second reset and uniform constants}

At a scheduled clearing clock perform a second reset even if there
were no successful groups. Apply Lemma~\ref{anderson:reset-result}
with $\alpha=s/2$, $\gamma=.30\delta$ using \eqref{anderson:survivors}
and \eqref{anderson:post-weight}. Damping and the coordinate bounds
on survivors are unchanged by the installations. We recover $U=0$
and stored accuracy $t^{5000}$. The resulting
$O(t^{s/2}\log(2/t))$ comparison and matrix errors and the $o(1)$
relative fourth-root error are absorbed by the slack after the first
reset. In particular $s/2>a_*/2>k$ and the ratio $q$ was fixed before
choosing the disorder threshold.

We detail the choice of constants to close the induction. Fix compact
sets with positive margins for the starting $r_i$ and $\kappa_i$
and for one conversion with sufficiently small $\lambda$. On coupled
sites $\kappa_i$ is invariant between resets, and a conversion changes
$r_i$ by $O(\lambda)$ at most once. Thereafter the auxiliary $r_i$
changes only on resets. All reset displacements, including their effects
on $\kappa_i$, sum to $O_w(t_0^{s/3})$ since the coordinates stay away
from zero until a possible first exit. Real reports are bounded by
$\lambda$ until conversion and the total subsequent real increments
cost at most $C\sum_j\sqrt{wt_j}=O_w(\lambda)$. This preserves the
compact bounds and $|A_i-1|\le C\lambda$, even for sites that remain
pending for many stages.

Choose broad form constants enclosing the starting constants and the
range of $M_i^{-1}$ in \eqref{anderson:reserves}, with fixed margins.
The noncontracting multiplicative losses there and in $C'$ are bounded
by $1+O_w(t^{a_*/2})$ per sweep including both resets. Their product
can be made as close to one as desired by decreasing the disorder
threshold. The spatial errors are likewise sums of fixed positive
powers up to logarithms. In this choice the physical constants used
in the coefficient of $w$ in the weighted row estimate are fixed before
$w$, since only the fixed compact bounds and physical row estimates
enter it. Thus all bounds \eqref{anderson:stage} propagate through any
accepted history, independently of the number of failed trials elsewhere.

\section{A single realization for all energies}\label{anderson:replay}

We now pass from the estimates at a specified trial input to events
that cover an entire energy interval. Two issues are important.
An interval can depend on earlier replies at the very site to be
queried. Also, a failure in a remote tile must not force all local
estimates to pay for the size of the torus. We keep the full history
leading to each local input and count these histories with their
probabilities.

Number a sweep by its \emph{ending} index \(j\), so the ordinary
clock is \(t_{j-1}\) and the clearing clock is \(t_j\). Let
\[
 j_*=\max\{j:z_j\le z_m/2\},\qquad W_j=t_j^{-K_0}.
\]
Here \(W_j\) is a radius, distinct from the entries \(W_{ij}\).
For all sufficiently large \(m\) we have \(1\le j_*<m\).
We condition throughout on the common grid translation, uniform on
the finite torus. All bounds will be uniform in that translation.
Write \(\mathcal B(x,r)\) for a torus ball.

\begin{proposition}\label{anderson:replay-result}
For sufficiently small disorder there is a discard event
\(\mathcal D_m\) of probability \(O(t_m^{A_{\rm tail}/2-61})\).
Off this event, simultaneously for all \(E\in I\) outside a
deterministic finite set, the algorithm ends with every terminal at
its true value and every active site coupled at its last report.
Its active set \(A(E)\) satisfies \eqref{anderson:mask} with
\(V_i=t_m r_i\) on \(A(E)\) and zero elsewhere.

For \(4n+4<L_m\) and every site \(x\) there is one event
\(Y_{m,n}(x)\supseteq\mathcal D_m\) for the whole interval, with
\begin{equation}\label{anderson:replay-path}
\begin{aligned}
 \mathbb P(Y_{m,n}(x))\le \mathbb P(\mathcal D_m)
  &+C n^{3-(1-2a-3u)/(3u)}\\
  &+C n^{3-A_{\rm tail}/(2(1+e_h))}.
\end{aligned}
\end{equation}
Off \(Y_{m,n}(x)\), every forward path of \(n\) steps from \(x\)
meets \(A(E)\) at each of the indicated energies.
\end{proposition}

\subsection{Counting histories on open intervals}

Use a finite directed graph in layers. A vertex receives the stored
outputs of a fixed set of predecessors. Each output is constant on
the cells of a finite partition of \(I\) into open intervals up to
endpoints. The \emph{input cells} of the vertex are the nonempty
intersections of one output cell from each direct predecessor. A
vertex without predecessors has input \(I\). Keep every inherited cut,
even between identical records.

The random variables used by the graph are a finite array of
independent coordinates of finite range. On an input cell a vertex
may query them adaptively and cut the current cell into children.
Each choice, including each subdivision, may use the input and all
replies on the current branch. Each child inherits this history.
No decision can use replies obtained only in a sibling. Reading a
coordinate twice gives the same reply. At a fixed energy the graph
is evaluated in order through the layers, each vertex using its own
input cell for the calculation. In particular it does not use the
smaller intersection that a later vertex might form.

\begin{lemma}\label{anderson:replay-count}
Suppose vertex \(v\) has at most \(b_v\) output cells per input
cell on every assignment. Define
\[
 T_v=b_v\Big(1+\sum_{u\to v}T_u\Big).
\]
List the possible input cells of \(v\) together with their complete
ancestral histories. For any fixed subcollection of this list, assume
the probability of a specified failure anywhere on the input cell,
with its history fixed and all unread coordinates given their original
product law, is at most \(p_v\) for each member. Then the probability
of such a failure on some occurring member is at most
\begin{equation}\label{anderson:replay-sum}
                p_v\Big(1+\sum_{u\to v}T_u\Big).
\end{equation}
\end{lemma}

\begin{proof}
A history records the evaluation of each strict ancestor once at a
common point of the input cell. Include its own input and output
intervals, the route of cuts, the queries and all replies, even
those of a failed attempt. All of these are constant on the input
cell since every intervening vertex retains every cut. There are
only finitely many assignments. Thus the point may be taken outside
the endpoints for all assignments at the earlier layers.

For a listed interval and history let \(C\) be the cylinder fixing
exactly the replies in that history. Occurrence of the listed pair
implies \(C\). Conversely, under any completion of the unread
coordinates, traverse the earlier layers at the chosen point.
Induction gives the same intrinsic input interval at each ancestor.
Along its route the same comparisons, replies and cuts follow.
Subdivisions on other branches cannot enter the resulting output
interval. Thus the complete listed pair occurs on \(C\). In
particular conditioning on an occurring pair leaves every unread
coordinate with its original independent law.

For one assignment the output cell count at \(v\) is at most \(T_v\)
by induction, since refinement on the real line adds at most the
sum of the predecessor endpoint counts. The sum of the indicators
of the cylinders over the full list is exactly the input cell count,
bounded by \(1+\sum_{u\to v}T_u\). Taking expectations and summing
\(p_v\mathbb P(C)\) over the subcollection proves
\eqref{anderson:replay-sum}. The cylinders for different cells
may overlap.
\end{proof}

\subsection{The local graph}

Use all physical sign and flip coordinates of
Section~\ref{anderson:design}. For each ordinary trial, indexed by
its stage and tile, attach an independent random order and list of
auxiliary signs, independent also of all physical coordinates. The
order can be generated by independent uniform ranks among the
remaining slots, exposed one at a time. Reuse the same coordinates
at that label for all energies. Locate the private coordinates
at a fixed corner of the tile. Global exact parameters serve
for proofs of the bounds and are never passed through the graph.

For each ordinary color take one layer of tile trials followed by
a layer of site updates collecting the writes. The entire calculation
for a tile is within distance \(O(t^{-6})\) of its corner at clock
\(t=t_{j-1}\). This includes the tested rows, the extended potential
space, the padded cut, the guards, the exploration and the failure
enlargement. Boxes of the same color are disjoint. The promotion
of provisional sites is a site operation at sweep end. Use one
site layer per iteration of each stored reset, taking the old values
simultaneously within \(O(t_j^{-4})\) of each site. All zero-distance
classes meeting the specified neighborhoods can be found within
these radii, with enlarged constants, by Lemma~\ref{anderson:metric}.

At clearing use one potential trial vertex at each lattice site.
Use the same pending snapshot at all these vertices. At a pending
site explore the component formed at distance threshold \(t_j^{-8}\)
until exhaustion or discovery of \(\lfloor t_j^{-\nu}\rfloor+1\)
distinct sites. This takes information only out to distance
\(C t_j^{-8-\nu}\), including the last neighbor search. An exhausted
eligible component acts only at its least member in a fixed torus
ordering. An oversized component makes no edits. The acting vertex
uses its snapshot cut and the procedure of
Proposition~\ref{anderson:heat-result}. Different acting components
are separated by more than \(t_j^{-8}\), so their actual contacts
and writes are disjoint. A following site layer collects the writes,
including pending marks on failures. Schedule the second reset at
every stage through \(j_*\), even when there are no acting cores.
This avoids any dependence of a local operation on whether a
remote vertex acts.

For all layers use deterministic neighborhoods containing every
possible input and write. Include as predecessors all earlier
vertices that could have read a physical coordinate the current
vertex can read, found by overlap of the possible contact regions.
Retain their cuts along the current branch, even if the only
additional information needed is the history of a query. Inactive
vertices pass through the prescribed records without removing cuts.
Two vertices of the same layer can have overlapping potential read
regions. At a common energy they never make conflicting physical
queries, by the color and snapshot rules. They make their decisions
without consulting one another.

These rules give at most \(t_j^{-C}\) direct predecessors for each
vertex at stage \(j\). Indeed there are \(O_w(1+z_j)\) stages up
to \(j\) by \eqref{anderson:schedule}, each with \(O_w(1+z_j)\)
layers, and all direct predecessors are within \(t_j^{-10}\) of
the vertex for small disorder. A clearing trial with all its internal
steps counts here as one vertex. Following paths in this graph
therefore puts every possible seed of a vertex at \(y\), including
all ancestral seeds, in
\begin{equation}\label{anderson:replay-radius}
 \mathcal B(y,t_j^{-11})\subseteq\mathcal B(y,W_j/10).
\end{equation}
The factor \(C_w(1+z_j)^2\) in the maximum path length
is absorbed by the extra power of \(1/t_j\).

Initialization and each layer of a reset have at most a polynomial
number of subdivisions per input, by Sections~\ref{anderson:start}
and~\ref{anderson:reset}. Before an ordinary trial makes any new
query, use the polynomial subdivision of Section~\ref{anderson:sweep}
for oscillation at most \(t^{6000}\) of the entering cut active
inverse. The trial, including any deterministic auxiliary search,
then uses one representative per subinterval with no further cuts.
The clearing vertex contributes at most
\(\exp(C(1+z_j)^2)\) output cells per input including failed cells.
Consequently the recursion of Lemma~\ref{anderson:replay-count}
gives
\begin{equation}\label{anderson:replay-complexity}
                 \log T_v\le C_w(1+z_j)^3.
\end{equation}
In fact we may bound the sum over predecessors by their number
times their largest bound. Each ordinary or reset layer then adds
\(O_w(1+z_j)\) to the maximum logarithm, and the single clearing
layer adds \(O_w((1+z_j)^2)\) per stage.

At each layer, and at each internal depth of a clearing, choose
representatives by a deterministic fraction of each interval.
Avoid all earlier cut endpoints for \emph{all} assignments of the
seeds and the principal spectra of the possible true Hamiltonians.
This is possible recursively since the finite collection of
possible intervals at this point is already specified, and only
finitely many fractions are forbidden. This convention makes the
representative a function of the interval without information about
which other cuts actually occurred. For the final assertion call
energies outside all such endpoints and excluded spectra admissible.
Taking the union also over the possible grid translations gives a
finite deterministic exceptional set at this horizon.

\subsection{Conditional laws and the two uses of comparison}

The graph so far describes the intended calculations on legitimate
inputs. We may complete it on ill-defined local inputs by fixed
default outputs. Impose deterministic caps on radius, number of
contacts, depth of subdivision and number of children at each split
according to the preceding bounds, using a default before a cap
would be exceeded. Each cap is enforced on the current operation
along the branch, without inspecting other branches. For the
ordinary and reset subdivisions one can bound the number of roots
before making any new query. For clearing use the bounds on the
initial subdivision, each subsequent split and the number of levels
in Section~\ref{anderson:heat}. The resulting graph always has the
stated bounds. We show next that defaults do not affect the required
operations, including a first failing trial.

Consider an input cell and its ancestral history. By
Lemma~\ref{anderson:replay-count}, all unqueried coordinates have
the product law on its cylinder. On any single continuation the
same argument applies to each prefix of new queries. In the ordinary
trial the assignment of auxiliary sites is made before reading any
private rank. Thus the next slot is uniform among those remaining,
including slots that will be skipped, and an auxiliary sign used
there is fair. To use the physical laws we must also check which
parts of each site path are still unread.

\begin{enumerate}
\item At the start of sweep \(j\) a nonpending active site is coupled,
and has exposed precisely through report \(j-1\), with report zero
at initialization. Within the sweep a coupled update advances the
exposure to \(j\). A site converted provisionally keeps the physical
report at \(j-1\) and the same exposure even after its numerical
auxiliary update. These statements concern the evaluated branch.
\item A coupled root is outside the \(10BR\) guard of hard pending
sites at tile entry. Even the exploration stopped at an excess
remains within \(3BR\) of the root, since its first \(B+1\) centers
are connected by links of length at most \(R\). It cannot reach a
hard pending site. It may query a provisional site with its saved
report, a coupled site before or after its slot, or the reversing
root after its one-step reply. In each case the rest of the physical
path is unread. Skip duplicate requests. For a root at its last
report the continuation is empty.
\item The sites queried in an accepted exploration become terminals.
If the tile fails, all contacts, including those of a
prospective excess, are in the tile or its \(3BR\) enlargement.
After restoring the numerical input, these surviving sites become
hard pending. The auxiliary search uses no physical randomness.
Later trials cannot use these compromised posteriors for centered
updates. At sweep end the surviving provisional sites also become
pending.
\item At the clearing snapshot, every active exterior site within
\(2t_j^{-4}\) of an eligible core is nonpending by the separation
rule. Its report has index \(j\) with no later exposure. Read
the true core values first, reusing retained answers. These
additional core replies leave the exterior suffixes independent.
A prescribed branch inside the clearing chooses each new exterior
site using only this information and earlier replies on the branch.
Each such site is queried once, and no other core can query it.
Success makes these contacts terminal. Failure leaves all contacts
and the core pending, even if their numerical values were restored.
\end{enumerate}

This proves the exposure assertion by induction. It gives the
one-step centered increments of variance \(wt_{j-1}\) in the
ordinary trial and the conditional law of each longer request by
the report martingale. In particular it gives \eqref{anderson:heat-law}
at each clearing pivot. In following a prescribed list of children
one stops if the next child is absent. No estimate conditions on
the list being realized, on any other energy's answers or on avoiding
a spatial alarm.

To justify the inputs at a representative, induct through the layers
up to and including stage \(j_*\), simultaneously for all assignments.
The inductive assertion is the deterministic one at the current
step of Sections~\ref{anderson:sweep}, \ref{anderson:heat}
and~\ref{anderson:commit}, with \eqref{anderson:stage} at completed
stages. It holds at every energy outside the exclusions made so far,
starting with Section~\ref{anderson:start}. There are two different
comparisons.

\emph{Bounding the probability of a local rejection.}
For one prescribed input history, fix any completion of the other
coordinates. At a representative the earlier calculations in the
ancestry are reproduced by the cylinder argument. The inductive
assertion supplies a legal exact state on the full torus. A tile
can be taken first in its color and a clearing uses the common
snapshot. Fix this compatible state for the comparison. All earlier
possible readers of the paths required by this trial occur in the
ancestry. Hence past calculations there have used no part of a
physical suffix still needed for a fresh reply. The input to the
stored trial is the same over the entire cylinder. Its random
calculation can be compared to the trial on this fixed state with
independently sampled unread coordinates.

In the ordinary case compare up to the first local rejection,
using exactly the same discrete choices and answers in both trials.
The bounds in Proposition~\ref{anderson:matrix-result} apply through
the prospective step at a first global crossing. Before a priority
count alarm, the inner estimates imply passage of the stored tests,
including the divisor at that step, by Section~\ref{anderson:sweep}.
Conversely every passing prefix gives the outer estimates, excluding
an earlier global crossing. Thus a numerical rejection before a
priority count alarm requires failure of the inner bounds. This
gives probability at most \(\exp(-t_{j-1}^{-k/10})\) at the prescribed
representative. The same comparison with only auxiliary slots,
and with the conversions required after a failure, guarantees a
passing choice in the finite search. Its existence uses a
hypothetical independent order and signs. Its implementation is
deterministic and makes no new cuts.

For clearing the earlier assertion supplies the required cut bounds
on the input interval outside the earlier finite exclusions, by
Section~\ref{anderson:commit}. Conditional on the core replies,
Proposition~\ref{anderson:heat-result} bounds numerical failure
anywhere on this entire interval by \(\exp(-t_j^{-10^{-12}})\).
The bound is uniform in those replies. It already includes the
sum over possible prescribed lists of children.

\emph{Continuing after the stored decision.}
For each assignment use its own exact outside data at the actual
energy of interest. A passing stored trial, possibly the deterministic
retry, gives the outer bounds through every accepted ordinary prefix
at this energy, by the comparison on the entire incoming subinterval.
The deterministic induction in Section~\ref{anderson:sweep} therefore
continues. For a successful clearing the physical estimates hold on
the whole output cell. Only those estimates need to transfer. The
pivot choices at the representative remain fixed. The simultaneous
commit of Section~\ref{anderson:commit} uses the subset of successful
cores, reverting failed trials and retaining their information.
The stored and exact resets of Section~\ref{anderson:reset} restore
the required bounds. Thus the induction holds on all assignments
through \(j_*\), irrespective of the number of rollbacks.

Let \(\mathcal N_j(y)\) denote numerical failure of the initial trial
at a specified label \(y\) somewhere on its open cells, for
\(j\le j_*\). Use separate labels for ordinary corners and clearing
anchors. In Lemma~\ref{anderson:replay-count} allow the polynomial
sum over pre-query subintervals for each ordinary input. Since the
logarithm in \eqref{anderson:replay-complexity} is polynomial in
\(1+z_j\), for some fixed \(c,\gamma>0\) we obtain
\begin{equation}\label{anderson:replay-numerical}
 \mathbb P(\mathcal N_j(y))\le \exp(-c t_j^{-\gamma}).
\end{equation}
Here one may take \(0<\gamma<\min(k/10,10^{-12})\) and decrease
the disorder threshold. This event is measurable on the seeds in
\eqref{anderson:replay-radius}. The compatible global state chosen
for a probability bound is not part of the local decision rule.

\subsection{Local events accounting for new pending sites}

Call a site a new pending site of a failed trial if it is marked
there, allowing an already pending site to be counted again.
In particular include every site covered on an ordinary rollback,
and the entire core and all contacted sites on a clearing failure.
A provisional site promoted merely because it survived a guard
will instead be traced to the hard pending site that caused the
guard.

For a site \(x\) let \(\mathcal U_j(x)\) be the event that at
least one sign flip occurs there from index \(j-1\) through the
horizon, starting with the transition from \(j-1\) to \(j\).
Use the empty event unless \(\lambda>t_j^a\), a deterministic
condition necessary for either operation in this stage to be late.
When the condition holds,
\(q^{j-1}=t_j/(q\lambda^2)\le q^{-1}t_j^{1-2a}\). In particular
\(j\ge2\) for small disorder. Since
\(1-\sqrt{1-v}\le v\) on \([0,1]\), the flip formula gives
\begin{equation}\label{anderson:replay-flip}
 \mathbb P(\mathcal U_j(x))
 \le \sum_{h=j-1}^{m-1}p^{\rm flip}_h
 \le C_w t_j^{1-2a}
\end{equation}
in the late case. Here \(1-q^{h+1}\) is bounded below by \(1/2\).
Every reversal counted by either rule, at any energy, implies
\(\mathcal U_j\) at that site. This includes an ordinary root
whose final sign reverses back, as well as a swallowed provisional
site tested against its saved physical report.

For each lattice center \(y\), let \(\mathcal S_j(y)\) be the event
that \(B+1\) distinct sites of \(\mathcal B(y,Ct_j^{-\chi})\)
satisfy \(\mathcal U_j\). Every spatial count failure requires such an
event. Centers of an acting exploration are removed, so distinct
counts in a trial involve distinct sites. In an exploration
interrupted for its own size, the first \(B+1\) centers are within
\((B+1)\lceil t_{j-1}^{-u}\rceil\) of the root, smaller than
\(t_j^{-\chi}\) for small disorder. The same localization holds
with \(t_j\) for an interrupted heat queue. Enlarging \(C\) also
covers balls in the separate trial counts. By independence across
sites and a union over choices,
\begin{equation}\label{anderson:replay-spatial}
 \mathbb P(\mathcal S_j(y))
 \le (C_w t_j^{1-2a-3\chi})^{B+1}\le e^{-Pz_j}.
\end{equation}
The last inequality follows from the choice of \(B\) in
Section~\ref{anderson:design}.

For each \(j\le j_*\), use the events
\(\mathcal N_j(y),\mathcal S_j(y)\) as local failure events.
There are at most a fixed number per lattice center. Each has
probability at most \(e^{-Pz_j}\) by
\eqref{anderson:replay-numerical} and \eqref{anderson:replay-spatial},
and depends only on seeds within \(W_j/10\) of \(y\). Thus a
deterministic selection with disjoint support balls has product
probability, also across stages, conditionally on the grid
translation. Every new pending site due to a failure lies within
\(C_B e^{(8+\nu)z_j}\) of a center of one of these events. Indeed
this bounds the ordinary tile diameter and its rollback enlargement
as well as the clearing core diameter and contact radii.

\subsection{Tracing pending sites back through the stages}

\begin{lemma}\label{anderson:replay-pending}
For \(j\le j_*\) and each \(x\), there is an event
\(\mathcal P_j(x)\), supported on the seeds in
\(\mathcal B(x,W_j)\), with
\[
                 \mathbb P(\mathcal P_j(x))\le e^{-A_{\rm tail}z_j}.
\]
It contains the event that \(x\) is pending after clearing at stage
\(j\) at some admissible energy.
\end{lemma}

\begin{proof}
At initialization take the empty event. For \(j\ge1\), let \(r\)
be the last earlier index with \(z_r\le\alpha_0 z_j\), if one
exists. We describe a covering by events specified entirely by
deterministic choices of sites and indices.

Suppose first that \(x\) is pending at the stated time and energy.
Either a clearing failed at that site, or it belongs to an oversized
component in the snapshot before clearing. In the former case there
is a local failure event at stage \(j\). In the latter, starting
from \(x\), explore a connected collection of
\(\lfloor e^{\nu z_j}\rfloor+1\) sites of this component. All are
within \(Ce^{(8+\nu)z_j}\) of \(x\).

Trace each explored site back to the preceding stage. If it was
itself marked by a failure in this sweep, stop there. If inherited,
keep the same site. If promoted from a provisional guard, move to
one hard pending site causing that guard. This site was inherited
or marked by a failure. In particular only one guard move is needed
per stage, since provisional guards do not generate guards.
Continue in this way, stopping also on any earlier failed clearing
responsible for the current site. The total displacement along any
such line is bounded by
\[
 C_B\sum_{i=1}^j t_{i-1}^{-u}\le C_{B,w}e^{u z_j}.
\]
Stop at the pending set immediately after stage \(r\) if that index
exists and no more recent failure has been encountered. If \(r\)
is absent or zero, every line must reach a failure since initially
there are no pending sites.

A failure reached before this stopping index in the backward
traversal has a local event at an index \(i\le j\) with
\(z_i>\alpha_0 z_j\) and center within \(W_j/2\) of \(x\). The
same holds for the direct clearing failure. Include the union
of all such local events in \(\mathcal P_j(x)\). Their supports
lie inside \(\mathcal B(x,W_j)\).

It remains to cover the case in which every explored site has
an ancestor pending at \(r\ge1\). Greedily select ancestors
separated by more than \(3W_r\). Each selected ancestor excludes
at most
\[
 C_{B,w}(W_r+e^{u z_j})^3\le C'_{B,w}e^{\nu z_j/10}
\]
of the distinct explored sites, by the displacement bound and
\(3\max(K_0\alpha_0,u)=\nu/10\). Consequently one can select
\(b_j=\lfloor e^{\nu z_j/5}\rfloor\) such ancestors for sufficiently
small disorder. All lie within \(W_j/2\) of \(x\). Their balls of
radius \(W_r\) are mutually disjoint and lie in
\(\mathcal B(x,W_j)\). Include in \(\mathcal P_j(x)\) the union,
over all deterministic lists of \(b_j\) sites satisfying these
location and separation conditions, of the intersections of their
events \(\mathcal P_r\). This completes the recursive definition.

Let \(Z_j=\sup_x\mathbb P(\mathcal P_j(x))\) at the fixed translation.
The product bound for each deterministic list gives
\begin{equation}\label{anderson:replay-induct}
\begin{aligned}
 Z_j\le {}&C_w(1+z_j)e^{3K_0z_j}e^{-P\alpha_0 z_j}\\
          &+\big(C e^{3K_0 z_j}Z_r\big)^{b_j},
\end{aligned}
\end{equation}
with the second term omitted for absent or zero \(r\).
We did not condition on an actual ancestral selection. The first
term is at most \(\tfrac12 e^{-A_{\rm tail}z_j}\) for small
disorder by the choice of \(P\). In the second, maximality of \(r\)
gives \(z_r\ge\alpha_0 z_j-|\log q|\). By induction and
\(A_{\rm tail}\alpha_0>100K_0\), the base of the power is at most
\(e^{-K_0 z_j}\) for small disorder. As \(b_j\to\infty\) with
\(z_j\), this term is also at most \(\tfrac12 e^{-A_{\rm tail}z_j}\)
uniformly once \(z_0\) is sufficiently large. This proves the lemma.
\end{proof}

Two more local coverings will be useful. A terminal installation
by clearing at \(x\) requires a pending site in the incoming snapshot
within \(t_j^{-4}\) of \(x\). By one backward step as in the lemma,
this site comes either from the preceding pending set or from a
failure in the present sweep. In either case the relevant site or
failure center lies within \(W_j/2\) of \(x\). Taking the union of
the corresponding \(\mathcal P_{j-1}\) and local failure events
therefore gives a covering \(\mathcal C_j(x)\) satisfying
\begin{equation}\label{anderson:replay-clearing}
\begin{aligned}
 \mathbb P(\mathcal C_j(x))
 &\le C e^{3K_0z_j}\big(e^{-A_{\rm tail}z_{j-1}}+e^{-Pz_j}\big)\\
 &\le e^{-A_{\rm tail}z_j/2}\qquad(1\le j\le j_*).
\end{aligned}
\end{equation}
Here \(z_{j-1}=z_j-|\log q|\). An ordinary installation at \(x\)
requires a reversal center within \(\lceil t_{j-1}^{-u}\rceil\).
The union \(\mathcal O_j(x)\) of the events \(\mathcal U_j\)
in this ball covers it for any \(j\le m\), and
\begin{equation}\label{anderson:replay-ordinary}
       \mathbb P(\mathcal O_j(x))\le C_w t_j^{1-2a-3u}.
\end{equation}
These are events for all admissible energies at once.

\subsection{The cutoff and the path estimate}

\begin{proof}[Proof of Proposition~\ref{anderson:replay-result}]
Discard if a site is pending at any admissible energy after stage
\(j_*\), and subsequently at the first layer with any failure at
any admissible energy. The global discard decision is external to
the graph. After \(j_*\) a failing vertex records its failure before
any default output, and no retry is needed. We must bound a first
failure without conditioning the site laws on survival.

For each post-cutoff vertex restrict the list of
Lemma~\ref{anderson:replay-count} to the input histories occurring
on at least one assignment with no prior discard. Choose one such
assignment per listed pair. Its earlier exact state is legal at the
chosen representative by deterministic continuation on accepted
steps. Indeed previous layers have passed at all admissible energies.
If a representative is an endpoint of a later subdivision, the
earlier open cells containing it still have admissible points and
the same decisions throughout. The earlier comparisons hold there
since the representative avoids all earlier exclusions. As before
we can place the trial first in its color. Use this fixed compatible
state to bound the probability of local numerical failure on the
\emph{whole} cylinder of the listed pair. The stored input and the
earlier physical exposures at its possible query sites are identical
on this cylinder, including completions that would have triggered
a remote discard. The comparison trial needs no estimate on the
actual global state of those completions. Consequently
\eqref{anderson:replay-sum} gives the bound
\eqref{anderson:replay-numerical} for this subcollection, which covers
a first numerical failure. A first count failure is covered directly
by \eqref{anderson:replay-spatial}.

By the pending lemma and a union over the at most \(C L_m^3\)
labels per stage, the total discard probability satisfies
\begin{equation}\label{anderson:replay-discard}
\begin{aligned}
 \mathbb P(\mathcal D_m)
 &\le L_m^3 e^{-A_{\rm tail}z_{j_*}}
    +C_w(1+z_m)L_m^3 e^{-Pz_{j_*}}\\
 &=O(t_m^{A_{\rm tail}/2-61}),
\end{aligned}
\end{equation}
using \(z_{j_*}\ge z_m/2-|\log q|\) and \(L_m^3\le8t_m^{-60}\).
Off this event no new pending or auxiliary sites arise after the
cutoff. All remaining active sites are coupled at their final
reports and all terminal sites have their true values. The
compact bounds on \(r_i\) and invertibility in
Lemma~\ref{anderson:ct} give the first assertions of
\eqref{anderson:mask} at \(t_m\). The final reset gives
\(G_{ii}=r_i/A_i\) on the active set by \eqref{anderson:coordinates}.
Since \(A_i\) is close to one, this proves the diagonal bound as well.

Fix \(x,n\) with \(4n+4<L_m\). For the terminal families of
Lemma~\ref{anderson:metric} retain only those of nominal size at
most \(c_*n\), using bounds \(C_Bt_j^{-3u}\) for ordinary families
and \(C t_j^{-1-e_h}\) for clearing families. We have absorbed the
fixed clock ratio in the ordinary constant. In the resulting terminal
metric distances are at least half the ordinary distance minus
\(n/4\). Each step of a forward path between retained terminals costs
zero, including a two-edge step, since its two edges touch the
terminal endpoints. After \(n\) steps the first coordinate has
advanced by between \(n\) and \(2n\), so the ordinary distance is
at least \(n\) by the condition on \(L_m\). This rules out a path
entirely in the retained terminals.

Thus any all-terminal path requires an installation from an omitted
family within distance \(2n\) of \(x\). Define \(Y_{m,n}(x)\) to be
the union of \(\mathcal D_m\) and the events \(\mathcal O_j(y)\),
\(\mathcal C_j(y)\) for \(y\in\mathcal B(x,2n)\) and stages of
the corresponding omitted types. By \eqref{anderson:replay-clearing}
and \eqref{anderson:replay-ordinary},
\[
\begin{aligned}
 \mathbb P(Y_{m,n}(x)\setminus\mathcal D_m)
 &\le C n^3\sum_{C_Bt_j^{-3u}>c_*n} t_j^{1-2a-3u}\\
 &\quad{}+ C n^3\sum_{\substack{j\le j_*\\ C t_j^{-1-e_h}>c_*n}}
                         t_j^{A_{\rm tail}/2}.
\end{aligned}
\]
For \(p,b>0\) the sum of \(t_j^b\) over \(C t_j^{-p}>c_*n\)
is at most \( (C/(c_*n))^{b/p}/(1-q^b)\), by the geometric
progression. This gives \eqref{anderson:replay-path}. All bounds
were uniform in the fixed translation, so they hold after averaging.
\end{proof}

For \(4n+4\ge L_m\) take \(Y_{m,n}(x)\) to be the whole space.
Both powers of \(n\) in \eqref{anderson:replay-path} are negative.
Taking first the upper limit as \(m\to\infty\) and then
\(n\to\infty\) proves Proposition~\ref{anderson:endpoint}.

\section{Control of singular mass}\label{anderson:spectrum}

We finish the proof using only Proposition~\ref{anderson:endpoint}.
First consider a fixed real symmetric nearest-neighbor matrix $H$ on the
torus with hopping $-1$ and bounded diagonal. At a real energy in the
specified bounded interval suppose \eqref{anderson:mask} holds with $t$
in place of $t_m$, $0<t<1$. Set
\[
 R=(H-E-it)^{-1},\qquad
 q_i=\Im R_{ii}=t\|R\delta_i\|_2^2 .
\]
Let $G_k$ be the set of sites from which every forward path of $k$ steps
meets $A$. Thus $G_0=A$, $G_k\subset G_{k+1}$ and every successor of a
point of $G_{k+1}\setminus A$ belongs to $G_k$. Write $G=G_n$ and
$B=G^c$ for this section. We use $P_D$ for restriction or coordinate
projection onto $D$ and write subscripts for submatrices.

\begin{lemma}\label{anderson:tail}
There are $K>1$ and $C_0<\infty$ depending only on the fixed bounds such
that for $n\ge1$
\[
               \sum_{q_i>K^n}q_i\le C_0\sum_{i\in B}q_i .
\]
\end{lemma}

\begin{proof}
We first bound individual columns on $G$. The identity
$\Im U=U^*(\Im V)U$ implies $\|U_{A,i}\|_2\le C/\sqrt t$ for $i\in A$.
For any $x$, putting $y=x+e_1$ in the equation for column $i$ gives
\[
 U_{x i}=(H_{yy}-E-V_y)U_{yi}
         -\sum_{h\in\mathcal V\setminus\{e_1\}} U_{x+h,i}
         -\mathbf1_{\{y=i\}} .
\]
For fixed $i\in A$ square and sum over $x\in G_{k+1}\setminus A$.
Every translation $x\mapsto x+h$ is injective with image in $G_k$ on this
set, and the source contributes at most one. Adding the bound on $A$ gives
\[
 \|U_{G_{k+1},i}\|_2^2\le C\big(t^{-1}+\|U_{G_k,i}\|_2^2\big).
\]
Consequently $\max_{i\in A}\|U_{G,i}\|_2\le C_1^n/\sqrt t$.
By transpose symmetry the rows at sites in $A$, restricted to the columns
in $G$, now satisfy the same bound. Use the row equation with these
columns and take a maximum over $G_{k+1}\setminus A$ at each step. The
bounded coefficients and the source row of norm at most one give
$\max_{i\in G}\|U_{G,i}\|_2\le C_2^n/\sqrt t$ after another $n$ steps.

The inverse $Z=(H-E-itP_G)^{-1}$ exists. A kernel vector would vanish
on $G$ and thus belong to the kernel of $H-E-V$. We have
$\|Z_{G,G}\|\le1/t$ by the imaginary part of the equation. Applying
\[
 Z=U+Z(itP_G-V)U
\]
on $G$ gives $\sqrt t\,\|Z_{G,i}\|_2\le C_3^n$ for $i\in G$.
Take $K=4\max(1,C_3^2)$, so $2C_3^{2n}\le K^n/2$ for all $n\ge1$.
For $q_i>K^n$ and $i\in G$,
\[
 \tfrac12 q_i\le t\|R_{B,i}\|_2^2+2t\|(R-Z)_{G,i}\|_2^2 .
\]

To sum the second term put $Y=I_B+itR_{B,B}$. Invertibility of $Z^{-1}$
implies invertibility of $Y$, and
\[
 (Z-R)_{G,G}=-itR_{G,B}Y^{-1}R_{B,G}.
\]
Keep in $Y^{-1}$ the singular directions of $Y$ with singular values at
least $1/2$. The corresponding term on the right has operator norm at
most $2/t$ and Hilbert--Schmidt norm at most $2\|R_{B,G}\|_{\rm HS}$.
By subtraction the remaining term has norm at most $4/t$. Its rank is
at most the dimension of the discarded right singular subspace, on which
$t\|R_{B,B}v\|_2\ge\|v\|_2/2$. This dimension is bounded by
$4t^2\|R_{B,B}\|_{\rm HS}^2$ by summing over an orthonormal basis.
Thus
\[
 t\|(Z-R)_{G,G}\|_{\rm HS}^2\le
 C t\|R_{B,*}\|_{\rm HS}^2=C\sum_{i\in B}q_i .
\]
The same row sum controls the first term. Adding the sites in $B$ finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{anderson:main}]
Take $H=H_{\sigma,L_m}$ and $t=t_m$ in the lemma. Put
$Y=\{x:Y_{m,n}(x)\text{ occurs}\}$. For almost every energy the same
inequality holds with $Y$ replacing $B$, including on a discarded
realization where $Y$ is the whole torus. This inequality involves
only the measurable true diagonals and the energy-independent membership
indicators of $Y$. No measurable choice of $A,V$ is needed.
The spectral theorem gives
$\int_{\mathbb R}q_i(E)\,dE=\pi$ sample by sample. Integrate over $I$,
take expectations and divide by volume. By translation invariance of
the true signs,
\begin{equation}\label{anderson:tailsites}
 \mathbb E\int_I q_0(E)\mathbf1_{\{q_0(E)>K^n\}}\,dE
          \le C_0\pi\max_x\mathbb P(Y_{m,n}(x)).
\end{equation}
This uses no independence of $Y$ from $H$.

Let $q^{\infty}_t(E)$ denote the corresponding Poisson diagonal at the
origin for the infinite sample. Couple signs inside the centered box of
side $L_m$ and periodize to obtain the torus. The two origin diagonals
differ by at most $Ct^{-2}\exp(-ctL_m)$ uniformly in $E$. Indeed conjugate
each inverse by the exponential of $ct$ times distance to zero, truncating
the distance before taking limits. The operator being inverted changes by
norm at most $t/2$ for small $c$. Thus each column at zero has norm at
most $(2/t)e^{-ctL_m/5}$ near the boundary. Compare the two operators
on the whole lattice by decoupling the box and adding its periodic
bonds. The difference is a bounded hopping matrix on the boundary and
the resolvent identity gives the stated error. It follows from
\eqref{anderson:tailsites} that
\[
 \lim_{n\to\infty}\limsup_{m\to\infty}
 \mathbb E\int_I q^\infty_{t_m}\,
     \mathbf1_{\{q^\infty_{t_m}>2K^n\}}\,dE=0 .
\]

For each sample $q^\infty_{t_m}(E)\,dE$ converges vaguely on $I$ to
$\pi\mu_0$, where $\mu_0$ is the spectral measure at the origin. This is
the Poisson approximate identity applied via the spectral theorem.
For each fixed $n$ take the samplewise lower limit in $m$,
\[
 Z_n=\liminf_{m\to\infty}\int_I q^\infty_{t_m}(E)
            \mathbf1_{\{q^\infty_{t_m}(E)>2K^n\}}\,dE .
\]
The integrands are jointly measurable by the finite-box approximation
at each fixed positive height. The variables $Z_n$ decrease.
Fatou's lemma gives
\[
 0\le\mathbb E\inf_n Z_n\le\inf_n\mathbb E Z_n
 \le\inf_n\liminf_m\mathbb E\int_I q^\infty_{t_m}
      \mathbf1_{\{q^\infty_{t_m}>2K^n\}}\,dE=0 .
\]
Thus $\inf_n Z_n=0$ almost surely, on one event for these countably
many thresholds. On every such sample, any compact
Lebesgue null set $D\subset I$ admits relatively compact open covers $O$
inside $I$ of arbitrarily small length. By the lower bound for masses
of open sets under vague convergence,
\[
 \pi\mu_0(D)\le 2K^n |O|+Z_n .
\]
First shrink the length and then let $n$ tend to infinity. Regularity
gives absolute continuity on $I$. By translation invariance this holds
simultaneously for all basis sites on one event of full probability.
A spectral projection vanishing on the basis is zero, proving the
absolute continuity assertion.

Almost surely for every integer side length there is a cube with all
signs positive, by independence on disjoint translates. On this single
event truncate the plane wave of frequency $k$ to each of these cubes
and normalize in $\ell^2$. The squared residual at energy
$\sigma-2\sum_j\cos k_j$ is $O(1/\text{side length})$ by counting the
boundary layer. Hence $[-6+\sigma,6+\sigma]$ lies in the spectrum and
contains $\overline I$ after decreasing the threshold. This proves the
support assertion.
\end{proof}

\section*{Lean proof and use of AI systems}
\addcontentsline{toc}{section}{Lean proof and use of AI systems}

A Lean 4 proof of Theorem~\ref{anderson:main} is available at
\url{https://github.com/shok-ing/anderson-3d-lean/tree/v1}.

This work was produced by AI systems. The proof and the paper were written
mainly by GPT~6.3 Astra, with contributions by Gemini Neon. Claude updated the
discussion of related work and the bibliography. The Lean proof was written by
Gemini Neon and Claude.

The author directed the work through custom agentic tooling. The work has not
undergone human review. Lean checks the proof of the theorem as it is stated in
Lean, but it does not check that this statement is equivalent to the result in
the paper.

\end{document}